\documentclass[11pt,a4paper,twoside]{article}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\IfFileExists{ts1cmr.fd}{}{\DeclareFontSubstitution{TS1}{lmr}{m}{n}}
\usepackage{geometry,fancyhdr,enumitem,xcolor}
\usepackage[unicode,hypertexnames=false,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,
  bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\hypersetup{pdftitle={Exact Dimension Zero and the Multifractal Spectrum of the Density of States of the Critical Almost Mathieu Operator},
 pdfauthor={W. Y. Liu and P. Y. Wang},
 pdfsubject={Spectral theory and fractal geometry},
 pdfkeywords={almost Mathieu operator, density of states, exact dimension, multifractal spectrum, geometric pressure}}
\setlist{topsep=4pt,itemsep=2pt}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {-3.0ex\@plus-0.6ex\@minus-.2ex}{1.55ex\@plus.2ex}{\centering\normalfont\large\scshape}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-2.7ex\@plus-.6ex\@minus-.2ex}{.8ex\@plus.2ex}{\normalfont\normalsize\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}
 {1.5ex plus .3ex minus .15ex}{-.55em}{\normalfont\normalsize\itshape}}
\makeatother
\newtheoremstyle{main}{8pt plus 2pt minus 1pt}{8pt plus 2pt minus 1pt}{\itshape}{}{\bfseries}{.}{.45em}{}
\theoremstyle{main}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}

\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}\newcommand{\HH}{\mathbb H}\newcommand{\TT}{\mathbb T}
\newcommand{\dd}{\,\mathrm d}\newcommand{\ii}{\mathrm i}
\newcommand{\ep}{\varepsilon}
\newcommand{\arccosh}{\operatorname{arcosh}}\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}\newcommand{\dH}{\dim_{\mathrm H}}
\newcommand{\dP}{\dim_{\mathrm P}}\newcommand{\dB}{\dim_{\mathrm B}}
\newcommand{\wg}{\widehat\gamma}\newcommand{\F}{\mathcal F}

\newcommand{\sM}{s_{\max}}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\Prob}{\mathbb P}\newcommand{\EE}{\mathbb E}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\hexagonlink}[1]{\href{https://hexagonmath.org/#1}{\texttt{HEXAGON:#1}}}
\newcommand{\proofstep}[1]{\medskip\noindent\emph{#1.}\enspace\ignorespaces}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Exact Dimension Zero and the Multifractal Spectrum\\[3pt]
of the Density of States of the Critical\\[3pt]
Almost Mathieu Operator\par}
\vspace{11pt}
{\normalsize\scshape W.~Y. Liu\quad and\quad P.~Y. Wang\par}
\end{center}
\medskip
\begingroup\small
\begin{list}{}{\setlength{\leftmargin}{7mm}\setlength{\rightmargin}{7mm}}
\item\relax
\textsc{Abstract.}
We prove that for Lebesgue almost every frequency the density of states
of the critical almost Mathieu operator is exact dimensional of dimension
zero. At almost every energy with respect to this measure, the negative
logarithm of the mass of a ball of radius $r$ is
$O(\log(1/r)/\log\log(1/r))$ as $r\downarrow0$. We determine the Hausdorff
and packing dimensions of the sets on which the lower and upper local
dimensions take prescribed values. The formulas include both endpoints
and hold in every open interval meeting the spectrum. We also obtain the
scaling exponents of the packing sums for all real orders. The proof
uses the gaps of the irrational spectrum to partition the energy axis.
The masses of the resulting intervals are given by continued fractions.
Large partial quotients account for the almost sure dimension zero.
To study the exceptional energies, we estimate the relative difference
of successive gap heights and compare intervals with the same continued
fraction tail. The pressure defined by their lengths is strictly convex
and continuously differentiable at positive parameters. Its unique zero
is the common Hausdorff, packing and box dimension of the spectrum and
lies strictly between zero and one half.
\end{list}
\endgroup
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textit{Date.} 23 December 2026.\par
}
\endgroup

\section{Introduction}\label{sec:intro}

\subsection{The spectrum and the density of states}

Consider the critical almost Mathieu operator on $\ell^2(\Z)$,
\begin{equation}\label{eq:operator}
 (H_{\alpha,\theta}u)_j
 =u_{j+1}+u_{j-1}+2\cos(2\pi(j\alpha+\theta))u_j,\qquad j\in\Z .
\end{equation}
Here $\alpha\in(0,1)\setminus\Q$ is the frequency and
$\theta\in\TT\coloneqq\R/\Z$ is the phase. The eigenvalue equation
for \eqref{eq:operator} is Harper's equation~\cite{Harper}. For $(S_m u)_j=u_{j+m}$ we have
$S_m H_{\alpha,\theta}S_m^{-1}=H_{\alpha,\theta+m\alpha}$. Since
$\theta+\alpha\Z$ is dense in $\TT$ and
$\|H_{\alpha,\theta}-H_{\alpha,\theta'}\|\le
4\pi\,\dist_{\TT}(\theta,\theta')$, the spectrum is independent of
$\theta$. We denote
this compact subset of $[-4,4]$ by $\Sigma_\alpha$.

Let $\nu_\alpha$ be the density of states measure and $N_\alpha$ the
integrated density of states. Thus, for $f\in C([-4,4])$,
\begin{equation}\label{eq:dosdef}
 \int f(E)\dd\nu_\alpha(E)
   =\int_{\TT}\langle\delta_0,f(H_{\alpha,\theta})\delta_0\rangle
       \dd\theta,\qquad
 N_\alpha(E)=\nu_\alpha((-\infty,E]).
\end{equation}
We normalize Haar measure on $\TT$ to have mass one. The support of
$\nu_\alpha$ is $\Sigma_\alpha$ and $\nu_\alpha$ has no atoms
(see~\cite{AvronSimon} and Section~\ref{sec:inputs}). We call $N_\alpha(E)$
the \emph{rank} of $E$. All logarithms are natural and
$B(E,r)=[E-r,E+r]$.

How large a subset of $\Sigma_\alpha$ is needed to carry the full
density of states? How large are the sets on which the mass of
$B(E,r)$ decays at a prescribed rate? We study both questions for
Lebesgue almost every frequency.

We first recall what is known about the support. Last~\cite{Last}
proved that $\Sigma_\alpha$ has zero Lebesgue measure for frequencies
with unbounded partial quotients. Avila and Krikorian~\cite{AK}
settled the bounded type case. For some frequencies even the Hausdorff
dimension vanishes. Last and Shamis~\cite{LS} proved this on a dense
$G_\delta$ set, and Avila, Last, Shamis and Zhou~\cite[Theorem~1(1)]{ALSZ}
proved it whenever the convergent denominators $q_n$ satisfy
$\limsup_n q_n^{-1}\log q_{n+1}>0$.

For every irrational $\alpha$, Becker, Jitomirskaya and
Krasovsky~\cite[Theorem~1.1]{BJK} obtained
$\dH\Sigma_\alpha\le 1/2$. The same upper bound holds for the upper
box dimension for almost every $\alpha$ by~\cite[Theorem~1.2]{BJKbox}.
In the other direction, Helffer, Liu, Qu and Zhou~\cite[Theorem~1.1]{HLQZ}
proved positivity of $\dH\Sigma_\alpha$ on a dense set of frequencies
of positive Hausdorff dimension. Qu and Wang~\cite[Theorem~1.1]{QW}
obtained an absolute positive lower bound for almost every $\alpha$.
The recent preprints of Liu, Lv, Qu and Wang~\cite[Theorem~1.1]{LLQW} and
Zhan~\cite[Theorem~1.1]{Zhan} give proofs of Bellissard's conjecture on almost sure
constancy. Together these results give a constant $\kappa$ such that
\[
 0<\dH\Sigma_\alpha=\kappa\le\tfrac12
 \qquad\text{for Lebesgue almost every }\alpha .
\]

\subsection{Dimension of the measure}

For a finite nonzero Borel measure $\mu$ we use the convention
\[
 \dim_X\mu=\inf\{\dim_X A:A\text{ Borel},\
    \mu(\R\setminus A)=0\},\qquad X\in\{\mathrm H,\mathrm P\}.
\]
Here $\dH$ and $\dP$ denote Hausdorff and packing dimension. We write
$\dB$ for box dimension when the upper and lower dimensions agree.
A measure is exact dimensional of dimension $d$ if
$\log\mu(B(E,r))/\log r\to d$ at $\mu$-almost every $E$.

There are two distinct issues concerning the mass of a small interval.
The log-H\"older estimate of Craig and Simon~\cite[Theorem~5.2]{CS}
gives, for small $r$,
\[
 \nu_\alpha(B(E,r))\le \frac{C}{\log(1/r)}
\]
uniformly in $E$. For suitable well-approximated frequencies the
integrated density of states can have a modulus of continuity close
to this bound~\cite{ALSZ}. A dimension statement for the measure,
on the other hand, concerns the mass near $\nu_\alpha$-almost every
center. In particular, an upper bound on the local dimension requires
a \emph{lower} bound on the mass at these centers.

For comparison, Damanik, Gorodetski and Yessen~\cite[Theorem~1.8]{DGY}
proved that for the Fibonacci Hamiltonian at every positive coupling
the dimension of the density of states is strictly smaller than the
Hausdorff dimension of the spectrum. This answered a question of Simon
for that model. For Sturmian Hamiltonians at coupling $\lambda\ge24$,
Cao and Qu~\cite[Theorems~1.1 and~1.3]{CQ} obtained a pressure formula
for the almost sure spectral dimension and proved exact dimensionality
of the density of states with a positive almost sure dimension.

Motivated by the Sturmian result, Qu and Wang~\cite[Remark~1.2(ii)]{QW}
suggested that $\dH\nu_\alpha$ might also be a positive constant for
almost every frequency at critical coupling in \eqref{eq:operator}.
The measure used for their spectral lower bound is the spectral measure
at the endpoint of a half-line Jacobi matrix. It is important here to
distinguish that measure from the phase average in \eqref{eq:dosdef}.
Our first result determines the dimension of the latter.

\begin{thm}[Quantitative exact dimension zero]\label{th:zero}
There is an absolute constant $C$ such that for Lebesgue almost every
$\alpha$, for $\nu_\alpha$-almost every $E$ and for every sufficiently
small $r>0$,
\begin{equation}\label{eq:rate}
 0\le-\log\nu_\alpha(B(E,r))
       \le C\,\frac{\log(1/r)}{\log\log(1/r)} .
\end{equation}
The threshold may depend on $\alpha,E$. In particular $\nu_\alpha$
is exact dimensional of dimension zero and
$\dH\nu_\alpha=\dP\nu_\alpha=0$.
\end{thm}

Since $\log\log(1/r)\to\infty$, the lower bound on the mass in
\eqref{eq:rate} eventually exceeds $r^\ep$ for every $\ep>0$. In
particular, for almost every $\alpha$ we have
\[
 \dH\nu_\alpha=\dP\nu_\alpha=0<\dH\Sigma_\alpha .
\]
For each such frequency, a single Borel set of packing dimension zero carries the density of
states and, for almost every phase, all the vector spectral measures
of $H_{\alpha,\theta}$ (Corollary~\ref{cor:vector}). The exceptional
set of phases can be chosen independently of the vector.

\subsection{Local dimensions and their joint spectrum}

For $E\in\Sigma_\alpha$ put
\[
 d_-(E)=\liminf_{r\downarrow0}\frac{\log\nu_\alpha(B(E,r))}{\log r},
 \qquad
 d_+(E)=\limsup_{r\downarrow0}\frac{\log\nu_\alpha(B(E,r))}{\log r}.
\]
We write
\[
 F_\alpha(u,v)=\{E\in\Sigma_\alpha:d_-(E)=u,\ d_+(E)=v\}.
\]
By Theorem~\ref{th:zero}, all these sets except $F_\alpha(0,0)$
have zero $\nu_\alpha$-measure for almost every $\alpha$. We now
determine which of them occur and compute their dimensions.

We define the geometric pressure using actual gaps of the irrational
spectrum. Let $p_n/q_n$ be the convergents of
$\alpha=[0;a_1,a_2,\ldots]$, with $q_{-1}=0,\ q_0=1$.
At depth $n\ge1$ cut the convex hull of the spectrum along the open
gaps of ranks $\{j\alpha\}$ with $j\ne0$ in the integer interval
\[
 \begin{cases}
 [1-q_{n-1},q_n],&n\ \text{odd},\\
 [1-q_n,q_{n-1}],&n\ \text{even}.
 \end{cases}
\]
Here $\{x\}$ denotes the fractional part. Each indicated gap is open
by~\cite[Theorem~1.4]{LLQW}. Section~\ref{sec:holder}
identifies the remaining components with intervals $I_w^\alpha$
indexed by admissible words $w$ of length $n$. Set
\begin{equation}\label{eq:rootpressure}
 P(t)=\lim_{n\to\infty}\frac1n\log\sum_{|w|=n}
 \left(\frac{|I_w^\alpha|}{\diam\Sigma_\alpha}\right)^t
 \qquad (t\ge0).
\end{equation}
At $t=0$ the sum counts $q_n+q_{n-1}$ intervals. At $t=1$ it gives
their total length divided by the diameter of the spectrum. For large
$t$ the longest intervals determine the limiting slope. Accordingly, put
\begin{equation}\label{eq:defchi}
 \Lambda=\frac{\pi^2}{12\log2},\qquad
 \chi_0=-\lim_{t\to\infty}\frac{P(t)}t,\qquad
 \sM=\frac{\Lambda}{\chi_0},\qquad
 \F(s)=\inf_{t\ge0}\left(t+\frac{s}{\Lambda}P(t)\right).
\end{equation}

\begin{thm}[Joint multifractal spectrum]\label{th:main}
There is a single full Lebesgue measure set of irrational frequencies
on which \eqref{eq:rootpressure} holds for all $t\ge0$ with the same
finite continuous strictly decreasing convex function $P$.
One has $P(0)=\Lambda$ and $0<\chi_0<\infty$.
For each such frequency the set $F_\alpha(u,v)$ is nonempty precisely
when $0\le u\le v\le\sM$. Throughout this closed triangle,
\begin{align}
 \dH F_\alpha(u,v)&=\min\{\F(u),\F(v)\},\label{eq:haus}\\
 \dP F_\alpha(u,v)&=\max_{u\le s\le v}\F(s).\label{eq:pack}
\end{align}
Both formulas remain valid upon intersecting the level set with any
open interval meeting the spectrum, and this intersection is nonempty.
\end{thm}

Thus the ordinary level set $F_\alpha(s,s)$ has both dimensions
equal to $\F(s)$, even at $s=0$ and $s=\sM$. Theorem~\ref{th:zero}
describes the distribution of mass among these sets. In particular
$F_\alpha(0,0)$ has full measure and zero packing dimension.

\subsection{Packing sums and the dimension of the spectrum}

R\"udinger and Pi\'echon~\cite{RP} studied generalized dimensions
for Harper's equation at special irrational frequencies using
Hofstadter's scaling rules. Here we use equal-radius balls for the
irrational density of states. Our almost sure results do not give the
value of a dimension at a specified quadratic irrational.

For $q\in\R$ and $r>0$ define
\begin{equation}\label{eq:packingmoment}
 M_{\alpha,q}(r)=\sup\left\{\sum_{i=1}^m
 \nu_\alpha(B(E_i,r))^q:
 \ E_i\in\Sigma_\alpha,\ |E_i-E_j|>2r\ (i\ne j)\right\},
\end{equation}
where the supremum runs over all nonempty finite families. The condition
on the centers matters for negative orders. All ball masses are positive,
and for fixed $r$ they have a uniform positive lower bound by compactness
and full support.

\begin{thm}[Real orders and duality]\label{th:mass}
On the same full-measure set, for every real $q$ the limit exists and
satisfies
\begin{equation}\label{eq:B}
 B(q)=\lim_{r\downarrow0}\frac{\log M_{\alpha,q}(r)}{\log(1/r)}
    =\begin{cases}
       P^{-1}(q\Lambda),&q<1,\\
       0,&q\ge1.
     \end{cases}
\end{equation}
In particular
$\F(s)=\inf_{q\in\R}(B(q)+qs)$ for $0\le s\le\sM$.
\end{thm}

Our choice of denominator makes $B(0)$ the box dimension. The
convention with denominator $\log r$ gives $-B(q)$.

\begin{cor}\label{cor:dim}
The function $\F$ is continuous and concave on $[0,\sM]$,
$\F(0)=0$, and $0<\F(s)<s$ for $0<s<\sM$. On the same set of
frequencies,
\[
 \dH\Sigma_\alpha=\dP\Sigma_\alpha=\dB\Sigma_\alpha
  =\max_{0\le s\le\sM}\F(s)=P^{-1}(0)=:\kappa>0 .
\]
The set of points where $d_-<d_+$ has Hausdorff and packing
dimensions equal to $\kappa$.
\end{cor}

We also determine the regularity of the pressure and its value at
one. Theorems~\ref{th:smooth} and~\ref{th:pone} give
\[
 P\in C^1((0,\infty)),\qquad P'_+(0)=-\infty,\qquad P(1)=-\Lambda .
\]
The pressure is strictly convex. In particular $P(1/2)<0$, so that
$\kappa<1/2$. The function $\F$ has a unique maximum at
$s_\kappa=\Lambda/(-P'(\kappa))>0$. Thus $F_\alpha(s_\kappa,s_\kappa)$
has full Hausdorff dimension in the spectrum and zero density of states
measure. The opposite situation occurs at $s=0$.

Yunkang Wang~\cite[Theorem~1.1]{YW} has proposed a pressure formula
for the dimension of the critical spectrum using the endpoint weights
of finite Jacobi matrices. His frequency laws include the Gauss
probability. We use the lengths of the intervals of the irrational
spectrum in \eqref{eq:rootpressure}. In Appendix~\ref{sec:finitechain}
we compare the two definitions under the finite-scale estimates of
\cite[Section~5]{YW}. No result from that preprint is used in the
proofs of our main theorems.

\subsection{Proof strategy and organization of the paper}

The first step is to separate the mass of a basic interval from its
length. Write $\delta_j=|q_j\alpha-p_j|$. At level $n$ the intervals
$I_w^\alpha$ have just two possible masses, $\delta_{n-1}$ and
$\delta_n$. Thus for almost every frequency
\[
 -\log\nu_\alpha(I_w^\alpha)=\Lambda n+o(n)
\]
uniformly in $w$. Their lengths can differ considerably. We explain
the two estimates on which the proof depends.

\medskip\noindent
\emph{1. Lengths at a typical rank.}
Suppose that $a_{n+1}=a$ is large and the parent has mass
$\delta_{n-1}$. A fixed proportion of its mass lies in children of
relative length at most $\exp(-ca)$. To prove this, we compare the
logarithmic potential inside such a child with its values in the two
adjacent gaps. The necessary lower bound on the difference follows
from interlacing of the gap heights~\cite[Theorem~1.3]{LLQW}. These
estimates are proved in Sections~\ref{sec:inputs} and~\ref{sec:holder}.

At a fixed frequency, conditioning on the preceding rank digits
gives an exponential moment estimate for the relative length. For the
frequency variable, the conditional probability of $a_j=k$ given its
past is comparable to $k^{-2}$. In Section~\ref{sec:dos} we combine
the two estimates to obtain, for almost every frequency and almost
every rank, $|I_w^\alpha|\le 8\exp(-c n\log n)$ at every sufficiently
large depth along the corresponding path. This proves
Theorem~\ref{th:zero} without using the pressure or a dimension bound
for the spectrum.

\medskip\noindent
\emph{2. Lengths at exceptional ranks.}
To include the two endpoints of the multifractal spectrum we need
a comparison that holds on every path. Write $h_m(\beta)$ for the
maximum of the logarithmic potential in the gap of rank $\{m\beta\}$.
We prove that for almost every $\beta$ there is a $\zeta>0$ such that
\[
 0\le\frac{h_m(\beta)}{h_{m+1}(\beta)}-1
       \le C_\beta m^{-\zeta}\qquad(m\ge1).
\]
Here the size of an individual jump matters. An estimate which allows
us to discard a set of Hausdorff dimension zero would give no
information on the nonemptiness of a zero-dimensional level set.

In Section~\ref{sec:coarea} we pass from the local coarea limit of
Zhao~\cite[Theorem~1.2]{Zhao} to real levels above the spectral bands
of a rational approximant. The inverse branches which persist across
an interval of levels give an increasing contribution to the density.
The limiting density is decreasing. Thus a definite contribution
must come from the branches which disappear in the interval. In
Sections~\ref{sec:gain} and~\ref{sec:jump} we show that a large jump
between successive heights would leave too few labels to account for
this contribution. In Section~\ref{sec:comparison} the jump estimate
allows us to match the slits of two comb domains. We obtain a uniform
comparison of relative lengths for intervals with the same future.

Section~\ref{sec:pressure} establishes the pressure and gives a
lower bound for the number of descendants with a prescribed rate of
contraction. We use the positive spectral dimension estimate
of~\cite[Theorem~1.1]{QW} at one point in that section.
Sections~\ref{sec:up} and~\ref{sec:lower} give the upper and lower
bounds in Theorems~\ref{th:main} and~\ref{th:mass}. We prove strict
convexity and differentiability in Section~\ref{sec:c1} and compute
$P(1)$ independently of the lower bound of~\cite{QW} in
Section~\ref{sec:pone}. Section~\ref{sec:scope} treats the information
dimension and the right endpoint of the spectrum of local dimensions.

We use $A\asymp B$ if $cB\le A\le CB$ for positive constants $c,C$.
Their dependence on any parameters is specified when needed.

\section{Gap heights and continued fractions}\label{sec:inputs}

\subsection{The logarithmic potential and gap heights}
For any frequency $x$ let $\nu_x$ and $N_x$ be given by
\eqref{eq:dosdef}. At a rational frequency, $\Sigma_x$ denotes the
union of the spectra over all phases. Since $\|H_{x,\theta}\|\le4$,
all these sets are contained in $[-4,4]$. Put
\[
 U_x(z)=\int\log|z-E|\dd\nu_x(E).
\]
We recall the properties of $U_x$ that are used in the proof.

For irrational $x$, the measure $\nu_x$ is nonatomic with support
$\Sigma_x$. The function $U_x$ is continuous and nonnegative, and
vanishes on $\Sigma_x$. The internal gaps have distinct ranks
$\{jx\}$, $j\in\Z\setminus\{0\}$, where $\{\cdot\}$ denotes the
fractional part. Put
\[
 h_j(x)=\max\{U_x(E):N_x(E)=\{jx\}\}.
\]
By the interlacing and gap-opening results of Liu, Lv, Qu and Wang
\cite[Theorems~1.3 and 1.4]{LLQW}, $h_{-j}(x)=h_j(x)>0$, the heights $h_j(x)$ are
nonincreasing for $j\ge1$, and, for $z=1/(1+y)$ and $y\in(0,1)\setminus\Q$,
\begin{equation}\label{eq:I}
 h_{\lfloor j/z\rfloor}(z)\ \ge z h_j(y)\ \ge h_{\lceil j/z\rceil}(z)
 \qquad(j\ge1).
\end{equation}
To match the notation of \cite[Theorem~1.3]{LLQW}, put
$y/(1+y)=1-z$ and note that $j+\lfloor jy\rfloor=\lfloor j/z\rfloor$.
The next integer is $\lceil j/z\rceil$ since $y$ is irrational.
Moreover, $H_{1-z,\theta}=H_{z,-\theta}$, so $\nu_{1-z}=\nu_z$,
and $\{j(1-z)\}=\{-jz\}$. Thus $h_j(1-z)=h_{-j}(z)=h_j(z)$.

We use the potential and boundary results of
\cite[Section~2, Lemmas~2.1 and 2.2]{LLQW}. In the above normalization
the conformal map
\[
 W_x(z)=\pi+\ii\int\operatorname{Log}(z-E)\dd\nu_x(E),
 \qquad z\in\HH,\qquad 0<\arg(z-E)<\pi,
\]
takes $\HH$ onto $\{0<\Re w<\pi,\ \Im w>0\}$ with the slits
$\pi\{jx\}+\ii(0,h_j(x)]$ removed. Its boundary values are
$\pi N_x+\ii U_x$. For every fixed $j\ne0$, the height $h_j$ is
continuous at irrational frequencies \cite[Lemma~2.1]{LLQW}.

We shall also take limits at rational frequencies. The Hausdorff
continuity of $x\mapsto\Sigma_x$ follows from
\cite[Proposition~7.1]{AvMS}, applied in both directions. The weak
continuity of $x\mapsto\nu_x$ follows from \eqref{eq:dosdef}. Indeed,
$\langle\delta_0,H_{x,\theta}^n\delta_0\rangle$ depends continuously
on the potential at the finitely many sites $|j|\le n$. Thus all
moments depend continuously on $x$, and we may approximate continuous
functions on $[-4,4]$ uniformly by polynomials.

\subsection{The Chambers polynomial and the coarea density}
For a reduced fraction $x=A/Q$ in $(0,1)$, let $\mathcal P$ be the
monic Chambers polynomial, with the dependence on $A/Q$ suppressed.
To specify the normalization, the determinant of $E$ minus the
period-$Q$ Floquet matrix with boundary multiplier $e^{\ii\varphi}$
is
\[
 \mathcal P(E)-2\cos\varphi-2\cos(2\pi Q\theta)
\]
up to a constant shift of the angular variables
\cite{Chambers,Zhao}. Thus $\Sigma_x=\{E\in\R:|\mathcal P(E)|\le4\}$.
For $|t|<4$, take both cosines equal to $t/4$, so that
$\varphi\notin\pi\Z$. Each eigenvalue is simple,
since the real two-by-two period transfer matrix has distinct
multipliers $e^{\pm\ii\varphi}$ and the Floquet matrix is Hermitian.
It follows that $\mathcal P(E)=t$ has $Q$ simple real roots.
In particular all critical points lie between consecutive zeros by
Rolle's theorem, and all critical values have modulus at least four.
For real regular values put
\[
 \rho(t)=\sum_{\substack{\mathcal P(E)=t\\ E\in\R}}
                  |\mathcal P'(E)|^{-1}.
\]
Zhao's theorem \cite[Theorem~1.2]{Zhao} gives, along every sequence
with $Q\to\infty$,
\begin{equation}\label{eq:Zhao}
 R_Q(t):=\frac Q2\big(\rho(t)+\rho(-t)\big)
 \ \longrightarrow\ \frac2\pi\mathbf K(t/4),\qquad |t|<4,
\end{equation}
where we use the modulus convention
\[
 \mathbf K(z)=\int_0^{\pi/2}(1-z^2\sin^2\theta)^{-1/2}\dd\theta .
\]
To check the constant, expand the integrand and use
$\int_0^{\pi/2}\sin^{2m}\theta\dd\theta
=(\pi/2)4^{-m}\binom{2m}{m}$. This gives
\[
 \frac2\pi\mathbf K(t/4)=
 \sum_{m\ge0}\binom{2m}{m}^2\frac{t^{2m}}{256^m}.
\]
The convergence holds locally uniformly for the holomorphic
continuations to the disk $|t|<4$. In Section~\ref{sec:coarea} we pass
from this disk to real levels outside the interval $[-4,4]$.

\subsection{Transport of labels}
Let $Gx=\{1/x\}$, $x=[0;a_1,a_2,\ldots]$, and let $p_i/q_i$
be the convergents, with $(p_{-1},q_{-1})=(1,0)$,
$(p_0,q_0)=(0,1)$. Write $\delta_i=|q_i x-p_i|$. If
$\beta=G^k x$, the continued fraction identities give
\[
 x=\frac{p_k+\beta p_{k-1}}{q_k+\beta q_{k-1}},\qquad
 b=\delta_{k-1}=\frac1{q_k+\beta q_{k-1}}=\prod_{j=0}^{k-1}G^jx,
 \qquad \delta_k=b\beta .
\]
Here $\delta_{-1}=1$ and the empty product is one. In fact,
$q_kx-p_k=(-1)^k\beta/(q_k+\beta q_{k-1})$ by the determinant
identity for convergents. Applying the same identity to $q_{k-1}x-p_{k-1}$
and taking absolute values gives the formula for $b$. The product
formula follows by iteration of $\delta_k/\delta_{k-1}=G^kx$.

The next lemma allows us to compare gap heights after any number of
continued fraction steps. The error in the rescaled label is bounded
independently of the digits and of the number of steps.

\begin{lem}\label{lem:R}
For every irrational $x\in(0,1)$, $k\ge0$ and $m\ge1$, there are
positive integers $L,U$ such that
\[
 h_L(x)\ge b h_m(\beta)\ge h_U(x),\qquad
 |bL-m|,\ |bU-m|\le4 .
\]
There are absolute constants $c_0,C_0>0$ such that for every $i\ge0$,
\begin{equation}\label{eq:HL}
 1\le j\le q_i\ \Longrightarrow\ h_j(x)\ge c_0/q_i,\qquad
 j\ge10q_i\ \Longrightarrow\ h_j(x)\le C_0/q_i .
\end{equation}
\end{lem}
\begin{proof}
\emph{Step 1. A single digit.}
Let $y\in(0,1)\setminus\Q$ and put $x_d=1/(d+y)$ for $d\ge1$.
By \eqref{eq:I} we can start with
$L_1=\lfloor(1+y)m\rfloor$ and $U_1=\lceil(1+y)m\rceil$.
For $d\ge2$ we have $1-x_d=1/(1+x_{d-1})$ and
$(1-x_d)x_{d-1}=x_d$. Thus reflection and \eqref{eq:I} allow
the choices
\[
 L_d=L_{d-1}+\left\lfloor\frac{L_{d-1}}{d-1+y}\right\rfloor,
 \qquad
 U_d=U_{d-1}+\left\lceil\frac{U_{d-1}}{d-1+y}\right\rceil .
\]
They give $h_{L_d}(x_d)\ge x_d h_m(y)\ge h_{U_d}(x_d)$.
We claim that
\[
 (d+y)(m-1)\le L_d\le(d+y)m\le U_d\le(d+y)(m+1).
\]
This holds for $d=1$. If it holds at $d-1$, the floor in the
recursion belongs to $[m-1,m]$ and the ceiling belongs to $[m,m+1]$.
Adding these bounds proves the claim.

\medskip\noindent
\emph{Step 2. Iteration.}
Write $x_j=G^jx$ and start with $m_k=m$. For the lower index,
apply Step~1 at $x_{j-1}=1/(a_j+x_j)$ to the label $m_j$ and take
$m_{j-1}=L_{a_j}$, successively for $j=k,\ldots,1$. Then
\[
 h_{m_{j-1}}(x_{j-1})\ge x_{j-1}h_{m_j}(x_j),\qquad
 |x_{j-1}m_{j-1}-m_j|\le1 .
\]
The first inequalities give $h_{m_0}(x)\ge b h_m(\beta)$. Multiplying
the second differences by $\prod_{i=j}^{k-1}x_i$ and summing gives
\[
 |bm_0-m|\le\sum_{j=1}^k\prod_{i=j}^{k-1}x_i
 \le 2\sum_{n\ge0}2^{-n}=4 ,
\]
since $x_i x_{i+1}=x_{i+1}/(a_{i+1}+x_{i+1})<1/2$.
Taking the upper index $U_{a_j}$ at each step reverses the height
inequalities and leaves the error estimate unchanged. For $k=0$
take $L=U=m$.

\medskip\noindent
\emph{Step 3. A uniform lower bound for $h_6$.}
We first consider $y$ close to zero.
At frequency zero the potential is constant in the site variable.
Fourier transformation in this variable and integration in the phase
show that $\nu_0$ is the law of the sum of two independent copies of
$2\cos(2\pi t)$ with $t$ uniform on the circle. Its distribution
function is continuous and strictly increasing on $[-4,4]$.
Integrating the first cosine by Jensen's formula gives
\[
 U_0(E)=\int_0^1
 \arccosh\big(\max\{1,|E-2\cos(2\pi t)|/2\}\big)\dd t.
\]
In particular $U_0>0$ on $(1,2)$ and $U_0(0)=0$. For a smooth probability
density $\varphi$ supported in $(1,2)$, the map
$t\mapsto\int\varphi(E)\log|E-t|\dd E$ is continuous on $[-4,4]$.
Hence $\int\varphi U_y\to\int\varphi U_0>0$ as $y\to0$.
Also $N_y\to N_0$ uniformly. Indeed, weak convergence gives pointwise
convergence, and on a finite partition of $[-4,4]$ into intervals of
small $N_0$-oscillation, monotonicity bounds the error by the maximum
error at the partition points plus that oscillation. For all sufficiently
small irrational $y$ there is thus an energy in $(1,2)$ with potential
at least $h_0>0$ and rank in $[c,1-c]$, for fixed $c>0$. It lies in
a gap whose label $j$ satisfies $|j|y\ge\dist(jy,\Z)\ge c$.
By monotonicity and the limiting argument below,
\begin{equation}\label{eq:small}
 h_j(y)\ge h_0\quad(1\le j\le c/y),\qquad
 h_{\lfloor1/(2y)\rfloor}(y)=o(1)\quad(y\to0).
\end{equation}
For the second assertion choose a maximizer of the indicated height.
Its rank tends to $1/2$. By uniform convergence, every accumulation
point of the maximizers has rank $1/2$ for $N_0$. By symmetry and
strict increase the only such point is zero. Replacing the logarithm
by $\max\{\log|\cdot|,-T\}$, passing to the limit and then sending
$T\to\infty$ bounds the upper limit by $U_0(0)$.

At any rational limit in $(0,1)$ one can pass to one side and use one
of its two finite continued fractions as a fixed prefix with irrational
tail tending to zero. Indeed, the two fractional linear maps of the
tail both take zero to that rational and have derivatives of opposite
sign at zero. For a fixed prefix $b$ is bounded below. By Step~2
with $m=11$, $L\ge7/b\ge7$, so
$h_6(x)\ge h_L(x)\ge b h_{11}(\beta)\ge b h_0$
for all sufficiently small tails $\beta$ by \eqref{eq:small}. The limits $0,1$ are covered
by \eqref{eq:small} and reflection. At irrational limits we use
continuity and positivity of $h_6$. Compactness gives the asserted
uniform bound.

\medskip\noindent
\emph{Step 4. The bounds at convergent denominators.}
Apply Step~2 with $k=i$ and $m=6$. Then
$L\ge2/b\ge q_i$ and $b\ge1/(2q_i)$. With $m=1$ we obtain
$U\le5/b\le10q_i$ and use $h_1\le\log8$. These are the two
estimates in \eqref{eq:HL}.
\end{proof}

\section{Local potential estimates and rank cylinders}\label{sec:holder}

\subsection{A local estimate for a logarithmic potential}

We first work with a general nonnegative potential
$V(z)=\int\log|z-t|\dd\mu(t)+c$ of a compactly supported nonatomic
probability $\mu$ on $\R$. Both $U_x$ for irrational $x$ and
the function in \eqref{eq:V} have this form. For later use we record
the Poisson representation
\[
 V(x+\ii y)=\frac1\pi\int_\R\frac{y V(s)}{(x-s)^2+y^2}\dd s
 \qquad(y>0).
\]
For the kernel $\log|s-t|$ this is the Poisson formula, obtained also
by setting $s=x+y\tan\theta$ and writing $s-t$ as a constant times a
translate of $\sin\theta$ divided by $\cos\theta$. The integrals of
the logarithms of the absolute values of the two trigonometric factors
cancel over a period of length $\pi$. We can then integrate in $t$ by
Fubini's theorem, since the logarithmic singularity is locally
integrable and the Poisson kernel is $O_{x,y}(|s|^{-2})$ at infinity,
uniformly for $t$ in the support of $\mu$.

Let $I=[a,a+d]$ have mass $b=\mu(I)>0$. The first two estimates below
control the concentration of $\mu$ and the growth of $V$ above $I$.
The last estimate will give a bound for the length of a descendant
without any upper bound for $V$ on the parent.

\begin{lem}[Local potential bounds]\label{lem:local}
If $\sup_I V\le Mb$, then
\begin{align}
 \frac{\mu(J)}b\log\frac{d}{|J|}&\le C_M
      &&(J\subset I\text{ a nondegenerate interval}),\label{eq:mod}\\
 V(x+\ii d)&\le C_M b &&(x\in I).\label{eq:heightup}
\end{align}
Independently of the upper bound on $I$, if $J\subset I$,
$m=\mu(J)/b<1$ and $H=(\sup_J V)/b$, then
\begin{equation}\label{eq:mesh}
 (|J|/d)^3\le 12(H+2m)/(1-m).
\end{equation}
\end{lem}
\begin{proof}
Let $V_*(z)=V(a+dz)/b$ and let $\sigma$ be the pushforward of
$\mu/b$ by $t\mapsto(t-a)/d$. The restriction $\rho$ of $\sigma$
to $[0,1]$ has mass one. Subtract its potential and write
\[
 A(z)=V_*(z)-\int_{[0,1]}\log|z-t|\dd\rho(t).
\]
On $[0,1]$ this is nonnegative, since the interior kernel is
nonpositive there. It is concave there, since $A$ is a constant plus
the potential of $\sigma$ restricted to $\R\setminus[0,1]$.
The integral of
$-\log|x-t|$ over $0\le x\le1$ is bounded by $2$ uniformly in
$t\in[0,1]$, so $\int_0^1 A(x)\dd x\le M+2$. The graph of $A$ lies above the two chords from any given point
to the endpoints. Integrating these chords gives
$\sup_{[0,1]} A\le2(M+2)$. Write $J'$ for the image of $J$,
$D=|J'|$ and $m=\rho(J')$. For $x\in J'$ the logarithmic integral
over $J'$ is at most
$m\log D$, and its complement in $[0,1]$ contributes at most
zero. Since $V_*(x)\ge0$, this proves \eqref{eq:mod}.

Put $u=1/2$. The bound on $A$ and concavity control $|A'(u)|$.
Also, with $h=1/4$,
\[
 2A(u)-A(u-h)-A(u+h)
 =-\int_{\R\setminus[0,1]}
 \log\left(1-\frac{h^2}{(u-t)^2}\right)\dd\sigma(t)
 \ge h^2\int_{\R\setminus[0,1]}\frac{\dd\sigma(t)}{(u-t)^2}.
\]
Both integrals are bounded in terms of $M$. Applying
$\log|1+w|\le\Re w+|w|^2/2$ with $w=(z-u)/(u-t)$ to $A(z)-A(u)$
gives
\[
 A(z)\le A(u)+\Re(z-u) A'(u)
       +\frac{|z-u|^2}{2}\int_{\R\setminus[0,1]}
             \frac{\dd\sigma(t)}{(u-t)^2} .
\]
This bounds $A$ from above on $[0,1]+\ii$. The interior potential is
at most $\log\sqrt2$ there, proving \eqref{eq:heightup}.

For \eqref{eq:mesh}, subtract only the potential contributed by $J'$
from $V_*$. The remainder is nonnegative on $J'$ and has second
derivative at most $-(1-m)$ in the interior, by the mass on
$[0,1]\setminus J'$. Thus on $J'=[v,v+D]$ it is bounded below by
$(1-m)(x-v)(v+D-x)/2$. This follows also by comparison on compact
subintervals and passage to the endpoints. Averaging and rescaling
the logarithmic integral, using
$\int_0^1-\log|x-t|\dd x\le2$ for $t\in[0,1]$, gives
\[
 (1-m)D^2/12\le H+m(2+\log(1/D)).
\]
Multiply by $D$ and use $D(2+\log(1/D))\le2$ on $(0,1]$.
\end{proof}

\subsection{The partition in the rank coordinate}
The distribution function gives a canonical order on the spectrum, with
two points over each gap rank. We use a partition in this order. Throughout
this section $x=[0;a_1,a_2,\ldots]$ is irrational unless specified otherwise.
There are two states, ordinary and short. The root is ordinary and has rank
interval $[0,1]$. At step $i$ an ordinary interval is subdivided from left
to right into $a_i$ ordinary intervals of length $\delta_{i-1}$ and one
short interval of length $\delta_i$. The digits are $0,\ldots,a_i$, in that
order. A short interval has just one successor, with digit $0$. This
successor is ordinary and keeps the entire interval.

For an admissible word $w=(b_1,\ldots,b_k)$, the left rank and the rank
length are
\[
 l_w=\sum_{i=1}^k b_i\delta_{i-1},\qquad
 b_w=\begin{cases}
 \delta_{k-1},& b_k<a_k,\\
 \delta_k,& b_k=a_k.
 \end{cases}
\]
For the empty word they are $0$ and $1$. The formulas follow by induction
from $\delta_{i-2}=a_i\delta_{i-1}+\delta_i$. Write $I_w^x$ for the closed
convex hull of the spectral points with rank in $(l_w,l_w+b_w)$.
At a cut through a gap the left endpoint of the gap belongs to the left
cylinder, and the right endpoint to the right cylinder. This follows from
the support property and the absence of atoms. Indeed, for a
gap $(E^-,E^+)$ every left neighborhood of $E^-$ and every right
neighborhood of $E^+$ has positive mass. Hence ranks on the two sides
approach the gap rank from below and above, respectively. In particular
$\nu_x(I_w^x)=b_w$. By the two transition rules, if the numbers of
ordinary and short words at depth $k-1$ are $q_{k-1}$ and $q_{k-2}$,
at depth $k$ they are $a_k q_{k-1}+q_{k-2}=q_k$ and $q_{k-1}$.
This proves the count by induction from the root.

The signed label of the left rank is
\[
 j_w=\sum_{i=1}^k(-1)^{i-1}b_iq_{i-1},\qquad l_w=\{j_wx\}.
\]
Here label zero denotes the left end of the root. Bounding separately
the sums over odd and even $i$ and using $a_iq_{i-1}=q_i-q_{i-2}$ puts
the labels in the respective intervals
\[
 [1-q_{k-1},q_k]\cap\Z\quad(k\ {\rm odd}),\qquad
 [1-q_k,q_{k-1}]\cap\Z\quad(k\ {\rm even}).
\]
The left ranks are all distinct and the number of words equals the
cardinality of the indicated interval. Thus these are the exact label
sets. Every internal cut is through an open gap, and the cylinders at a
given level are disjoint. Since the indicated sets contain every label with
$|j|<q_{k-1}$, every strictly interior gap in a level $k$ cylinder has
absolute label at least $q_{k-1}$. Conversely, every labeled gap
eventually occurs as a cut. Thus every spectral point determines
a unique infinite word. To see that distinct points have distinct
words, it suffices to use the uniform shrinking estimate
\eqref{eq:M} below.

\subsection{A finite past and its continuations}
We use the natural extension $(\Omega,T,\wg)$ of the Gauss map \cite{DK}. The space
consists of two-sided sequences of positive partial quotients, with the
left shift $T$. In the coordinates
\[
 x_j=[0;a_{j+1},a_{j+2},\ldots],\qquad y_j=[0;a_j,a_{j-1},\ldots],
\]
the invariant ergodic probability has density
$(\log 2)^{-1}(1+x_0y_0)^{-2}$ with respect to $\dd x_0\dd y_0$.
Its $x_0$ marginal is the Gauss probability
$\dd x/((1+x)\log2)$. In particular the product formula for
$\delta_{n-1}$ and the ergodic theorem give, for almost every future,
\[
 \lim_{n\to\infty}\frac{\log q_n}{n}
 =\frac1{\log2}\int_0^1\frac{-\log x}{1+x}\dd x
 =\frac1{\log2}\sum_{k=1}^\infty\frac{(-1)^{k-1}}{k^2}=\Lambda .
\]
Fix $\omega\in\Omega$ and put $\beta=x_0$. A finite past $p=(k,w)$ consists
of a depth $k\ge0$ and a word of length $k$ for the frequency $\xi=x_{-k}$.
Thus $G^k\xi=\beta$. We include the empty past $\varnothing$. In
calculations for $\xi$ the symbols $q_i,p_i,\delta_i$ refer to its
own continued fraction. For a legal continuation $v$ put
\[
 L_p(v)=\frac{|I_{wv}^{\xi}|}{|I_w^\xi|}.
\]
The rank interval of an ordinary parent, rescaled affinely to $[0,1]$,
has precisely the rank subdivisions of the root for $\beta$. Indeed,
$\delta_k/\delta_{k-1}=\beta$ and the recursion for the subsequent
$\delta_i$ is the recursion for the tail. A short parent becomes ordinary
after its forced zero.

\subsection{Estimates uniform in the past}
\begin{lem}\label{lem:geom}
There are absolute constants $c,C>0$ such that for every legal continuation
\begin{equation}\label{eq:M}
 L_p(v)\le C e^{-c|v|}.
\end{equation}
There are also absolute constants $A,\epsilon_0,c'>0$ such that, for every
ordinary past $p$, if $a=a_1\ge A$, then
\begin{equation}\label{eq:D}
 L_p(j)\le e^{-c'a}\qquad(1\le j\le\lfloor\epsilon_0 a\rfloor).
\end{equation}
\end{lem}

\begin{proof}
\emph{Step 1. Uniform shrinking.}
For $l\ge8$ one has $q_{l-1}\ge10q_{l-8}$ by Fibonacci growth.
By \eqref{eq:HL}, the potential on any level $l$ cylinder is bounded
above by $C/q_{l-8}$, since it vanishes on the spectrum and all the
interior labels have modulus at least $q_{l-1}$. The mass of a level $k$
parent is at least $1/(2q_{k+1})$. For a descendant at depth $k+n$,
$n\ge10$, both its mass and its maximum potential, divided by the parent
mass, are at most $Cq_{k+1}/q_{k+n-8}$. By the recurrence
$q_{j+2}\ge2q_j$, this ratio decays exponentially in $n$ uniformly in
$k$ and the digits. Thus $m\le1/2$ in \eqref{eq:mesh} once $n$ is
sufficiently large, and
\[
 L_p(v)^3\le 24(H+2m)\le C q_{k+1}/q_{k+n-8},\qquad n=|v|.
\]
Increasing the constant to cover bounded $n$ proves \eqref{eq:M} in
either initial state.

\medskip\noindent
\emph{Step 2. The heights in an ordinary parent.}
We record estimates needed both for \eqref{eq:D} and for comparing
different pasts. For an ordinary parent write
$b=b_w$, $I_w^\xi=[a_*,a_*+d]$, and set
\[
 W_p(z)=\frac{W_\xi(a_*+dz)-\pi l_w}{b},\qquad V_p=\Im W_p .
\]
The notation $W_\beta$ will always mean the original map in energy
coordinates, whereas $W_p$ uses the interval $[0,1]$ as energy coordinates
for the parent. In $0<\Re W_p<\pi$ the slit ranks and heights are denoted by
$u_m=\{m\beta\}$ and $g_{p,m}$, $m\in\Z\setminus\{0\}$. To see the
correspondence, note that
\[
 b=(-1)^{k-1}(q_{k-1}\xi-p_{k-1}),\qquad
 b\beta=(-1)^k(q_k\xi-p_k).
\]
These two numbers form a $\Z$-basis of $\Z+\xi\Z$ by the convergent
determinant identity, including $k=0$ with $p_{-1}=1,p_0=0$. Hence the
elements of this lattice strictly between $l_w$ and $l_w+b$ are precisely
$l_w+bu_m$. Indeed, after subtracting $l_w$ and dividing by $b$ we
obtain $r+m\beta\in(0,1)$ with $r,m\in\Z$, so
$r=-\lfloor m\beta\rfloor$ and $m\ne0$. Comparing the coefficients
of $\xi$ in $l_w+bu_m$ gives the global label $j$. We find
\begin{align*}
 j&=j_w+(-1)^k\big(mq_k+q_{k-1}\lfloor m\beta\rfloor\big),\\
 b(j-j_w)&=(-1)^k(m-bq_{k-1}u_m),\qquad
 \big|b|j|-|m|\big|\le2 .
\end{align*}
In the last inequality we used $|j_w|\le q_k$ and
$b=(q_k+\beta q_{k-1})^{-1}$.

Since $g_{p,m}=h_{|j|}(\xi)/b$, Lemma~\ref{lem:R} and monotonicity give
\begin{equation}\label{eq:S}
 h_{|m|+7}(\beta)\le g_{p,m}\le h_{|m|-7}(\beta)\qquad(|m|>7).
\end{equation}
The lower estimate holds for every $m\ne0$. In fact, for $|m|+7$ the
index $L$ of that lemma satisfies $bL\ge |m|+3>b|j|$. For $|m|-7$
the other index satisfies $bU\le |m|-3<b|j|$.
The two sides at ranks $0$ and $1$ of the rescaled strip will be called
its walls. Any wall coming from a finite gap has absolute label at most
$q_k$, so its height after rescaling is at least $c_0$ by \eqref{eq:HL}.
An exterior wall has infinite height. The bound on the interior
potential used above, together with $1/b\le2q_k$, gives
\begin{equation}\label{eq:C}
 \sup_{[0,1]} V_p\le C_*(\omega),\qquad
 C_*(\omega)=C\prod_{j=-7}^{0}(1+a_j).
\end{equation}
For $k\ge8$ this uses $q_k/q_{k-8}\le\prod_{j=-7}^{0}(1+a_j)$.
For $k<8$ use $h_1\le\log 8$ and the bound on $q_k$ by the product
over the available digits.

\medskip\noindent
\emph{Step 3. A large partial quotient.}
The ordinary child $j$ in \eqref{eq:D} has rescaled rank interval
$[j\beta,(j+1)\beta]$. Choose $\epsilon_0>0$ so small that for all
sufficiently large $a$ both $(j+1)\beta<1/4$ and $j+8\le c/\beta$,
where $c$ is from \eqref{eq:small}. The two bounding slits have heights
at least $h_0$ by \eqref{eq:S} and \eqref{eq:small}. A label strictly
between them must satisfy $|m|>3a/4$. Indeed, smaller positive labels
give grid points and smaller negative labels give ranks at least $1/4$.
For large $a$ we then have $|m|-7\ge\lfloor1/(2\beta)\rfloor$.
The upper estimate in \eqref{eq:S} and \eqref{eq:small} bound $V_p$
throughout this child by $h_0/2$.

Let $z_-<z_+$ be the points where $V_p$ attains its maxima in the two
bounding gaps, in the rescaled energy coordinate. Let $\sigma$ be the
image of $\nu_\xi/b$ under $E\mapsto(E-a_*)/d$. Then
$\sigma([0,1])=1$ and $\sigma([z_-,z_+])=\beta$.
Moreover $V_p(x)=\int\log|x-t|\dd\sigma(t)+(\log d)/b$.
The function
\[
 V_p(x)-\int_{[z_-,z_+]}\log|x-t|\dd\sigma(t)
\]
is concave on $[z_-,z_+]$, as its remaining mass is exterior to this
interval. It is at least $h_0$ at both ends, since the subtracted kernel
is nonpositive there. Its lower bound $h_0$ therefore holds throughout.
If $J$ is the rescaled child and $d'=|J|$, the average of
$\log|x-t|$ over $x\in J$ is at least $\log d'-2$ for every $t\in J$,
by a change of scale. All the subtracted mass is carried by $J$.
Averaging over $J$ yields
\[
 h_0/2\ge h_0+\beta(\log d'-2).
\]
Thus $d'\le\exp(2-h_0/(2\beta))$, which gives \eqref{eq:D} after
increasing $A$.
\end{proof}

\section{A quantitative zero-dimensionality theorem}\label{sec:dos}

The estimate for large digits in \eqref{eq:D} suffices for
Theorem~\ref{th:zero}. We use it before comparing different pasts.
Two probability spaces enter the proof. The first chooses a rank at a
fixed frequency. The second chooses the continued fraction of the
frequency with respect to Lebesgue measure.

\subsection{Conditional rank probabilities}
Fix the future $\beta=x_0$ and a finite past $p$. Write $\Prob_p$ for
normalized Lebesgue measure on the rank interval of $p$ and $\EE_p$
for expectation under this measure. Equivalently, we may use the
normalized restriction of the density of states to the corresponding
energy interval. Endpoints have zero measure. Denote the random
suffix by $v=(b_1,b_2,\ldots)$ and its first $n$ symbols by $v|_n$.
For the ordinary initial state the two possible probabilities of an
$n$-word are $\delta_{n-1}(\beta)$ and $\delta_n(\beta)$. A short
parent has a forced zero, followed by the ordinary construction at
$G\beta$. This is the same law as for an ordinary initial state
conditioned on $b_1=0$, an event of probability $x_0=\beta$.
Consequently, for $n\ge1$ and every legal word,
\[
 \frac1{2q_{n+1}(\beta)}\le\Prob_p([v|_n])
       \le\frac1{x_0 q_n(\beta)} .
\]
Here we used $(2q_j)^{-1}\le \delta_{j-1}\le q_j^{-1}$ at $j=n,n+1$.
Since $x_0$ is fixed, the denominator limit in Section~\ref{sec:holder}
gives, for almost every $\beta$,
\begin{equation}\label{eq:mass}
 \log q_n(\beta)=\Lambda n+o(n),\qquad
 \log\Prob_p([v|_n])=-\Lambda n+o(n)
\end{equation}
uniformly in $v,p$. In the empty past the probability in
\eqref{eq:mass} is $\nu_\beta(I_{v|_n}^{\beta})$.

\begin{lem}[An exponential moment for contraction]\label{lem:moment}
Put $Y_n=-\log L_p(v|_n)$. With absolute constants $A,c',p_0>0$,
for every $n\ge2$, $t>0$, every irrational future and every past,
\begin{equation}\label{eq:DOSmoment}
 \EE_p e^{-tY_n}\le
 \exp\left\{-\frac{p_0}{2}
    \sum_{\substack{2\le i\le n\\a_i\ge A}}
       (1-e^{-c'ta_i})\right\}.
\end{equation}
\end{lem}
\begin{proof}
Let $\mathcal A_i$ record the first $i$ rank digits, with
$\mathcal A_0$ trivial. For $a_i\ge A$, let $X_i$ indicate that the
parent at time $i-1$ is ordinary and that
$1\le b_i\le\lfloor\epsilon_0 a_i\rfloor$, with the constants of
\eqref{eq:D}. Otherwise put $X_i=0$. We may increase $A$ and
decrease $\epsilon_0$ so that all these children are ordinary and
$\lfloor\epsilon_0 a_i\rfloor\ge\epsilon_0a_i/2$.
For $i\ge2$, conditional on $\mathcal A_{i-2}$, the probability of an
ordinary parent at time $i-1$ is at least $1/2$. Indeed, a short
parent forces an ordinary child, while for an ordinary parent the
short child has probability
$1-a_{i-1}x_{i-2}=x_{i-2}x_{i-1}<1/2$. Conditional on an ordinary
parent at time $i-1$, each specified child has probability
$x_{i-1}>1/(a_i+1)$.
Consequently, when $a_i\ge A$,
\[
 \Prob_p(X_i=1\mid\mathcal A_{i-2})\ge p_0
 \quad\text{with, for example, }p_0=\epsilon_0/8.
\]
By multiplying the relative lengths at successive steps and applying
\eqref{eq:D} whenever $X_i=1$, we get $Y_n\ge c'\sum_{i=2}^n a_iX_i$.
Let $\mathcal J$ consist of those indices with $a_i\ge A$ of the
parity carrying at least half the sum in \eqref{eq:DOSmoment}.
This choice depends only on the fixed frequency and on $n,t$. For
$i\in\mathcal J$,
\[
 \EE_p(e^{-c'ta_iX_i}\mid\mathcal A_{i-2})
   =1-(1-e^{-c'ta_i})\Prob_p(X_i=1\mid\mathcal A_{i-2})
   \le 1-p_0(1-e^{-c'ta_i}).
\]
All earlier factors of that parity are $\mathcal A_{i-2}$-measurable.
Conditioning from the largest index downwards therefore gives
\[
 \EE_p e^{-tY_n}\le
 \EE_p\prod_{i\in\mathcal J}e^{-c'ta_iX_i}
 \le\prod_{i\in\mathcal J}\big(1-p_0(1-e^{-c'ta_i})\big).
\]
The choice of $\mathcal J$ and $1-z\le e^{-z}$ prove the lemma.
\end{proof}

\subsection{A lower bound at every large depth}
We now vary the frequency. In the next lemma $\Prob$ and $\EE$ refer
to Lebesgue measure on $(0,1)$. The proof uses a conditional bound
for one digit at a time.

\begin{lem}\label{lem:ndigits}
There is an absolute $b>0$ such that, for almost every $\beta$ and
every sufficiently large $n$,
\begin{equation}\label{eq:ndigits}
 \sum_{i=2}^n\ind_{\{a_i\ge A\}}\min\{a_i,\sqrt n\}
     \ge b n\log n .
\end{equation}
\end{lem}
\begin{proof}
Let $\mathcal D_{i-1}$ be the sigma-field generated by the first $i-1$
continued fraction digits. Under Lebesgue measure the conditional
density of $x=G^{i-1}\beta$ is
\[
 \frac{1+y}{(1+yx)^2},\qquad
 y=q_{i-2}/q_{i-1}\in[0,1].
\]
This follows by differentiating the inverse branch
$(p_{i-1}+p_{i-2}x)/(q_{i-1}+q_{i-2}x)$ and normalizing.
The density is at least $1/2$. Hence
$\Prob(a_i=j\mid\mathcal D_{i-1})\ge 1/(2j(j+1))$.
For fixed $n$ put $Z_{i,n}=\ind_{\{a_i\ge A\}}\min(a_i,\sqrt n)/\sqrt n$.
Summing over $A\le j\le\lfloor\sqrt n\rfloor$ gives, with an
absolute $b_1>0$ and all large $n$,
\[
 \EE(Z_{i,n}\mid\mathcal D_{i-1})\ge b_1\,\frac{\log n}{\sqrt n}.
\]
Since $0\le Z_{i,n}\le1$, the inequality
$1-e^{-z}\ge(1-e^{-1})z$ for $z\in[0,1]$ yields
\[
 \EE(e^{-Z_{i,n}}\mid\mathcal D_{i-1})
 \le 1-(1-e^{-1})b_1\frac{\log n}{\sqrt n}.
\]
Iterating from $i=n$ to $i=2$ gives
$\EE\exp(-\sum_{i=2}^n Z_{i,n})\le\exp(-b_2\sqrt n\log n)$
for some $b_2>0$.
The probability of failure of \eqref{eq:ndigits}, with $b=b_2/2$,
is at most $\exp(-b\sqrt n\log n)$ by Markov's inequality. Sum over
all $n$ and apply the Borel--Cantelli lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:zero}]
Fix a frequency satisfying \eqref{eq:mass} and \eqref{eq:ndigits}.
Take the empty past and $t=n^{-1/2}$ in \eqref{eq:DOSmoment}.
For $z\ge0$ one has
$1-e^{-c'z}\ge(1-e^{-c'})\min(z,1)$. Thus for some absolute
$b_3>0$ and all large $n$,
\[
 \EE_\varnothing e^{-Y_n/\sqrt n}
       \le e^{-2b_3\sqrt n\log n},\qquad
 \Prob_\varnothing\{Y_n\le b_3 n\log n\}
       \le e^{-b_3\sqrt n\log n}.
\]
A second application of Borel--Cantelli, this time in the rank
variable, shows that for $\nu_\beta$-almost every $E$ the cylinder
$I_n(E)$ containing $E$ satisfies, eventually,
\[
 |I_n(E)|\le 8 e^{-b_3 n\log n},
 \qquad \nu_\beta(I_n(E))\ge e^{-2\Lambda n}.
\]
For $R=\log(1/r)$ sufficiently large take
$n=\lceil 3R/(b_3\log R)\rceil$. Then $b_3 n\log n>R+\log 8$,
so $I_n(E)\subset B(E,r)$. Hence
\[
 -\log\nu_\beta(B(E,r))\le -\log\nu_\beta(I_n(E))
 \le2\Lambda n\le C R/\log R .
\]
This proves \eqref{eq:rate} at every sufficiently small radius.
Division by $R$ shows that $F_\beta(0,0)$ has full $\nu_\beta$-measure.

We next show that this set has packing dimension zero. For $\eta>0$
write it as the countable union of subsets on which $\nu_\beta(B(E,2^{-j}))\ge 2^{-j\eta}$ for every
$j$ beyond a fixed index. A family of disjoint such balls has at most
$2^{j\eta}$ members. A maximal family covers the subset after the
radii are doubled, so each subset has upper box dimension at most
$\eta$. Countable stability of packing dimension and then
$\eta\downarrow0$ prove the claim. Since $F_\beta(0,0)$ is Borel
and $\dH\le\dP$, both measure dimensions vanish.
\end{proof}

\begin{cor}[An individual frequency criterion]\label{cor:det}
The exact dimension and both measure dimensions are zero whenever
\[
 \limsup_{n\to\infty}\frac{\log q_n}{n}<\infty,\qquad
 \lim_{M\to\infty}\liminf_{n\to\infty}
       \frac1n\sum_{i=2}^n \min(a_i,M)=\infty .
\]
\end{cor}
\begin{proof}
For $t=1/M$ the exponent on the right of \eqref{eq:DOSmoment} is at
most $-c t(\sum_{i=2}^n\min(a_i,M)-An)$ with an absolute $c>0$.
Given an integer $L>0$, choose $M$ so that this is at most $-2Ltn$
eventually. Markov's inequality and Borel--Cantelli give $Y_n>Ln$
eventually at almost every rank. Intersect these sets over $L$.
The first assumption bounds the negative log mass of every cylinder
by $C_\beta n$ eventually. Taking
$n=\lceil(\log(1/r)+\log 8)/L\rceil+1$ gives
$d_+\le C_\beta/L$. Let $L\to\infty$ and apply the covering argument
above.
\end{proof}

\begin{cor}[A common carrier for vector spectral measures]\label{cor:vector}
For every frequency in Theorem~\ref{th:zero}, for almost every
$\theta$ the spectral projection of $H_{\alpha,\theta}$ onto
$F_\alpha(0,0)$ is the identity. In particular all nonzero vector
spectral measures of these operators have Hausdorff and packing
dimensions zero.
\end{cor}
\begin{proof}
The set $A=\R\setminus F_\alpha(0,0)$ is Borel, since dyadic radii
suffice in the two local dimensions. By covariance and invariance of
Lebesgue measure under translations, for every $j\in\Z$,
\[
 \int_{\TT}\|\ind_A(H_{\alpha,\theta})\delta_j\|^2\dd\theta
       =\nu_\alpha(A)=0 .
\]
Outside a single null set of phases the projection annihilates every
basis vector. The assertion follows from the packing dimension
estimate in the proof of Theorem~\ref{th:zero}.
\end{proof}
The exponents defining the carrier are those of the phase average.
This argument gives no formula for the individual level sets of a
fixed vector spectral measure.

\section{The distribution of high real levels}\label{sec:coarea}

\subsection{Estimates at rational frequencies}
For $x=A/Q$ let $\lambda_1<\dots<\lambda_Q$ be the zeros of
$\mathcal P$ and put
\[
 C_j=\max_{[\lambda_j,\lambda_{j+1}]}|\mathcal P|,\qquad
 \ell(j)=\min\{|l|:lA\equiv j\pmod Q\}\quad(1\le j<Q).
\]
Set $g=\log|\mathcal P|$ with $\log0=-\infty$. At a rational
frequency we use two different measures. We describe first the
equilibrium measure of the phase union, and then the density of states
needed for passage to irrational frequencies.
The Green function $V$ of $\mathbb C\setminus\Sigma_x$ with pole
at infinity has real restriction
\begin{equation}\label{eq:V}
 V(E)=Q^{-1}\arccosh\big(\max\{1,|\mathcal P(E)|/4\}\big).
\end{equation}
Indeed all inverse images of $(-4,4)$ are real by
Section~\ref{sec:inputs}. The same holds at the endpoints by continuity
of the roots. Composing the Green function of $\mathbb C\setminus[-4,4]$
with $\mathcal P$ gives a positive harmonic function off $\Sigma_x$
vanishing continuously on it. Its growth is $Q\log|z|+O(1)$ at
infinity, which accounts for the factor $1/Q$. The equilibrium
probability $\mu$ is the equal-weight pullback of the arcsine law on
$[-4,4]$ by the $Q$ real inverse branches. Thus each band has mass
$1/Q$ and
\[
 V(z)=\int\log|z-u|\dd\mu(u)-Q^{-1}\log2.
\]
Indeed, integrating the logarithm of the modulus in the factorization
$\mathcal P(z)-t=\prod_{i=1}^Q(z-E_i(t))$ against
$\dd t/(\pi\sqrt{16-t^2})$ gives the formula, since the potential
of this arcsine law equals $\log2$ on $[-4,4]$. We emphasize that
$V$ vanishes on the bands, whereas $U_x$ need not.

\begin{lem}[Transfer to a rational frequency]\label{lem:rational}
Let $l\ge1$. If $h_l(\xi)\ge H$ for all irrational $\xi$ sufficiently
close to $x$, then $\ell(j)=l$ implies $\log C_j\ge QH$.
If instead $h_l(\xi)\le H$ there, then $\ell(j)\ge l$ implies
$\log C_j\le QH+\log4$. In both assertions approximation from a
single side suffices.
\end{lem}
\begin{proof}
By translation covariance, the phase integral in \eqref{eq:dosdef}
has the same value at every site. Averaging over one period and
applying the Floquet transform gives
\[
 \int f\dd\nu_x
 =\frac1Q\int_\TT\int_0^{2\pi}
   \operatorname{tr} f(H_{x,\theta}^{(Q)}(\varphi))
   \,\frac{\dd\varphi}{2\pi}\dd\theta ,
\]
where $H_{x,\theta}^{(Q)}(\varphi)$ denotes the Floquet matrix of
Section~\ref{sec:inputs}. The two cosine terms in the Chambers formula
are independent under these integrations and their sum has law
$\nu_0$. Thus $\nu_x$ is the equal-weight pullback of $\nu_0$ under
the $Q$ inverse branches. In particular $\nu_x$ has no atoms, every
band has mass $1/Q$, and the same factorization as above gives
\[
 Q U_x(E)=\int\log|\mathcal P(E)-t|\dd\nu_0(t)=U_0(\mathcal P(E)).
\]
On the closed rank fiber $N_x^{-1}(j/Q)$ one has
$4\le|\mathcal P(E)|\le C_j$, including the case of two touching bands.
For $|v|\ge4$,
\[
 \log|v|-\log4\le U_0(v)\le\log|v|.
\]
The upper bound follows by Jensen's inequality. For the lower bound,
symmetry gives $U_0(v)-\log|v|=\frac12\int\log(1-t^2/v^2)\dd\nu_0(t)$,
which is nondecreasing in $|v|$, and $U_0(4)\ge0$.

If $\ell(j)=l$, choose the sign with $\{(\pm l)x\}=j/Q$. Any
accumulation point of corresponding irrational maximizers belongs
to that fiber, since $N_\xi\to N_x$ uniformly. Truncating the
logarithmic kernel from below as above gives $H\le U_x(E)$ at this
limit point. Indeed, for each fixed $T$ the truncated kernel
$\max\{\log|E-t|,-T\}$ is jointly continuous on $[-4,4]^2$, so we
can pass to the weak limit while the maximizing energy varies and
then let $T\to\infty$. Consequently
$QH\le U_0(\mathcal P(E))\le\log C_j$.

For the second assertion, if the hypothesis holds then $H\ge0$, so
the case $C_j=4$ is immediate. Otherwise the point
where $|\mathcal P|=C_j$ in this gap has a positive distance from
$\Sigma_x$. This distance stays bounded away from zero for nearby
frequencies, so the potentials converge there. The labels of the
containing irrational gaps must eventually have modulus at least $l$.
Otherwise a constant signed label on a subsequence would tend in rank
to $j/Q$ and contradict $\ell(j)\ge l$. By monotonicity the potentials
at this point are at most $H$. Passing to the limit gives
$\log C_j-\log4\le U_0(C_j)\le QH$, as required.
\end{proof}

For any prefix denominator $r$ of $A/Q$, approximate from a side
on which the prefix persists. Lemmas~\ref{lem:R} and \ref{lem:rational}
give
\begin{equation}\label{eq:ratbounds}
 \ell(j)\le r\ \Longrightarrow\ \log C_j\ge c_0 Q/r,\qquad
 \ell(j)\ge10r\ \Longrightarrow\ \log C_j\le C_0 Q/r+\log4 .
\end{equation}
As $0\le\log C_j-\arccosh(C_j/4)\le\log4$, the first inequality
gives a genuine gap of $V$-height at least $c_0/(2r)$ whenever
$Q/r$ is sufficiently large. This passage to a rational frequency
requires no continuity estimate uniform in the denominator.

\subsection{Continuation of the even coarea law}

The next proposition converts the inside-band limit \eqref{eq:Zhao}
into information on the gaps of the rational spectrum.

\begin{prop}\label{prop:real}
Along every sequence of reduced fractions with $Q\to\infty$,
\begin{equation}\label{eq:real}
 D_Q(s)\dd s:=Q\sum_{\substack{E\in\R\\g(E)=s}}
 \frac{\dd s}{|g'(E)|}
 \ \longrightarrow\ D(s)\dd s,\qquad
 D(s)=\frac{16}{\pi}\mathbf K(4e^{-s})
\end{equation}
against continuous functions compactly supported in $(\log4,\infty)$.
The limit is nonincreasing and $D(s)\ge8$. For an absolute constant
$C$ and each fixed $S\ge2$,
\begin{equation}\label{eq:total}
 \limsup_{Q\to\infty} Q\,|\{E\in\R:g(E)\le S\}|\le C(1+S),
\end{equation}
where $|\cdot|$ denotes Lebesgue measure.
\end{prop}
\begin{proof}
\emph{Step 1. Holomorphic continuation.}
For $Q\ge2$ define in $\HH$
\[
 R_Q(z)=\frac{Q}{2\pi\ii}\int_\R
 \left(\frac1{\mathcal P(E)-z}-\frac1{\mathcal P(E)+z}\right)\dd E .
\]
This agrees on the upper half-disk with the holomorphic extension
in \eqref{eq:Zhao}. To see this, fix $-4<t<4$. For $z$ near $t$
with $\Im z>0$, the upper half-plane roots of $\mathcal P(E)=z$
are precisely those coming from increasing inverse branches at $t$.
The residue theorem for the first term, with factor $1/(2\pi\ii)$,
yields their sum of inverse derivatives. At $t$ the sum of all signed
inverse derivatives is zero, by the residue at infinity. The increasing
branches therefore contribute $\rho(t)/2$. Similarly, for
$\mathcal P(E)=-z$ the upper half-plane roots come from the decreasing
branches at $-t$ and contribute $-\rho(-t)/2$ before subtraction.
The residue sums extend holomorphically through a neighborhood of each
$t$, giving the asserted identity by analytic continuation.

\medskip\noindent
\emph{Step 2. Convergence in the upper half-plane.}
Put $R_Q^{\rm re}(t)=Q(\rho(t)+\rho(-t))/2$ at all real regular
values of both signs. This locally integrable density is defined using
real preimages only. With $\Pi_y(t)=y/(\pi(t^2+y^2))$, changes of
variables on monotonicity intervals give
\[
 \Re R_Q(x+\ii y)=(\Pi_y* R_Q^{\rm re})(x)>0 .
\]
The Cayley transforms $(R_Q-1)/(R_Q+1)$ form a normal family on
$\HH$. Every subsequential limit agrees on the upper half-disk with
the transform of $(2/\pi)\mathbf K(z/4)$ by \eqref{eq:Zhao}. The
integral defining $\mathbf K(z/4)$ extends holomorphically to $\HH$,
with square root positive at the origin and reciprocal of positive real
part there and throughout $\HH$. Uniqueness of the limit and inversion
of the Cayley transform give local uniform convergence on all of $\HH$.
In particular,
\[
 \sup_Q\int_\R\frac{R_Q^{\rm re}(t)}{1+t^2}\dd t
 =\pi\sup_Q\Re R_Q(\ii)<\infty
\]
along the sequence under consideration.

\medskip\noindent
\emph{Step 3. Weak convergence of the boundary measures.}
For $\phi\in C_c^\infty(\R)$ we have
$\sup_t(1+t^2)|(\Pi_y*\phi)(t)-\phi(t)|\to0$ as $y\downarrow0$.
Indeed the convergence on compact sets follows from the approximate
identity, and off a sufficiently large compact set the convolution is
$O_\phi(y/t^2)$. Consequently the error in replacing
$\int\phi R_Q^{\rm re}$ by $\int\phi(t)\Re R_Q(t+\ii y)\dd t$ tends
to zero uniformly in $Q$. Indeed, by Fubini's theorem the difference
is the integral of $\phi-\Pi_y*\phi$ against $R_Q^{\rm re}(t)\dd t$,
and Step~2 bounds the masses with weight $(1+t^2)^{-1}$. We can
take $Q\to\infty$ first at fixed $y$ and then $y\downarrow0$.
For this last passage, note that
\[
 |1-(t+\ii y)^2\sin^2\theta/16|\ge |1-t^2\sin^2\theta/16|.
\]
The reciprocal square root of the right-hand side is integrable over
the product of any bounded $t$-interval with $[0,\pi/2]$. Indeed for
small $\sin\theta$ it is uniformly bounded there, and otherwise the
substitution $v=t\sin\theta/4$ reduces the $t$-integral to one with
integrable square-root singularities at $\pm1$. Dominated convergence
therefore gives
\[
 \lim_{Q\to\infty}\int_\R \phi(t)R_Q^{\rm re}(t)\dd t
   =\frac2\pi\int_\R\phi(t)\Re\mathbf K((t+\ii0)/4)\dd t .
\]
Uniform bounds on compact masses extend this identity to all
continuous compactly supported tests.

\medskip\noindent
\emph{Step 4. The density in the logarithmic variable.}
For $t>4$ the boundary real part comes only from $\sin\theta<4/t$.
Setting $\sin\theta=(4/t)\sin\varphi$ on this part gives
\[
 \Re\mathbf K((t+\ii0)/4)=(4/t)\mathbf K(4/t).
\]
On a regular level $g(E)=s$ we have
$|g'(E)|=e^{-s}|\mathcal P'(E)|$. Hence
$D_Q(s)=2e^s R_Q^{\rm re}(e^s)$ almost everywhere. Changing variables
$t=e^s$ in Step~3 gives \eqref{eq:real} with density
$2e^s(2/\pi)(4e^{-s})\mathbf K(4e^{-s})$.
Its monotonicity and lower bound follow from the integral for
$\mathbf K$. The limiting measure on the full $t$-axis
has a locally integrable density and hence no atoms. We can therefore use fixed
bounded intervals as test sets. Finally,
\[
 Q|\{g\le S\}|=2\int_0^{e^S}R_Q^{\rm re}(t)\dd t .
\]
The limiting integral up to $e^2$ is finite, and the remainder tends
to $\int_2^S D(s)\dd s\le D(2)(S-2)$. This proves \eqref{eq:total}.
\end{proof}

\begin{rem}
The finite densities may have integrable singularities at critical
levels. All applications of \eqref{eq:real} below use interval averages
with endpoints fixed as $Q\to\infty$.
\end{rem}

\section{Contraction along scales with bounded digits}\label{sec:gain}
In the proof of Theorem~\ref{th:jump} we shall need a length estimate
stronger than \eqref{eq:M}. In addition to the ratio of the masses
of two nested intervals, we need a factor that decays exponentially
in the number of intermediate scales at which the potential is
comparable to the mass. We first prove the estimate for one such
scale. We use the notation of Lemma~\ref{lem:local}, so that
$|I|=d$ and $\mu(I)=b$.

\begin{lem}[Gain at one scale]\label{lem:gain}
Suppose $cb\le\sup_I V\le Cb$ for $0<c\le C$. For $x\in I$ set
$A_x(y)=V(x+\ii y)/y$, $y>0$. Then $A_x$ is nonincreasing and
\[
 A_x(d)\asymp b/d,\qquad A_x(d/2)\ge(1+\eta)A_x(d),
\]
where $\eta>0$ and the comparison constants depend only on $c,C$.
\end{lem}
\begin{proof}
Choose $x_0\in I$ with $V(x_0)\ge cb/2$. Vertical monotonicity of the
logarithmic kernel gives $V(x_0+\ii\tau d)\ge cb/2$ for $0<\tau<1$.
For $|t-x_0|\ge d$ the ratio of the Poisson kernels at heights
$\tau d$ and $d$ is
\[
 \tau\frac{(t-x_0)^2+d^2}{(t-x_0)^2+\tau^2d^2}\le 2\tau .
\]
By \eqref{eq:heightup}, the part of the Poisson integral for
$V(x_0+\ii\tau d)$ over this set is at most $2C_1\tau b$, where
$C_1$ denotes the constant in that estimate with $M=C$. Fix $\tau$
so small that this is at most $cb/4$. The Poisson kernel is bounded
above by $(\pi\tau d)^{-1}$. It follows that
\[
 \int_{|t-x_0|\le d} V(t)\dd t\ge \frac{\pi\tau c}{4}\,bd.
\]
For $x\in I$ and $|t-x_0|\le d$ we have $|t-x|\le2d$. The formula
\[
 A_x(y)=\frac1\pi\int_\R\frac{V(t)}{(x-t)^2+y^2}\dd t
\]
gives monotonicity since $V\ge0$. It also gives
$A_x(d)\ge c' b/d$, while \eqref{eq:heightup} gives the reverse
bound. On the same set of $t$ we have
\[
 \frac{1}{(x-t)^2+d^2/4}-\frac{1}{(x-t)^2+d^2}
 =\frac{3d^2/4}{((x-t)^2+d^2/4)((x-t)^2+d^2)}
 \ge\frac{3}{85d^2}.
\]
The difference is nonnegative elsewhere. Integrating gives
$A_x(d/2)-A_x(d)\ge c'' b/d$, which proves the assertion.
\end{proof}

\subsection{Windows cut out by labels}
For the rest of this section $x$ denotes a frequency. Let $r=q_i$
be a convergent denominator of $x$. If $x$ is irrational, remove
from the convex hull of $\Sigma_x$ the open gaps with labels
$1\le |j|\le r$. Call the remaining closed intervals the
\emph{windows of level $i$}. Here $V=U_x$ and $\mu=\nu_x$.
If $x=A/Q$ is rational, take $V$ and $\mu$ as in \eqref{eq:V} and
remove the open gaps for which $\ell(j)\le r$. We use these windows
only when $Q/r$ is sufficiently large to ensure by
\eqref{eq:ratbounds} that all the indicated gaps are open.

In either case the ranks of the cuts, with the two extreme ranks
included, are
\[
 \{0,1\}\cup\big\{\{jx\}:1\le |j|\le r\big\}.
\]
Indeed, in the rational case the rank of the $j$th gap is $j/Q$
because each band has equilibrium mass $1/Q$, and
$j/Q=\{lx\}$ whenever $lA\equiv j\pmod Q$. In particular, the mass
of a window is the distance between two successive ranks.

We recall two estimates for these ranks. The points $\{jx\}$,
$0\le j<r$, form a $2/r$-net of the circle. Indeed, they are at
distance at most $1/r$ from the corresponding points of the grid
$\{jp_i/r\}$, which has mesh $1/r$. Also, by best approximation,
\[
 \|h x\|_{\R/\Z}\ge |q_{d-1}x-p_{d-1}|
 \ge \frac{1}{q_d+q_{d-1}}\qquad (0<|h|<q_d).
\]
Both estimates apply to finite continued fractions as long as the
convergents in question exist.

\begin{lem}\label{lem:good}
There is a fixed integer $L$ with the following property. Suppose
the digits $a_{i-L},\ldots,a_{i+L}$ exist and are bounded by $M$.
In the rational case assume also that $Q/q_{i+L}$ is sufficiently
large. Every window $I$ of level $i$ satisfies
\[
 c_M/r\le\mu(I)\le C_M/r,\qquad c_M/r\le\sup_I V\le C_M/r .
\]
Call such a level good. There is an integer $L_M$ such that for two
good levels separated by at least $L_M$ digits, any window of the
later level contained in a window of the earlier level has at most
half its length.
\end{lem}
\begin{proof}
Choose fixed positive integers $l,l',l''$ such that
\[
 q_{i+l}>2r,\qquad q_{i+l+l'}>20q_{i+l},\qquad
 10q_{i-l''}\le r .
\]
The recurrence for the denominators allows us to make these choices
independently of $x$ and $i$ by Fibonacci growth. Take
$L=\max\{l+l',l''\}$. The net estimate bounds the rank width of a
window by $4/r$. The difference of two labels used in the cuts has
modulus at most $2r<q_{i+l}$. Hence the separation estimate, also
applied to the extreme ranks, gives
\[
 \frac{1}{2q_{i+l}}\le\mu(I)\le\frac4r .
\]

At level $i+l+l'$ the rank mesh is at most
$4/q_{i+l+l'}<1/(2q_{i+l})$. Thus some new cut lies strictly inside
the rank interval of $I$. Its gap has height at least
$c_0/(2q_{i+l+l'})$ by \eqref{eq:HL} in the irrational case and
by \eqref{eq:ratbounds} and \eqref{eq:V} in the rational case.
Conversely, every gap internal to $I$ has label modulus greater than
$r\ge10q_{i-l''}$. The upper bounds in the same formulas, together
with $V=0$ on $\Sigma_x$, show that $\sup_I V\le C/q_{i-l''}$.
All the denominators used here are comparable to $r$ since
$q_j/q_{j-1}\le1+a_j$ on the prescribed block.

Finally, let $J\subset I$ be a window at a later good level with
denominator $r'$. The estimates just proved give
\[
 m=\frac{\mu(J)}{\mu(I)}\le C'_M\frac{r}{r'},\qquad
 H=\frac{\sup_J V}{\mu(I)}\le C'_M\frac{r}{r'}.
\]
Choose the separation $L_M$ so large that Fibonacci growth forces
$12(H+2m)/(1-m)\le1/8$. Then \eqref{eq:mesh} gives $|J|\le |I|/2$.
\end{proof}

Now suppose $I_0\supset\cdots\supset I_b$ are windows at good
levels separated by at least $L_M$, with denominators
$r_0,\ldots,r_b$. Fix an energy $E\in I_b$. By
Lemmas~\ref{lem:gain} and~\ref{lem:good}, for $0\le j<b$,
\[
 A_E(|I_{j+1}|)\ge A_E(|I_j|/2)
 \ge (1+\eta_M)A_E(|I_j|).
\]
Since $A_E(|I_j|)\asymp_M (r_j|I_j|)^{-1}$ at both ends of the
chain, iteration gives
\begin{equation}\label{eq:extra}
 |I_b|\le C_M(1+\eta_M)^{-b}\frac{r_0}{r_b}|I_0|.
\end{equation}
In Section~\ref{sec:jump} we shall sum lengths over the initial
windows. The factor $(1+\eta_M)^{-b}$ will then give the required
strict improvement over the denominator ratio.

\section{Successive gap heights}\label{sec:jump}

\begin{thm}\label{th:jump}
For almost every irrational $\beta\in(0,1)$ there exist $\zeta>0$
and $C_\beta<\infty$ such that
\[
 0\le \frac{h_m(\beta)}{h_{m+1}(\beta)}-1\le C_\beta m^{-\zeta}
 \qquad(m\ge1).
\]
\end{thm}

Suppose that two successive heights $h_m(\beta)$ and $h_{m+1}(\beta)$
differ by a fraction of $h_{m+1}(\beta)$ that decays more
slowly than any fixed negative power of $m$ along a subsequence. We approximate
$\beta$ by a rational tail and prepend a long string of ones.
Interlacing then confines all peaks of the Chambers polynomial in a
certain range of heights to two short intervals of signed labels.
By \eqref{eq:extra} the corresponding intervals in energy have small
total length.

For the reverse bound, observe that the contribution of any inverse
branch of $g$ to the coarea density increases as long as the branch
persists. The limiting density in \eqref{eq:real} is nonincreasing.
Consequently, a definite contribution must come from the branches
which disappear in the chosen range. We first quantify this observation
independently of the assumed difference of heights.

\subsection{A lower bound on the contribution of disappearing branches}
Fix an irrational $\beta$ with $\log q_i(\beta)=\Lambda i+o(i)$
and write $q_i=q_i(\beta)$. Let $q_k\le m<q_{k+1}$.
For each fixed integer $j$ we have
\begin{equation}\label{eq:fixedshifts}
 \log m=\Lambda k+o(k),\qquad q_{k+j}/m=e^{o(k)}.
\end{equation}
Here and below $X=e^{o(k)}$ for a positive quantity means that
$|\log X|/k\to0$. In upper and lower bounds we write $e^{o(k)}$ and $e^{-o(k)}$,
respectively, with $o(k)$ chosen nonnegative. The errors can be chosen
in terms of $\beta,k$ and fixed parameters only.

Take a reduced rational $\beta'=r/B$ with the same first $2k$
digits as $\beta$ and $B\ge e^k q_{2k}$. Prepend $N$ digits equal
to one to $\beta'$ to obtain a reduced fraction $A/Q$. Denote its
convergent denominators by $r_i$ and put
\[
 D_N=r_N+\beta' r_{N-1},\qquad Q=B D_N,\qquad Y=B/m.
\]
Indeed the numerator and denominator obtained by concatenation are
coprime by the convergent determinant identity. If $s_i/q_i$ denotes
the $i$th convergent of the common tail up to depth $2k$, then
$r_{N+i}=r_Nq_i+r_{N-1}s_i$. Thus
\begin{equation}\label{eq:concat}
 r_N\le D_N\le2r_N,\qquad
 r_N q_i\le r_{N+i}\le 2r_N q_i\quad(0\le i\le2k).
\end{equation}
We use $g,\lambda_j,C_j$ at frequency $A/Q$.

For $0<a<c$ put $\mathcal J=[aY,cY]$. Between consecutive zeros
of $\mathcal P$, the function $g$ is strictly concave, tends to
$-\infty$ at both ends, and has a single maximum $\log C_j$.
If $\log C_j\in\mathcal J$, call the interval
$(\lambda_j,\lambda_{j+1})$ exceptional. On $\mathcal J$ denote the
part of $D_Q$ contributed by the exceptional intervals by
$D_Q^{\rm bad}$. The two outer inverse branches and the pairs of
inverse branches with $\log C_j>cY$ persist throughout $\mathcal J$.
They give the remaining part $T_Q=D_Q^{\rm per}$. Thus
$D_Q=T_Q+D_Q^{\rm bad}$ almost everywhere on $\mathcal J$.

\begin{lem}\label{lem:loss}
Fix constants $a_*,c_*>0$ and an integer $j_0\ge0$. Suppose that
\[
 a\ge a_*m/q_{k+1},\qquad c\le c_*m/q_{k-j_0},\qquad 0<a<c .
\]
For all sufficiently large $k$, if $m,\beta',a,c$ are fixed as above
before $N\to\infty$, then for all sufficiently large $N$ we have
\begin{equation}\label{eq:loss}
 \begin{aligned}
 Q\sum_{\log C_j\in\mathcal J}(\lambda_{j+1}-\lambda_j)
 &\ge \int_{\mathcal J}D_Q^{\rm bad}(s)\dd s\\
 &\ge Y e^{-o(k)}\min\{c-a,(c-a)^2\}.
 \end{aligned}
\end{equation}
The exponent error is independent of $B,N,m,a,c$. The threshold
for $N$ may depend on all the fixed data.
\end{lem}
\begin{proof}
The first inequality follows by changing variables on the two
monotonicity intervals of each exceptional interval. To prove the
second, we first bound the number of branches at the observed levels
relative to the number of nearby roots.

\medskip\noindent
\emph{Step 1. Roots and inverse branches in a sublevel component.}
Choose a fixed $C_2>\max\{c_*,2C_0+3\}$ and put
$S=C_2 B/q_{k-j_0}$. Then $S>cY$, $S/Y=e^{o(k)}$ and
$aY\ge a_* B/q_{k+1}\to\infty$. Let $J$ range over the connected
components of $\{E\in\R:g(E)<S\}$. We claim that
\begin{equation}\label{eq:count}
 \begin{aligned}
 \#\{\lambda_i\in J\}&\ge Ye^{-o(k)},&
 \sup_{s\in\mathcal J}\#\{E\in J:g(E)=s\}&\le e^{o(k)},\\
 \sum_J|J|&\le e^{o(k)}Y/Q .
 \end{aligned}
\end{equation}
For the length bound, fix $k,\beta'$ and apply \eqref{eq:total}
at the fixed level $S$ as $N\to\infty$. This gives
$Q\sum_J|J|\le 2C(1+S)$ for all sufficiently large $N$, which
suffices since $S\to\infty$ with $k$ and $S/Y=e^{o(k)}$.

Two consecutive roots are separated into different components
exactly when their intervening peak has $\log C_j\ge S$.
Choose $j_1>j_0$ fixed and large enough that
\[
 \frac{c_0 B}{2q_{k-j_1}}> S,
\]
which is possible by the lower bound on denominator growth over
$j_1-j_0$ digits. By \eqref{eq:ratbounds} and \eqref{eq:concat},
all peaks with $\ell(j)\le r_{N+k-j_1}$ separate components.
On the other hand, every peak reaching $aY$ has
$\ell(j)<10r_{N+k+j_2}$ for a suitable fixed $j_2\ge1$. Indeed choose
$j_2$ with $q_{k+j_2}/q_{k+1}>8C_0/a_*$ and use
\[
 C_0 Q/r_{N+k+j_2}+\log4
 \le 2C_0 B/q_{k+j_2}+\log4<aY
\]
for all large $k$. All the denominators used in these applications
of \eqref{eq:ratbounds} belong to the common prefix. Indeed the
shifts are fixed and $k+j_2<2k$ once $k$ is large.

Choose a further fixed $j_3>j_2$ with
$r_{N+k+j_3}>20r_{N+k+j_2}$ and take $k$ large enough that
$k+j_3<2k$. The ranks $j/Q$ of all peaks reaching $aY$, together with
$0,1$, have successive distances on the line at least
$1/(2r_{N+k+j_3})$ by the separation bound of
Section~\ref{sec:gain}. To see this, represent each rank by
$\{lA/Q\}$ with $|l|=\ell(j)$ and include the zero label for the
extreme ranks. Two different ranks modulo one have label difference
of modulus less than $20r_{N+k+j_2}<r_{N+k+j_3}$.
The ranks of the separating peaks together with $0,1$ have mesh at
most $4/r_{N+k-j_1}$ by the net estimate there.
The number of roots in a component is $Q$ times the difference
of the corresponding successive separating ranks, counting the two
extremes as ranks $0,1$. It is at least
\[
 \frac{Q}{2r_{N+k+j_3}}\ge\frac{B}{4q_{k+j_3}}\ge Ye^{-o(k)} .
\]
At most $1+8r_{N+k+j_3}/r_{N+k-j_1}$ internal peaks in that
component reach $aY$. Each gives at most two solutions at a given
level, and there is at most one further solution on either end.
This proves \eqref{eq:count} by \eqref{eq:fixedshifts} and
\eqref{eq:concat}.

\medskip\noindent
\emph{Step 2. Growth of the persistent contribution.}
For each persistent branch $E_i(s)$ put
$w_i(s)=1/|g'(E_i(s))|$. Since $s\le cY<S$, its image lies in
one component $J_i$ of $\{g<S\}$. Differentiating
$g(E_i(s))=s$ and using $E_i'=1/g'(E_i)$ gives, on either
orientation of the branch,
\[
 w_i'(s)=-g''(E_i(s))w_i(s)^3.
\]
The factorization of $\mathcal P$ and \eqref{eq:count} imply
\[
 -g''(E_i(s))
 =\sum_{\ell=1}^Q |E_i(s)-\lambda_\ell|^{-2}
 \ge \frac{\#\{\lambda_\ell\in J_i\}}{|J_i|^2}
 \ge Ye^{-o(k)}|J_i|^{-2}.
\]
Evaluating all the persistent branches at a single interior level
of $\mathcal J$ shows that each component occurs at most $e^{o(k)}$
times among the $J_i$. Thus $\sum_i|J_i|\le e^{o(k)}Y/Q$.
By H\"older's inequality,
\[
 \Big(\sum_i w_i\Big)^3
 \le \Big(\sum_i w_i^3/|J_i|^2\Big)\Big(\sum_i |J_i|\Big)^2.
\]
Since $T_Q=Q\sum_iw_i$, we obtain
\begin{equation}\label{eq:growth}
 T_Q'\ge QYe^{-o(k)}\frac{(\sum_i w_i)^3}{(\sum_i|J_i|)^2}
       \ge \frac{e^{-o(k)}}{Y}T_Q^3 .
\end{equation}
All exponent errors so far involve fixed shifts of $q_k$ in
\eqref{eq:fixedshifts} and absolute or fixed constants. In particular
the last lower coefficient can be taken to be $\epsilon_k/Y$,
where $0<\epsilon_k\le1$ and $\log\epsilon_k=o(k)$ independently
of $\beta',m,a,c,N$.

\medskip\noindent
\emph{Step 3. Comparison of the two averages.}
Write $d=c-a$ and let $\langle\cdot\rangle_l$ and
$\langle\cdot\rangle_r$ be the averages over the first and last
quarters of $\mathcal J$, each of length $dY/4$. For fixed
$k,m,\beta',a,c$ the endpoints do not depend on $N$ and lie above
$\log4$. They have zero mass for $D(s)\dd s$. Consequently,
\eqref{eq:real} and the monotonicity of $D$ give
\[
 \lim_{N\to\infty}\langle D_Q\rangle_l\ge8,\qquad
 \lim_{N\to\infty}
 \big(\langle D_Q\rangle_r-\langle D_Q\rangle_l\big)\le0 .
\]
Take $N$ so large that the left average is at least $7$ and the
difference is at most $\epsilon_k d$. If
$\langle D_Q^{\rm bad}\rangle_l\ge3$, the desired estimate follows
at once. Otherwise $\langle T_Q\rangle_l\ge4$, and $T_Q\ge4$ on
the middle half of $\mathcal J$ since $T_Q$ is increasing. Its
average on the last quarter is at least its value at the right
endpoint of the middle half, and its average on the first quarter
is at most its value at the left endpoint. Integrating
\eqref{eq:growth} over that half gives
\[
 \langle T_Q\rangle_r-\langle T_Q\rangle_l
 \ge (4^3\epsilon_k/Y)(dY/2)=32\epsilon_k d.
\]
The right average of $D_Q^{\rm bad}$ is nonnegative, so its left
average is at least $31\epsilon_k d$. In either case multiplying
by $dY/4$ gives \eqref{eq:loss}.
\end{proof}

\subsection{Confinement to a short interval of labels}
\begin{proof}[Proof of Theorem~\ref{th:jump}]
Fix $M\ge1$ and a frequency $\beta$ satisfying the L\'evy limit
in \eqref{eq:fixedshifts} for which good levels have positive
asymptotic density. These conditions hold almost everywhere by
ergodicity of the Gauss map, since the bounded digit condition of
Lemma~\ref{lem:good} describes a set of positive Gauss measure.
We suppress the argument $\beta$ of the heights when convenient.

\medskip\noindent
\emph{Step 1. Choice of levels.}
Take $q_k\le m<q_{k+1}$. Choose $j_0$ fixed with
$10q_{k-j_0}\le q_k$. The bounds in \eqref{eq:HL} imply
\[
 c_0/q_{k+1}\le h_{m+1}\le h_m\le C_0/q_{k-j_0}.
\]
Thus both $m h_m$ and $m h_{m+1}$ are $e^{o(k)}$. If the conclusion fails then
along a sequence with $k\to\infty$ we can arrange that
\[
 \delta=m(h_m-h_{m+1})>0,\qquad \delta=e^{o(k)}.
\]
Indeed we can take $m$ arbitrarily large with
$h_m/h_{m+1}-1\ge m^{-\epsilon}$ for successively smaller
$\epsilon\downarrow0$. The lower bound on $m h_{m+1}$ gives
the required lower estimate for $\delta$, and $m h_m$ bounds it
from above. Put
\[
 a=m h_{m+1}+\delta/4,\qquad c=m h_m-\delta/4,\qquad c-a=\delta/2 .
\]

For fixed $k,m$ select $\beta'=r/B$ as above, so close to $\beta$
that all irrational $y$ sufficiently close to $\beta'$ satisfy
\[
 |m h_i(y)-m h_i(\beta)|<\delta/32\qquad(i=m,m+1).
\]
This uses continuity only at $\beta$ with these two labels held
fixed. Take $B$ large enough also to have $\delta Y>100$.
Prepend $N$ ones as before. Since $a\ge c_0m/q_{k+1}$ and
$c\le C_0m/q_{k-j_0}$, Lemma~\ref{lem:loss} gives
\begin{equation}\label{eq:losslower}
 \int_{\mathcal J} D_Q^{\rm bad}(s)\dd s\ge Y e^{-o(k)}
\end{equation}
for all sufficiently large $N$. We show that the opposite bound
holds with an exponential saving in $k$.

\medskip\noindent
\emph{Step 2. Confinement of the labels.}
We claim that
\begin{equation}\label{eq:smallblock}
 \log C_j\in\mathcal J \quad\Longrightarrow\quad
 (m-5)D_N<\ell(j)<(m+6)D_N .
\end{equation}
Fix $N$, and replace $\beta'$ by an irrational $y$ approaching
$\beta'$. Write $\xi$ for the frequency with this tail and the same
prefix, and put $D_N(y)=r_N+y r_{N-1}$. By Lemma~\ref{lem:R} there
is $L\ge(m-4)D_N(y)$ with $h_L(\xi)\ge h_m(y)/D_N(y)$.
If $\ell(j)\le(m-5)D_N$, then $\ell(j)<L$ for all $y$ sufficiently
close to $\beta'$. By monotonicity,
\[
 h_{\ell(j)}(\xi)
 \ge \frac{m h_m(\beta)-\delta/32}{mD_N(y)} .
\]
The fractional linear map from $y$ to $\xi$ is a homeomorphism
between neighborhoods of $\beta'$ and $A/Q$, and preserves
irrationality by unimodularity. We can therefore apply the lower
bound in Lemma~\ref{lem:rational} with any number strictly below
the limit of the right-hand side. Since $Q/D_N=B$, we obtain
\[
 \log C_j\ge \big(m h_m(\beta)-\delta/32\big)Y>cY .
\]
For the other cutoff, Lemma~\ref{lem:R} with $m+1$ gives
$U\le(m+5)D_N(y)$ with $h_U(\xi)\le h_{m+1}(y)/D_N(y)$.
If $\ell(j)\ge(m+6)D_N$, then $\ell(j)>U$ for all $y$ sufficiently
close to $\beta'$. This time the upper bound in
Lemma~\ref{lem:rational}, with $l=\ell(j)$, gives
\[
 \log C_j\le\big(m h_{m+1}(\beta)+\delta/32\big)Y+\log4<aY .
\]
The last inequality uses $\delta Y>100$. Both transfers concern
a fixed rational point, and the interlacing law has been applied
only at irrational frequencies.

\medskip\noindent
\emph{Step 3. Length of the exceptional intervals.}
Each window $I$ of level $N$ contains only a bounded number of
exceptional intervals, with an absolute bound. Indeed
\eqref{eq:smallblock} restricts the signed labels to two blocks of
length $O(r_N)$ by \eqref{eq:concat}. Partition these into a
bounded number of blocks of diameter less than $r_N$. Within each
block distinct ranks have circular separation at least $1/(2r_N)$,
whereas the rank width of $I$ is at most $4/r_N$. Hence each
block contributes at most nine such ranks in $I$.
Since $\ell(j)>r_N$, the gap between $\lambda_j$ and
$\lambda_{j+1}$ has not been removed. These two consecutive roots
belong to adjacent bands. Thus $[\lambda_j,\lambda_{j+1}]$ lies in
a single window. The same containment holds at any level whose
denominator is smaller than $\ell(j)$, provided the required gaps
are open.

Choose $J_0$ fixed so that $2q_{k-J_0}<q_k/4$. Among the good
indices of $\beta$ greater than $L$ and at most $k-J_0$, select
successively the first one at distance at least $L_M$ from the
preceding choice. Let $i_0,i_1$ be the first and last selected indices.
The first is fixed, at least $\gamma k$ indices are selected for
some $\gamma>0$, and $i_1=k-o(k)$. Indeed each selection excludes at
most $L_M-1$ further indices. The last visit to a positive asymptotic
density set before $k-J_0$ is $k-o(k)$, by comparing the counting
function at $k-J_0$ and at $(1-\epsilon)k$ for each $\epsilon>0$.
That visit is less than $L_M$ indices past $i_1$.

All the translated levels $N+i$ so selected are good. Their digit
neighborhoods occur in the first $2k$ tail digits, and
$Q/r_{N+i+L}\ge B/(2q_{2k})$ is sufficiently large.
Every exceptional peak has label modulus greater than
$r_{N+i_1}$, since
\[
 r_{N+i_1}\le 2r_Nq_{k-J_0}<r_N q_k/4<(m-5)D_N
\]
for large $k$. For each selected $j$ let $I_j$ be the window of level
$N+j$ containing the exceptional interval. Since the sets of cuts
increase with the level, these windows form a decreasing chain,
$I_{i_1}\subset\cdots\subset I_{i_0}\subset I$. Moreover,
\[
 r_{N+i_0}\le 2q_{i_0}r_N,\qquad r_{N+i_1}\ge r_N m e^{-o(k)}
\]
by the L\'evy limit. There are at least $\gamma k-1$ steps in
the chain. By \eqref{eq:extra} each exceptional interval in $I$ has
length at most
\[
 e^{-\gamma_1 k+o(k)}m^{-1}|I|
 \qquad\text{with }\gamma_1=\gamma\log(1+\eta_M)>0.
\]

\medskip\noindent
\emph{Step 4. Summation over the initial windows.}
All peaks remaining in the interiors of the level-$N$ windows
have label modulus greater than $r_N$. Going back a fixed number
of steps in the all-ones prefix gives a denominator comparable to
$r_N$ and at most $r_N/10$. By \eqref{eq:ratbounds} we have
$g\le C Q/r_N+\log4\le C'B$ on these windows, including the bands.
Applying \eqref{eq:total} at the fixed level $C'B$ yields
$\limsup_{N\to\infty}Q\sum_I|I|\le C''B$.
Combining the uniform bound on the number of exceptional intervals
in each $I$ with the length bound of Step~3 gives
\[
 Q\sum_{\log C_j\in\mathcal J}(\lambda_{j+1}-\lambda_j)
 \le \frac{e^{-\gamma_1 k+o(k)}}{m}\,Q\sum_I|I|.
\]
Now $B/m=Y$, so the first inequality in \eqref{eq:loss} gives
\begin{equation}\label{eq:bad}
 \limsup_{N\to\infty}\int_{\mathcal J}D_Q^{\rm bad}(s)\dd s
 \le Y e^{-\gamma_1 k+o(k)} .
\end{equation}
Together with \eqref{eq:losslower} this is impossible as $k\to\infty$.
The contradiction proves the theorem.
\end{proof}

\begin{rem}
The order of the choices matters. We first fix $k,m$, then the
rational tail and $B$, and finally send $N$ to infinity. Only after
comparing the estimates with errors independent of $B$ do we let
$k$ increase. No estimate of the convergence rate in
\eqref{eq:Zhao} on expanding intervals is needed.
\end{rem}

\section{Comparison of cylinders with a common tail}\label{sec:comparison}
An ordinary parent, after rescaling its ranks to $[0,1]$, has the
same slit positions as the comb for the continued fraction tail.
The heights need not agree. We shall first change the heights near
the tips of the short slits and prove a two-sided H\"older estimate
on the spectrum. We shall then use the rate in
Theorem~\ref{th:jump} to obtain a bi-Lipschitz estimate. Uniformity
in the parent is essential in both arguments.

\subsection{Boundary comparison near the base of a comb}

We formulate the comparison for a general inverse map $F$ in order
to apply it also to the limits of rational combs in
Section~\ref{sec:pone}. Fix $\beta$ satisfying
Theorem~\ref{th:jump} and $\log q_i(\beta)=\Lambda i+o(i)$.
Write $H_m=h_{|m|}(\beta)$.
By \eqref{eq:HL} and best approximation,
\begin{equation}\label{eq:tail-scales}
 H_m=|m|^{-1+o(1)},\qquad
 \min_{0<|j|\le n}\|j\beta\|_{\R/\Z}\ge n^{-1-o(1)} .
\end{equation}
Indeed the denominators immediately bracketing $n$ or $n/10$ are
$n^{1+o(1)}$. Let $G_m>0$ satisfy \eqref{eq:S} in place of $g_{p,m}$,
including the lower bound at all labels. For $\rho_0>0$ put
\[
 \mathcal O(G,\rho_0)=
 \big((0,\pi)+\ii(0,\rho_0)\big)
 \setminus\bigcup_{m\ne0}\{\pi u_m+\ii y:0<y\le G_m\}.
\]
The union is locally finite above the real axis. The open set can be
disconnected. Take a fixed countable dense set $\mathcal U\subset(0,1)$
avoiding all $u_m$ and all rational ranks. For $u\in\mathcal U$ let
$E_\beta(u)$ be the unique spectral point of rank $u$. These points are
dense in $\Sigma_\beta$ because $\nu_\beta$ has full support and no atoms.

\begin{lem}[Local boundary comparison]\label{lem:boundary-comparison}
Let $F:\mathcal O(G,\rho_0)\to\HH$ be holomorphic and injective on the
entire open set. Assume that $\Im F(w)\to0$ as $w$ approaches any of
its boundary points of height strictly less than $\rho_0$. Suppose also
that for some $C_1<\infty$ the limits
\begin{equation}\label{eq:anchor}
 \begin{gathered}
 e(u)=\lim_{v\downarrow0}F(\pi u+\ii v)\in[0,1],\qquad u\in\mathcal U,\\
 e(u')-e(u)\ge\exp\big(-C_1/(u'-u)\big)
 \qquad (u<u',\ u,u'\in\mathcal U)
 \end{gathered}
\end{equation}
exist and satisfy the indicated bound. The correspondence
$E_\beta(u)\mapsto e(u)$ extends continuously to a map $\Phi$ on
$\Sigma_\beta$. For every $K>1$ there are $R_0>0$ and $C<\infty$,
depending only on $\beta,\rho_0,C_1,\mathcal U$ and $K$, such that
\begin{equation}\label{eq:holder-local}
 C^{-1}|x-y|^K\le|\Phi(x)-\Phi(y)|\le C|x-y|^{1/K}
 \qquad(x,y\in\Sigma_\beta,\ |x-y|<R_0).
\end{equation}
In particular the constants are uniform in $F$ and $G$.
\end{lem}

\begin{proof}
\emph{Step 1. Adjustment of the slit tips.}
By \eqref{eq:S}, multiplying at most seven consecutive height ratios in
Theorem~\ref{th:jump} yields, for some $\xi_0>0$,
\[
 |G_m/H_m-1|\le C_\beta |m|^{-\xi_0}\qquad(|m|\text{ sufficiently large}).
\]
Choose nonnegative piecewise linear functions $\phi,\psi$, bounded
by one, supported in $[-1,1]$ and $[1/2,2]$, with $\phi(0)=\psi(1)=1$.
For $d_m=|m|^{-1-\xi_0/2}$ define on $\HH$
\begin{equation}\label{eq:Ap}
 A_G(X+\ii Y)=X+\ii\left(Y+\sum_{|m|>M}
 (G_m-H_m)\phi\left(\frac{X-\pi u_m}{d_m}\right)
                \psi\left(\frac{Y}{H_m}\right)\right).
\end{equation}
For $G_m=g_{p,m}$ we also write $A_p$. If the vertical projections
of two support rectangles meet, their heights have ratio in $[1/4,4]$.
Writing $R$ for the larger absolute label, both absolute labels are then
$R^{1+o(1)}$ by \eqref{eq:tail-scales}. The horizontal separation of the
centers is at least $\pi\|(m-m')\beta\|_{\R/\Z}\ge R^{-1-o(1)}$.
It exceeds the sum of the half-widths for large $M$. Taking the
other label to be zero in the separation estimate also shows that
each horizontal support interval lies in $(0,\pi)$. Thus the
rectangles are pairwise disjoint and avoid both walls. On each of
them,
\begin{equation}\label{eq:gradient-correction}
 \|D(A_G-\mathrm{id})\|\le
 C|G_m-H_m|(d_m^{-1}+H_m^{-1})\le |m|^{-\xi_0/2+o(1)}
\end{equation}
almost everywhere. The sum is locally finite in $\HH$. On any line
segment in $\HH$ we can integrate the estimate on the finitely many
pieces where the formula is smooth. The resulting bound for the
Lipschitz constant of $A_G-\mathrm{id}$ tends to zero with $M$,
uniformly in $G$. Moreover, the correction tends to zero at the
real axis because $H_m\to0$ and the vertical supports avoid zero
for each fixed $m$.

Increase $M$ until the Lipschitz constant is at most
$\epsilon<(K-1)/(K+1)$. The map $A_G$ fixes the real line and is
strictly increasing and onto along each vertical half-line. Its
singular values lie between $1-\epsilon$ and $1+\epsilon$ almost
everywhere, so it is $K$-quasiconformal. At $X=\pi u_m$ it sends
the height $H_m$ to $G_m$ for $|m|>M$. By vertical monotonicity
it therefore sends the entire slit to the corresponding target
slit.

\medskip\noindent
\emph{Step 2. Reflection across the real axis.}
Choose $\rho>0$, uniformly over the target combs, so that
\[
 4\rho<\min\big\{\rho_0,\ \min_{0<|m|\le M}
                       \{H_m,h_{|m|+7}(\beta)\}\big\}.
\]
By continuity of $U_\beta$ and compactness of $\Sigma_\beta$ there
is a fixed open neighborhood of $\Sigma_\beta$ in which $U_\beta<\rho$.
In the upper half of this neighborhood, $0<\Im W_\beta<\rho$ and
\[
 f=F\circ A_G\circ W_\beta
\]
is defined, injective and $K$-quasiconformal. In fact $A_G$ preserves
the horizontal coordinate and maps heights below $\rho$ to heights
below $2\rho$. At the finitely many uncorrected slits both tips are
above this region. Each real point of the neighborhood maps under the
continuous extension of $A_G\circ W_\beta$ into the low boundary of
$\mathcal O(G,\rho_0)$, including the walls and the bases of the slits.
Hence $\Im f$ tends to zero along the real diameter of every disk
centered on the spectrum and contained in this neighborhood.

Fix such a disk $D$. We show that $f$ extends to an injective
$K$-quasiconformal map on $D$ using only the boundary condition
on its imaginary part. Extend the Beltrami coefficient of $f$ on
$D\cap\HH$ by zero elsewhere in $\HH$ and by conjugate reflection
to the lower half-plane. The normalized
solution $h$ of the Beltrami equation fixing $0,1,\infty$ respects
reflection and preserves $\HH$, by uniqueness. The factor
$f\circ h^{-1}$ is holomorphic on $h(D)\cap\HH$.
Its positive harmonic imaginary part has continuous boundary value
zero on the real interval $h(D)\cap\R$. Odd harmonic reflection followed by
taking local harmonic conjugates extends the factor holomorphically.
The real additive constants are fixed by the factor on the upper
side. Its Taylor coefficients at any $t\in h(D)\cap\R$ are real. If the first nonconstant term were
$a(z-t)^j$ with $j\ge2$, then $a\sin(j\theta)$ would take both
signs for $0<\theta<\pi$, contradicting positivity of the imaginary
part. Hence the derivative is positive along this interval.
The extended factor is injective there, and the images of the
two open halves lie in opposite half-planes. Composing with $h$
gives the asserted injective reflection of $f$. Here we use the
measurable Riemann mapping theorem and the factorization theorem
for planar quasiconformal maps, as in \cite{QC}.

\medskip\noindent
\emph{Step 3. Identification of the boundary map.}
The boundary values at the chosen ranks are precisely $e(u)$. Indeed,
$W_\beta^{-1}(\pi u+\ii v)$ tends to $E_\beta(u)$ as $v\downarrow0$.
The preimages stay bounded by logarithmic growth at infinity, and
every cluster point belongs to the singleton rank fiber. Now $A_G$
preserves this vertical line and sends $v$ to a height tending to zero.
This proves the assertion by \eqref{eq:anchor}. The extensions on
overlapping disks agree since they agree in the upper half-plane
and are obtained by reflection in the lower half-plane. They
therefore give a continuous map $\Phi$ on $\Sigma_\beta$, uniquely
determined by the dense set of points $E_\beta(u)$.

\medskip\noindent
\emph{Step 4. Uniformity of the constants.}
Fix a disk $D=B(x_0,r_0)$ centered on the spectrum and small enough
that the preceding reflection applies on a larger concentric disk.
In particular $f(D)$ is bounded. Let $\varphi:\mathbb D\to f(D)$
be a Riemann map with $\varphi(0)=f(x_0)$, where $\mathbb D$ is the
unit disk. Then
\[
 g(z)=\varphi^{-1}\big(f(x_0+r_0 z)\big)
\]
is a $K$-quasiconformal self-map of $\mathbb D$ fixing zero. By
Mori's theorem \cite{Mori}, applied to $g$ and $g^{-1}$,
\[
 c_K|z-z'|^K\le |g(z)-g(z')|\le C_K|z-z'|^{1/K}
 \qquad(z,z'\in\mathbb D).
\]
Choose $\theta>0$ so small that $C_K\theta^{1/K}<1/2$ and put
$D'=B(x_0,\theta r_0)$. Thus $g(\theta\mathbb D)\subset
\tfrac12\mathbb D$. The Koebe distortion and growth theorems,
applied after recentering at either point of this smaller disk, give
\[
 |\varphi(z)-\varphi(z')|\asymp
 |\varphi'(0)|\,|z-z'|\qquad (z,z'\in\tfrac12\mathbb D).
\]
Since the spectrum is perfect and the chosen points are dense,
we can fix two of them, $E_\beta(u)$ and $E_\beta(u')$, in $D'$
with $u\ne u'$. Their distance, relative to $r_0$, is positive
and independent of $F,G$. Hence their distance in the $g$-coordinate
is bounded above and bounded away from zero. By \eqref{eq:anchor}
their distance in the $f$-image lies between
$\exp(-C_1/|u-u'|)$ and one. The preceding estimate therefore bounds
$|\varphi'(0)|$ from above and away from zero, uniformly in $F,G$.
Choose finitely many such $D'$ covering $\Sigma_\beta$ and take
$R_0$ to be a Lebesgue number of the cover. The estimates for $g$
and $\varphi$ give \eqref{eq:holder-local}.
In fact the two-point power estimates hold on the full smaller disks
for the reflected maps.
\end{proof}

\begin{thm}\label{th:comparison}
For almost every two-sided environment $\omega$ and every $K>1$ there
is $C(\omega,K)<\infty$ such that every ordinary past $p$ and every
continuation $v$ satisfy
\begin{equation}\label{eq:compare}
 C(\omega,K)^{-1} L_\varnothing(v)^K
 \le L_p(v)\le C(\omega,K) L_\varnothing(v)^{1/K}.
\end{equation}
\end{thm}

\begin{proof}
Fix an environment $\omega$ for which the future $\beta=x_0$
satisfies Theorem~\ref{th:jump} and the L\'evy limit. For each
ordinary past $p=(k,w)$ take $G_m=g_{p,m}$ and
$F=W_p^{-1}$ on $\mathcal O(G,\rho_0)$, where $0<\rho_0<c_0$.
By the wall bounds preceding \eqref{eq:C}, this domain is contained
in $W_p(\HH)$ and both walls below height $\rho_0$ are omitted by
$W_p$. For fixed $p$, preimages
of bounded sets stay bounded by the growth of $V_p$ at infinity.
If a sequence approaching a boundary point of height below $\rho_0$
had preimages with imaginary parts bounded away from zero, an interior
cluster point would map to an omitted value of $W_p$. This proves the
boundary condition. At a rank $u\in\mathcal U$ the preimages converge
to the unique rescaled parent point of that rank. For $u<u'$ the
interval between these points has relative mass $u'-u$, so \eqref{eq:mod}
and \eqref{eq:C} give \eqref{eq:anchor} with $C_1=2(C_*(\omega)+2)$,
or with a larger constant depending only on $\omega$.

The boundary map takes each endpoint of $I_v^\beta$ to the corresponding
endpoint of the rescaled $I_{wv}^\xi$. To see this, approach its rank
from the interior of the rank interval by members of $\mathcal U$.
The one-sided limit of the quantile is the required endpoint, by full
support and continuity of the distribution function. The same argument
applies separately to both sides of a split rank and to the two extreme
points of the spectrum. For sufficiently long words \eqref{eq:M} puts
both endpoints within the range of \eqref{eq:holder-local}. The constant
root diameter is absorbed into the comparison constants. For the
finitely many shorter words, \eqref{eq:mod} and \eqref{eq:C} give a
uniform lower bound on their image lengths using their positive relative
masses. The upper bound is immediate from containment in $[0,1]$.
\end{proof}

\subsection{A uniform linear estimate}
We next use the decay of the correction in
\eqref{eq:gradient-correction}. The relevant scale in the comb
is $Y=U_\beta(z)$, whereas the estimate we seek is in the energy
variable. We first relate these scales.

\begin{prop}\label{prop:bilip}
For almost every environment there exists $C_\omega<\infty$ such that
for every ordinary past and every continuation,
\[
 C_\omega^{-1} L_\varnothing(v)\le L_p(v)
 \le C_\omega L_\varnothing(v).
\]
For those $\beta$ satisfying Theorem~\ref{th:jump} and the L\'evy
limit, the maps of Lemma~\ref{lem:boundary-comparison} satisfy uniform
local bi-Lipschitz bounds on $\Sigma_\beta$.
\end{prop}

\begin{proof}
\emph{Step 1. Mass and potential near the spectrum.}
We claim that for every $P_0>0$ and all sufficiently small $r$,
\begin{equation}\label{eq:logmass}
 \sup_x\nu_\beta(B(x,r))\le C_{\beta,P_0}(\log(1/r))^{-P_0}.
\end{equation}
The L\'evy limit implies $\log(1+a_i)=o(i)$ by the recurrence for
the denominators. At level $i$, the relative mass of a child of
an ordinary parent is $x_i$ or $x_i x_{i+1}$, hence at least
$((1+a_{i+1})(1+a_{i+2}))^{-1}$. By \eqref{eq:C} at that level
and \eqref{eq:mod}, the negative logarithm of its relative length
is bounded by
\[
 C\prod_{j=i-7}^{i+2}(1+a_j)=e^{o(i)}.
\]
At the first few levels the product starts at $j=1$ if $i<8$.
A forced zero keeps the interval unchanged. Given $\epsilon>0$, all but
finitely many summands are bounded above by $e^{\epsilon i}$.
Thus the sum up to level $n$ is at most $e^{o(n)}$, uniformly over
the words. With
$n=\lfloor(P_0+2)\log\log(1/r)/\Lambda\rfloor$ this is
$(\log(1/r))^{o(1)}=o(\log(1/r))$. Every level $n$ cylinder is
therefore longer than $2r$.
A ball of radius $r$ meets at most two of these disjoint intervals,
and each has mass at most $\exp(-\Lambda n+o(n))$. This proves
\eqref{eq:logmass}.

For $x\in\Sigma_\beta$ and $|z-x|\le r$, subtracting $U_\beta(x)=0$
and integrating the distribution function gives
\[
 \begin{split}
 U_\beta(z)
 &\le\int\log(1+r/|x-t|)\dd\nu_\beta(t)\\
 &\le C\sqrt r+\int_0^{\sqrt r}\nu_\beta(B(x,s))\,\frac{\dd s}{s}.
 \end{split}
\]
For the second inequality, the part of the logarithm above
$\log(1+\sqrt r)$ is represented by integrating
$r/(s(s+r))\le1/s$ from $|x-t|$ to $\sqrt r$ when $|x-t|<\sqrt r$.
Taking $P_0>1$ in \eqref{eq:logmass} bounds the integral by
$C_{\beta,P_0}(\log(1/r))^{1-P_0}$. Thus $U_\beta(z)$ is bounded
by every negative power of $\log(1/r)$, uniformly in $x$.

\medskip\noindent
\emph{Step 2. Dilatation near the spectrum.}
Fix $K=2$ in Lemma~\ref{lem:boundary-comparison}. On the support
of the $m$th correction, $Y\asymp H_m=|m|^{-1+o(1)}$. It follows
from \eqref{eq:gradient-correction} that
$\|D(A_G-\mathrm{id})\|\le C Y^\tau$ for some $\tau>0$.
The other two factors of $f$ are conformal. Hence, in the upper
half-plane and close to $\Sigma_\beta$, the ratio $K_f$ of the
larger to the smaller singular value satisfies
$K_f(z)-1\le C U_\beta(z)^\tau$ almost everywhere. By Step~1,
choosing $(P_0-1)\tau\ge2$, we obtain for every $x\in\Sigma_\beta$
and almost every
$z$ sufficiently close to $x$,
\[
 K_f(z)\le1+\omega_0(|z-x|),\qquad
 \omega_0(t)=C(\log(1/t))^{-2},
\]
uniformly in the family. The estimate below the real axis follows by
reflection.

\medskip\noindent
\emph{Step 3. Capacity of an annulus.}
Choose $R>0$ small enough that every disk of radius $2R$ centered at
a spectral point is contained in one of the normalized neighborhoods
in Step~4 of the proof of Lemma~\ref{lem:boundary-comparison}.
Write $A=\{r<|z-x|<R\}$, $L=\log(R/r)$ and
$D=\int_0^R\omega_0(t)\,\dd t/t<\infty$. Use the convention that
the capacity of a ring is the infimum of the Dirichlet energy over
continuous Sobolev functions with boundary values zero and one on
the respective components. For such a function $v$ on $f(A)$, put
$u=v\circ f$. The quasiconformal change of variables
\cite{QC} gives
\[
 \int_{f(A)}|\nabla v|^2
 =\int_A \big\langle J_f (Df)^{-1}(Df)^{-\mathsf T}
                    \nabla u,\nabla u\big\rangle ,
\]
where $J_f=\det Df$. The two eigenvalues of the matrix are $K_f$
and $K_f^{-1}$. On almost every radial segment $u$ is absolutely
continuous on compact subintervals and takes the prescribed endpoint
values by continuity. Weighted Cauchy--Schwarz gives
\[
 1\le
 \left(\int_r^R\frac{|\partial_t u|^2t}{1+\omega_0(t)}\dd t\right)
 \left(\int_r^R\frac{1+\omega_0(t)}{t}\dd t\right).
\]
Integration over directions gives a lower bound for the capacity.
For an upper bound, take $u(z)=\log(|z-x|/r)/L$ and
$v=u\circ f^{-1}$. The eigenvalue bounds give
\[
 \frac{2\pi}{L+D}\le\operatorname{cap}(f(A))
 \le\frac{2\pi(L+D)}{L^2},\qquad
 \left|\frac{2\pi}{\operatorname{cap}(f(A))}-L\right|\le D.
\]

\medskip\noindent
\emph{Step 4. Comparison of distances.}
Let $\ell(t),M(t)$ denote the minimum and maximum distances from
$f(x)$ to the image of the circle of radius $t$. The normalization
already proved gives $\ell(R),M(R)\asymp1$. Also $M(r)\le C\ell(r)$
for sufficiently small $r$. Indeed, apply the same normalized
Mori and Koebe estimates on a disk of radius $r/\theta$ about $x$,
with $\theta$ a small fixed number for which the image of the
$\theta$-disk in normalized coordinates lies in $\tfrac12\mathbb D$.
The unknown conformal scale cancels in the ratio.

The image $f(B(x,t))$ contains the disk of radius $\ell(t)$
centered at $f(x)$ and is contained in the disk of radius $M(t)$
with that center. The capacity of a circular annulus of radii
$a<b$ equals $2\pi/\log(b/a)$. Monotonicity of capacity with
respect to the inner and outer disks gives
\[
 \log\frac{\ell(R)}{M(r)}
 \le\frac{2\pi}{\operatorname{cap}(f(A))}
 \le\log\frac{M(R)}{\ell(r)} .
\]
The first inequality is automatic if $M(r)\ge\ell(R)$. Combining
these inequalities with Step~3 yields
\[
 M(r)\ge e^{-D}\ell(R)\,\frac rR,\qquad
 \ell(r)\le e^D M(R)\,\frac rR .
\]
Since $M(r)\le C\ell(r)$, both quantities are comparable to $r$
with uniform constants. This proves the local assertion.
Applying it to the cylinder endpoints and treating the finitely many
shallow levels as in Theorem~\ref{th:comparison} finishes the proof.
\end{proof}

\section{Geometric pressure and the selection of descendants}\label{sec:pressure}

Our aim is to count descendants of prescribed relative length.
When a word is split into two parts, the relative length of its
second part depends on the first. We first take the supremum over
all admissible pasts in the natural extension. Subadditivity then
gives an upper limit. The comparison proved in the preceding section
will allow us to remove the supremum.

\subsection{Pressure in the natural extension}
At an environment $\omega$ put $\beta=x_0$ and let $p$ range over all
finite pasts, including the empty past and pasts ending in the short state.
For $t\ge0$ define
\[
 Z_{p,n}(t)=\sum_{|v|=n}L_p(v)^t,\qquad
 A_n(\omega,t)=\sup_p Z_{p,n}(t),\qquad
 f_n(\omega,t)=\log A_n(\omega,t).
\]
Only suffixes admissible from $p$ enter the sum. We set $A_0=1$.
Here and below $q_n$ denotes the denominator for $\beta$.

These functions are measurable. Indeed, the endpoints of each cylinder
are one-sided quantiles of the density of states, which depends weakly
continuously on the frequency. Such quantiles can be defined by taking
infima or suprema over rational energies. There are only countably many
finite pasts. If $pu$ denotes the past at $T^m\omega$ obtained by adjoining
an admissible word $u$ of length $m$, then
$L_p(uv)=L_p(u)L_{pu}(v)$. Consequently
\begin{align*}
 f_{m+n}(\omega,t)&\le f_m(\omega,t)+f_n(T^m\omega,t),\\
 f_n(\omega,t)^+&\le\sum_{i=1}^n\log(1+a_i).
\end{align*}
The second bound is integrable since the Gauss probability of
$a_1=j$ is comparable to $j^{-2}$. Define, provisionally
allowing the value $-\infty$,
\[
 P(t)=\inf_{n\ge1}\frac1n\int_\Omega f_n(\omega,t)\dd\wg(\omega).
\]
At $t=0$ an ordinary parent admits $q_n+q_{n-1}$ descendants,
and a short parent admits a subset of its words. Thus $A_n(\omega,0)
=q_n+q_{n-1}$. The product $\prod_{i=0}^{n-1}x_i^{-1}$ lies between $q_n$
and $2q_n$, so that integrating the logarithms and using subadditivity
gives $P(0)=\int-\log x_0\dd\wg=\Lambda$.

\begin{prop}\label{prop:pressure}
The function $P$ is finite, continuous and convex on $[0,\infty)$.
For $b>0$ we have $P(t+b)\le P(t)-cb$, with $c$ as in \eqref{eq:M}.
On a single set of full measure, $f_n(\omega,t)/n\to P(t)$ for all
$t\ge0$. There is a constant $c_1>0$ such that
\begin{equation}\label{eq:drop}
 P(t)\le\Lambda-c_1t\log(1/t)
 \quad\text{for all sufficiently small }t>0.
\end{equation}
\end{prop}

\begin{proof}
\emph{Step 1. Integrability and convergence for a fixed parameter.}
Fix $t$. Even before establishing integrability of the negative parts,
we have $\limsup_n f_n(\omega,t)/n\le P(t)$ almost surely.
To see this, fix a block length $\ell$ and a truncation $R>0$.
For each of the $\ell$ possible starting offsets, bound $f_n$ by the
sum over complete blocks of length $\ell$ and the two end pieces.
Each possible starting position from $0$ to $n-\ell$ occurs in exactly
one of these decompositions.
Replace each complete block by $g_{\ell,R}=\max\{f_\ell,-R\}$ and
average over offsets. The resulting upper bound is
\[
 \ell^{-1}\sum_{i=0}^{n-\ell}g_{\ell,R}(T^i\omega,t)+o(n).
\]
Indeed, the end pieces are bounded above by sums of at most $2\ell$
terms $\log(1+a_i)$ at the two ends. Integrability and
Borel--Cantelli imply $\log(1+a_i)=o(i)$ almost surely.
Apply the ergodic theorem, let $R$ tend to infinity through the integers
and take the infimum over $\ell$.

By \cite[Theorem~1.1]{QW}, choose $d>0$ strictly below an almost sure
lower bound for the Hausdorff dimension of $\Sigma_\beta$. The normalized
root spectrum has positive $d$-dimensional Hausdorff content $c(\omega)$.
Its level-$n$ cover consists of at most $2q_n$ intervals, so
\begin{equation}\label{eq:rootlong}
 \max_{|v|=n}L_\varnothing(v)
 \ge \big(c(\omega)/(2q_n)\big)^{1/d}.
\end{equation}
Since $A_n$ includes the root sum, \eqref{eq:mass} and
\eqref{eq:rootlong} give
\[
 -t\Lambda/d\le\liminf_n n^{-1}f_n(\omega,t)
 \le\limsup_n n^{-1}f_n(\omega,t)\le P(t).
\]
In particular, no integral defining $P(t)$ is $-\infty$, so the
negative parts are integrable as well. Kingman's subadditive ergodic
theorem~\cite{Kingman} gives almost sure convergence to $P(t)$, since
$T$ is ergodic. The functions $f_n(\omega,\cdot)$ are convex by
H\"older's inequality and passage to a supremum. For each prescribed
triple of parameters the three limits hold on a common full measure set.
Hence $P$ is convex and is continuous on $(0,\infty)$. The bound
$A_n(\omega,t+b)\le (Ce^{-cn})^b A_n(\omega,t)$ from \eqref{eq:M}
proves the claimed decrease.

\proofstep{Step 2. Right continuity at zero}
We construct large families of words whose logarithmic contraction is
at most linear in their length. Fix $\ep>0$. By \eqref{eq:rootlong}
and \eqref{eq:compare} with $K=2$, there is a positive measure set on
which, for constants $d',c_*>0$ independent of the environment,
\begin{equation}\label{eq:goodlong}
 \max_{|v|=n}L_p(v)\ge c_*q_n^{-1/d'}
 \qquad(n\ge0,\ p\text{ ordinary}).
\end{equation}
Here $d'=d/2$ will do, and a uniform $c_*\le1$ can be chosen by
restricting to a level set of the countable family of inequalities
in \eqref{eq:goodlong}. Restrict further to a positive measure section
$B_0$ on which $a_{-8},\ldots,a_0$ are bounded. By non-atomicity we may
arrange $\wg(B_0)\log2<\ep/4$. Write $r$ for the first positive return
time to $B_0$ and $g_0=\sum_{i=0}^{r-1}-\log x_i$. By ergodicity and recurrence the sets
$T^i(B_0\cap\{r>i\})$, $i\ge0$, partition $\Omega$ up to a null
set. Applying this partition to $1$ and $-\log x_0$ gives
\[
 \int_{B_0} r\dd\wg=1,\qquad
 \int_{B_0}g_0\dd\wg=\Lambda.
\]
Call a return block bad if $r>R$ or one of $a_1,\ldots,a_r$ exceeds $R$.
Choose $R$ sufficiently large that
$\int_{B_0}g_0\ind_{\mathrm{bad}}\dd\wg<\ep/4$.

Start at an ordinary parent and keep only ordinary descendants at the
successive return times. On a good block keep all $q_r$ such descendants.
Each has relative mass $e^{-g_0}$ and $\log q_r\ge g_0-\log2$.
Their relative lengths are bounded below by a fixed positive constant.
In fact, for each ordinary step the parent bound \eqref{eq:C} and
\eqref{eq:mod} control the logarithmic cost by a constant times the
reciprocal of the child's relative mass. This mass is $x_{i-1}$ or
$x_{i-1}x_i$ at step $i$. A short child occurs only at $i<r$ along a
retained word, and a forced digit has zero cost. Thus all the digits
needed for this bound are controlled by the section and the good block.

On a bad block keep one word. Choose the first $r-1$ digits by
\eqref{eq:goodlong}, obtaining relative length at least
$c_* e^{-g_0/d'}$ since $q_{r-1}\le e^{g_0}$. Append $0$, forced or
ordinary as necessary. The cost of this last digit is bounded by
\eqref{eq:mod} and \eqref{eq:C}, since the return endpoint belongs to
$B_0$ and the parent uses only the preceding eight digits in
\eqref{eq:C}. This construction includes the case $r=1$.

For a typical starting environment, take a fixed ordinary prefix up to
the first visit to $B_0$. At subsequent return depths $n$, the logarithm
of the number of retained words is at least
\[
 n\left(\Lambda-\int_{B_0}g_0\ind_{\mathrm{bad}}\dd\wg
             -\wg(B_0)\log2+o(1)\right)
 \ge n(\Lambda-\ep/2+o(1)).
\]
Indeed, the sums of the block costs $g_0$ telescope to the sum of
$-\log x_i$ along the orbit, and the contribution of bad blocks and
the number of visits are given by the ergodic theorem. The minimal
retained length is at least $\exp(-C_\ep n)$ for all large return depths,
since its negative logarithm is bounded by a fixed initial cost,
a bounded cost per block and $d'^{-1}$ times the sum of the $g_0$'s.
The same bounds, up to $o(n)$ in the logarithm, hold at intermediate
depths by truncating at depth $n$ from the next return. Consecutive
return depths have ratio tending to one by the positive frequency of
visits. Truncation increases length and loses multiplicity at most
$\prod_i(1+a_i)=e^{o(n)}$ over the omitted digits by the ergodic theorem.
We obtain $P(t)\ge\Lambda-\ep-C_\ep t$. Letting $t\downarrow0$ and
then $\ep\downarrow0$ proves right continuity. Intersecting the convergence
sets for nonnegative rational $t$, monotonicity and continuity now give
the asserted simultaneous limit.

\proofstep{Step 3. Loss at large partial quotients}
Sample suffixes from their relative rank masses as in
Section~\ref{sec:dos}. Each mass is at least $(2q_{n+1})^{-1}$, so
\eqref{eq:DOSmoment} gives, uniformly in the past,
\[
 A_n(\omega,t)\le
 2q_{n+1}\exp\left(-\frac{p_0}{2}
 \sum_{\substack{2\le i\le n\\a_i\ge A}}(1-e^{-c'ta_i})\right).
\]
For each fixed $t>0$, the ergodic theorem bounds $P(t)$ above by
$\Lambda-\tfrac{p_0}2\int \ind_{\{a_1\ge A\}}(1-e^{-c'ta_1})\dd\wg$.
The Gauss probabilities satisfy $\wg\{a_1=j\}\asymp j^{-2}$.
Restricting the integral to $A\le j\le1/t$ and using
$1-e^{-c'tj}\ge (1-e^{-c'})tj$ in this range proves \eqref{eq:drop}.
\end{proof}

\subsection{The longest descendants and uniform convergence}
Let $R_n(\omega)=\sup_{p,|v|=n}L_p(v)$. Convexity and the linear bounds
on $P$ imply that $\chi_0=-\lim_{t\to\infty}P(t)/t$ exists, with
$c\le\chi_0\le\Lambda/d$. The inequalities
\[
 R_n(\omega)^t\le A_n(\omega,t)\le 2q_nR_n(\omega)^t
\]
place all accumulation points of $-n^{-1}\log R_n$ between
$-P(t)/t$ and $(\Lambda-P(t))/t$ for each $t>0$. Letting $t\to\infty$
and then using the same bounds at fixed $t$ gives
\begin{equation}\label{eq:Rn}
 -n^{-1}\log R_n\longrightarrow\chi_0,\qquad
 0<c\le\chi_0<\infty,\qquad
 -t\chi_0\le P(t)\le\Lambda-t\chi_0.
\end{equation}
For every $t\ge0$ and almost every environment, with a common exceptional
set, we claim the two limits
\begin{equation}\label{eq:unif}
 \frac{\log Z_{p,n}(t)}{n}\longrightarrow P(t),\qquad
 -\frac1n\log\max_{|v|=n}L_p(v)\longrightarrow\chi_0
\end{equation}
uniformly over $p$. In particular the root pressure used in the
introduction is the pressure defined here.

For this step the power comparison \eqref{eq:compare} suffices.
For two ordinary pasts $p,p'$ it gives
$L_p(v)\ge c_K(\omega)L_{p'}(v)^{K^2}$, with $c_K(\omega)>0$
independent of both pasts. If $p'$ is short, its suffixes are $0v$.
After the first digit both pasts are ordinary, so
\[
 L_p(0v)\ge L_p(0)c_K(T\omega)L_{p'}(0v)^{K^2}.
\]
For ordinary $p$ the factor $L_p(0)$ is bounded below at the given
environment by \eqref{eq:compare}. Thus for such $p$ we have, after
decreasing the constant to a number $c_{K,\omega}>0$,
\[
 Z_{p,n}(t)\ge c_{K,\omega}^t A_n(\omega,K^2t),\qquad
 \max_{|v|=n}L_p(v)\ge c_{K,\omega}R_n(\omega)^{K^2}.
\]
The reverse bounds by $A_n(\omega,t)$ and $R_n(\omega)$ are immediate.
Take $n\to\infty$ and then $K\downarrow1$ through a countable sequence.
For a short $p$ delete the forced first digit and apply the ordinary
case at $T\omega$ with $n-1$ steps. This proves \eqref{eq:unif},
after intersecting with the full measure sets at the shifted environments.

\begin{cor}[Absence of a linear tail]\label{cor:nofreeze}
There are constants $\gamma>0$ and $0<c_*<1$ such that for every
finite $t\ge0$,
\[
 P(t)\ge-\chi_0t+\gamma\log(1+c_*^t)>-\chi_0t.
\]
\end{cor}
\begin{proof}
By Proposition~\ref{prop:bilip}, the relative lengths of any suffix
from two ordinary parents at the same environment are comparable by
a finite factor. The least such factor is measurable, being a supremum
of countably many ratios. Choose a positive measure set on which the
digits $a_{-12},\ldots,a_{12}$ are bounded, as are the comparison
factors at $T^4\omega$ and $T^5\omega$.

At the start of such a block and for either initial state, each terminal
state can be reached by at least two different paths of length four,
\[
 (0,0,0,d_4),\qquad (0,a_2,0,d_4),
\]
where $d_4=0$ for an ordinary terminal state and $d_4=a_4$ for a short
one. All these paths have uniformly positive relative length by
\eqref{eq:mod} and \eqref{eq:C}. Replacing the original block by a
different one of these paths with the same terminal state preserves
admissibility of the remaining suffix. Its relative length changes by
at most the comparison factor at the fourth shift or, after a forced
$0$, at the fifth shift. For an empty suffix the ratio equals one.
Consequently every replacement multiplies the length of the whole
word by at least a fixed $c_*\in(0,1)$, uniformly in all other digits.

By the ergodic theorem and a greedy selection there are at least
$\gamma n$ disjoint eligible blocks in the first $n$ digits for all
large $n$ almost surely. For each $n$ choose a past and a word of relative length at
least $R_n/2$. At each selected block fix one alternative different from
the original block. The words obtained by making replacements on different
subsets are distinct, and the same lower ratio bound applies after
each preceding replacement. Summation over all subsets gives
\[
 A_n(\omega,t)\ge (R_n/2)^t(1+c_*^t)^{\gamma n}.
\]
The conclusion follows from \eqref{eq:Rn}.
\end{proof}

\subsection{Convex duality and finite selections}
For $\chi\ge\chi_0$ put
\[
 H(\chi)=\inf_{t\ge0}\big(P(t)+t\chi\big).
\]
By \eqref{eq:Rn}, $0\le H\le\Lambda$. Being an infimum of affine
functions of nonnegative slope, $H$ is nondecreasing, concave and
upper semicontinuous. These properties give continuity also at $\chi_0$.
Moreover, $H(\chi)\to\Lambda$ as $\chi\to\infty$. Indeed, use continuity
of $P$ at zero for $t$ near zero and the lower bound
$t(\chi-\chi_0)$ for the other parameters. For $\chi>\chi_0$ the minimum
is attained at a finite positive $t$, since $P'_+(0)=-\infty$ by
\eqref{eq:drop} and the objective tends to infinity as $t\to\infty$.
At this minimum $P(t)+t\chi\ge t(\chi-\chi_0)>0$. Moreover, for
each finite $\chi\ge\chi_0$, choosing $t>0$ so small that
$c_1\log(1/t)>\chi$ in \eqref{eq:drop} gives $H(\chi)<\Lambda$. In particular
\begin{equation}\label{eq:dual}
 \F(s)=\frac{s}{\Lambda}H(\Lambda/s)\quad(0<s\le\sM),\qquad \F(0)=0.
\end{equation}
This proves continuity of $\F$ and the bounds on its values in
Corollary~\ref{cor:dim}. Concavity follows from its definition as an
infimum of affine functions.

Fix a countable dense subset $\mathcal D$ of $(0,\infty)$ consisting
of points of differentiability of $P$. For $t\in\mathcal D$ write
$\chi=-P'(t)$ and $h=P(t)+t\chi=H(\chi)$. Here $\chi\ge\chi_0$ by
convexity and the slope at infinity. In particular
$h\ge P(t)+t\chi_0>0$ by Corollary~\ref{cor:nofreeze}.

\begin{lem}[Uniform selection]\label{lem:choice}
For each such pair, for almost every environment and every
$\eta>0$, all sufficiently large $n$ satisfy
\[
 \#\{v: |v|=n,\ \big|-n^{-1}\log L_p(v)-\chi\big|\le\eta\}
 \ge \exp\big(n(h-\eta)\big)
\]
simultaneously for every finite past $p$. For fixed parameters the
thresholds can be chosen measurably.
\end{lem}
\begin{proof}
Give a suffix the probability $L_p(v)^t/Z_{p,n}(t)$. Fix
$0<\delta<\eta$ with $t\delta<\eta/2$. For $0<b<t$, the upper and
lower deviation probabilities for $Y_n=-\log L_p(v)$ satisfy
\begin{align*}
 \mathbb P\{Y_n\ge n(\chi+\delta)\}
 &\le \exp\big(n[P(t-b)-P(t)-b(\chi+\delta)+o(1)]\big),\\
 \mathbb P\{Y_n\le n(\chi-\delta)\}
 &\le \exp\big(n[P(t+b)-P(t)+b(\chi-\delta)+o(1)]\big).
\end{align*}
Indeed, the expectations of $e^{bY_n}$ and $e^{-bY_n}$ are
$Z_{p,n}(t-b)/Z_{p,n}(t)$ and $Z_{p,n}(t+b)/Z_{p,n}(t)$, respectively.
Apply Markov's inequality and then \eqref{eq:unif}, which gives a
uniform error for the three parameters. Differentiability allows us to choose $b$ small
enough to make both limiting exponents negative. The remaining words have total
probability at least $1/2$ for large $n$. Each has probability at most
$\exp(n[-h+t\delta+o(1)])$. Dividing these two bounds and using
$t\delta<\eta/2$ gives the desired count. Measurability follows from
countability of pasts and finiteness of each family of words.
\end{proof}

Let $\mathcal A$ be the countable set of all rational convex
combinations of at most two pairs $(-P'(t),P(t)-tP'(t))$ with
$t\in\mathcal D$. Every $(\chi,H(\chi))$, $\chi\ge\chi_0$, belongs to
the closure of $\mathcal A$. Indeed, if $\chi>\chi_0$ and $t$ is
a minimizing parameter, then
\[
 -P'_+(t)\le\chi\le-P'_-(t).
\]
For every $\xi$ in this interval, $-\,\xi$ is a supporting slope
of $P$ at $t$, so $H(\xi)=P(t)+t\xi$. Approach $t$ from the right
and left through $\mathcal D$ to approximate the two endpoints of
this line segment. Rational convex combinations approximate every
point between them. At the endpoint let $\chi$ decrease to $\chi_0$
and use right continuity of $H$. In particular, even if $H(\chi_0)=0$,
the endpoint can be approximated using pairs with positive second
coordinate. This argument does not use differentiability at a
specified minimizer.

\section{Euclidean packings and upper bounds}\label{sec:up}

Fix an environment in the full-measure set of Section~\ref{sec:pressure},
also satisfying Theorem~\ref{th:zero}. Write $\beta=x_0$ and let
$D=\diam\Sigma_\beta$. For any $0<\ep<\chi_0$ put
$n=\lceil\log(1/r)/(\chi_0-\ep)\rceil$. By \eqref{eq:unif}, for small
$r$ every level $n$ cylinder has diameter at most
$D\exp(-n(\chi_0-\ep/2))\le r$. A ball centered on the spectrum
therefore contains its center's entire cylinder. Using \eqref{eq:mass}
and sending $\ep$ to zero gives
\begin{equation}\label{eq:allupper}
 d_+(E)\le \Lambda/\chi_0=\sM\quad (E\in\Sigma_\beta).
\end{equation}
This estimate is uniform in the center at each sufficiently small scale.

\subsection{A stopping argument for all real orders}
Write $M_q(r)=M_{\beta,q}(r)$ as in Theorem~\ref{th:mass}.
For $q<1$ and $t>P^{-1}(q\Lambda)$ we claim that
\begin{equation}\label{eq:stop}
 M_q(r)\le C_{q,t,\beta} r^{-t}\qquad(0<r<\min\{D,1\}).
\end{equation}
Along each infinite word stop at the first cylinder of length at
most $r$. This is a finite partition of the spectrum by \eqref{eq:M}.
For $0<q<1$, subadditivity of the $q$-power bounds each ball's
contribution by the sum of the $q$-powers of the masses of intersecting
stopped cylinders. The same counting bound holds at $q=0$. Each stopped
interval meets at most two balls in a packing, since its length is at
most $r$ and the centers are more than $2r$ apart. For $q<0$ retain
only the interval containing the center. It lies in the ball, so its
mass to the negative power dominates the contribution of the ball.
No two centers can choose the same interval.

The parent of a stopped word has length greater than $r$. If its
depth is $j$, it has at most $1+a_{j+1}$ children. For each child
the mass raised to $q$ is at most $\exp(-q\Lambda j+o(j))$ by
\eqref{eq:mass}, for either sign of $q$. Majorizing the indicator of
$|I_w^\beta|>r$ by $(|I_w^\beta|/r)^t$ gives
\[
 M_q(r)\le 2(D/r)^t\sum_{j\ge0}
 (1+a_{j+1})\exp(-q\Lambda j+o(j))A_j(\omega,t).
\]
The series converges, since $\log(1+a_{j+1})=o(j)$ and
$P(t)<q\Lambda$. This proves \eqref{eq:stop}. For $q\ge1$, disjointness
gives $M_q(r)\le1$, and a single center in $F_\beta(0,0)$ gives
$\log M_q(r)/\log(1/r)\to0$.

\subsection{Joint level sets}
Set $d(E,r)=\log\nu_\beta(B(E,r))/\log r$. By monotonicity of ball
mass, $\liminf$ and $\limsup$ are unchanged if we take $r=2^{-j}$
only. Indeed the adjacent denominators have ratio tending to one.
More precisely, for $2^{-j-1}<r\le2^{-j}$ and $j\ge1$, nonnegativity
of $-\log\nu_\beta(B(E,r))$ gives
\[
 \frac{j}{j+1}d(E,2^{-j})\le d(E,r)
 \le\frac{j+1}{j}d(E,2^{-j-1}).
\]
The same bounds hold for any probability measure at points in its
support.

Fix $s\ge0$, $\delta>0$ and set $r=2^{-j}$. Let $N_j(s,\delta)$ be
the size of a maximal $2r$-separated subset of the points with
$|d(E,r)-s|<\delta$, where separation is strict. Its $2r$-balls
cover these points. For every chosen center $E$,
\[
 \nu_\beta(B(E,r))^q=r^{q d(E,r)}\ge r^{qs+|q|\delta},
\]
including when $q$ is negative. For $q<1$, \eqref{eq:stop}
therefore gives, for every $\ep>0$,
\begin{equation}\label{eq:cover}
 N_j(s,\delta)\le
 C_{q,\ep,\beta}\,r^{-(P^{-1}(q\Lambda)+qs+|q|\delta+\ep)} .
\end{equation}
As $q$ runs over $(-\infty,1)$, $P^{-1}(q\Lambda)$ runs over
$(0,\infty)$. Continuity at $t=0$ implies
\begin{equation}\label{eq:infq}
 \inf_{q<1}\{P^{-1}(q\Lambda)+qs\}=\F(s).
\end{equation}
Every point in $F_\beta(u,v)$ is covered infinitely often for each
of $s=u$ and $s=v$. If $b>\F(s)$, choose $q,\delta,\ep$ to make the
exponent in \eqref{eq:cover} strictly less than $b$. The sum of the
$b$-costs from scale $j_0$ onward is a geometric tail tending to zero.
This proves both Hausdorff upper bounds.

For the packing bound let $b>\max_{[u,v]}\F$. Each $s\in[u,v]$ has
a neighborhood $(s-\delta,s+\delta)$ for which the exponent in
\eqref{eq:cover} is below $b$, with parameters depending on $s$.
Finitely many such intervals cover $[u,v]$ and their union is open.
At each point of the joint level set, the values $d(E,2^{-j})$
lie in this union for all sufficiently large $j$. Group the points according to a common
starting index. Each group has upper box dimension at most $b$, by
summing the finitely many covering estimates. More explicitly, for a group
$A$ and all $j$ beyond its starting index,
\[
 N(A,2^{1-j})\le \sum_{\ell}N_j(s_\ell,\delta_\ell)
 \le C\,2^{jb},
\]
where $N(A,r)$ is the least number of radius-$r$ balls covering $A$.
Since $\dP A\le\overline{\dim}_{\mathrm B} A$, countable stability of
packing dimension gives the claimed bound on letting $b$ decrease
to $\max_{[u,v]}\F$.

\section{Construction of the joint level sets}\label{sec:lower}

We first choose families of descendants with controlled lengths and
multiplicities. We leave space on either side of each retained interval,
so that a ball meeting the limit set can be compared with two nested
intervals. The block lengths will depend on the desired exponent. This
is necessary when one of the prescribed local dimensions is zero.

\subsection{Descendants separated from the boundary}

Recall the countable set $\mathcal A$ defined at the end of
Section~\ref{sec:pressure}. We first pass from the pairs in
Lemma~\ref{lem:choice} to their convex combinations.

\begin{lem}\label{lem:interior}
For each $(\chi,h)\in\mathcal A$ and each rational $\eta>0$ there
are a measurable set $B\subset\Omega$ of positive measure, an integer
$L$ and integers $M_l\ge1$ for $l\ge L$ with the following property.
For every $\omega\in B$, every finite past $p=(k,w)$ and every
$l\ge L$ there are $M_l$ distinct admissible suffixes $v$ of
length $l$ such that, with $\xi=x_{-k}$,
\begin{align}
 e^{-l(\chi+\eta)}\le L_p(v)&\le e^{-l(\chi-\eta)},&
 \left|l^{-1}\log M_l-h\right|&\le\eta,\label{eq:chosen}\\
 \dist(I_{wv}^{\xi},\partial I_w^{\xi})
   &\ge |I_w^{\xi}|e^{-l(\chi+2\eta)}.&&\label{eq:margin}
\end{align}
In particular, $M_l$ is independent of $\omega$ and $p$.
\end{lem}

\begin{proof}
Write $(\chi,h)=\lambda(\chi_1,h_1)+(1-\lambda)(\chi_2,h_2)$,
where the two pairs are from Lemma~\ref{lem:choice} and
$0<\lambda<1$. We allow the pairs to coincide. Both $h_i$ are
positive. Fix $0<\epsilon<\min\{\eta,h_1,h_2\}/10$.
By Lemma~\ref{lem:choice} there is a set $B_0$ of positive measure
on which the thresholds for the two pairs with error $\epsilon$
are bounded by the same integer $L_0$.

For almost every $\omega\in B_0$ let $m=m(l,\omega)$ be the first
integer at least $\lambda l$ such that $T^m\omega\in B_0$. Then
$m/l\to\lambda$. Indeed, for every fixed $\delta>0$, the number
of visits between $\lambda l$ and $(\lambda+\delta)l$ is
$\delta l\wg(B_0)+o(l)$ by the ergodic theorem. Hence $m,l-m\ge L_0$
for all large $l$. Apply the first selection at $\omega$ for $m$
steps. From each word so obtained apply the second selection at
$T^m\omega$ for $l-m$ steps. The latter is possible because the
threshold is uniform in the past, including a past in the short state.

Relative lengths multiply and the numbers of choices multiply.
Consequently the number of words is at least
$\exp(mh_1+(l-m)h_2-\epsilon l)$, and each satisfies
\[
 \big|-\log L_p(v)-m\chi_1-(l-m)\chi_2\big|\le\epsilon l.
\]
For all sufficiently large $l$, we can replace the two weighted sums
by $lh$ and $l\chi$, respectively, with error at most $\epsilon l$.
The threshold for these inequalities is measurable and finite almost
everywhere on $B_0$. Restricting to a set $B\subset B_0$ of positive
measure gives a common threshold.

Discard the first and last of the resulting intervals in energy order.
Each remaining interval is separated from both ends of the parent by
at least the length of one discarded interval. This gives
\eqref{eq:margin}. For all large $l$ we may retain exactly
$M_l=\lfloor\exp(l(h-3\epsilon))\rfloor$ intervals, since
$e^{l(h-2\epsilon)}-2\ge M_l$. Increasing the common threshold once
more gives \eqref{eq:chosen}.
\end{proof}

\subsection{The choice of the block lengths}

Fix an environment satisfying the conclusions used in
Section~\ref{sec:up} and visiting each set $B$ of Lemma~\ref{lem:interior}
with its asymptotic frequency $\wg(B)$. There are only countably many
such requirements. For each of these sets the first visit at or after
a real time $m$ occurs at $m+o(m)$, by the visit count in the preceding
proof.

Fix $0\le u\le v\le\sM$ and an open interval $J$ meeting $\Sigma_\beta$.
Choose $s^\dagger\in[u,v]$ maximizing $\F$ there. Let $s_j$ run
successively through $u,s^\dagger,v$, repeating this order indefinitely.
Whenever the indicated value is zero, use $\sM/(j+1)$ instead. Thus
$s_j>0$ and the set of accumulation points of $(s_j)$ is
$\{u,s^\dagger,v\}$.

Choose rational $\eta_j\downarrow0$ with
$0<\eta_j<\min\{1/10,\chi_0/4\}$. By the approximation property of
$\mathcal A$, choose $(\chi_j,h_j)\in\mathcal A$ so that
\begin{equation}\label{eq:target}
 |\chi_j-\Lambda/s_j|+
 |h_j-H(\Lambda/s_j)|<\eta_j .
\end{equation}
In particular $\chi_j\ge\chi_0$ and $0<h_j\le\Lambda$. Use
Lemma~\ref{lem:interior} with these parameters and denote the
resulting set and threshold by $B_j,L_j$. All these choices can
be made before we construct any intervals.

\medskip\noindent
\emph{Step 1. A block in stage $j$.}
Choose $0<\theta_j<1$ such that
$2\theta_j(1+\chi_j+\Lambda)<\eta_j$. At a visit to $B_j$ at depth
$n$ plan to stop at depth $(1+\theta_j)n$. Move the endpoint forward
to the next visit to $B_j$, or to $B_{j+1}$ if this is the last
block of the stage. Since both sets have positive frequency, there
is $N_j$ such that for every $n\ge N_j$ the actual length $l$ of
the block satisfies
\begin{equation}\label{eq:blocksize}
 L_j\le\theta_j n\le l\le2\theta_j n,\qquad
 l(1+\chi_j+\Lambda)\le\eta_j n.
\end{equation}
The last estimate controls the whole cost of one block even when
$\chi_j\to\infty$ along a subsequence.

\medskip\noindent
\emph{Step 2. Passing to the next stage.}
At a sufficiently late visit $n_0\ge N_1$ to $B_1$, choose a single
level $n_0$ cylinder contained in $J$. Such a cylinder exists by
\eqref{eq:M}, applied at a point of $J\cap\Sigma_\beta$. Give this
cylinder mass one. On each subsequent block retain the descendants
of Lemma~\ref{lem:interior} and divide the mass of the parent equally
among them.

Suppose stage $j$ starts at depth $n_*$ and let $D_*$ be the maximum
over the finitely many retained parents $I$ of
$n_*+|\log |I||+|\log\mathfrak m(I)|$, where $\mathfrak m(I)$
denotes the assigned mass. Declare the current block to be the last
one in stage $j$ as soon as its planned endpoint is at least
\[
 \max\{N_{j+1},\, n_*+D_*/\eta_j\}.
\]
This decision precedes the choice of the next return set. Since
the depths increase by a factor at least $1+\theta_j$ within this
stage, the rule ends the stage after finitely many blocks. At its
end the initial depth and the two initial logarithmic costs are at
most $\eta_j$ times the duration of the stage. The block endpoints
are the same on all branches.

\subsection{From the selected cylinders to arbitrary radii}

Let $K$ be the intersection of the nested unions of retained intervals.
They are compact and nonempty. Their diameters tend uniformly to zero
along each path by \eqref{eq:M}, and intervals in a fixed generation
are disjoint. Thus the assigned masses give a probability measure
$\mathfrak m$ on $K$, by projecting the probability on infinite paths.
We have $K\subset J\cap\Sigma_\beta$ since every cylinder meets the
closed set $\Sigma_\beta$.

For $E\in K$ denote its cylinder at the end of block $i$ by $I_i$.
Let $n_i$ be its depth, $l_i=n_i-n_{i-1}$ and $j(i)$ the stage
containing this block. Write $\chi^{(i)}=\chi_{j(i)}$ and
$h^{(i)}=h_{j(i)}$. Define
\[
 A_i=-\log |I_i|,\qquad C_i=-\log\mathfrak m(I_i),\qquad
 b_i=|I_{i-1}|\exp\{-l_i(\chi^{(i)}+2\eta_{j(i)})\}.
\]
By \eqref{eq:chosen} and \eqref{eq:blocksize}, uniformly over paths,
\begin{align*}
 A_i&=\sum_{a=1}^i l_a\chi^{(a)}+o(n_i),&
 C_i&=\sum_{a=1}^i l_a h^{(a)}+o(n_i),\\
 A_i-A_{i-1}&=o(n_i),&
 -\log b_i&=A_i+o(n_i).
\end{align*}
In the sums, the errors are bounded by a fixed initial cost plus
$\sum_{a\le i} l_a\eta_{j(a)}=o(n_i)$. Also $n_{i+1}/n_i\to1$,
$A_i\ge c n_i-O(1)$, $0\le C_i=O(n_i)$, and
$\dist(E,\partial I_{i-1})\ge b_i$ for $E\in K\cap I_i$.

Given $E\in K$, choose $k$ with $|I_k|\le r<|I_{k-1}|$.
Let $i<k$ be the last index with $b_i>r$. It exists for all small
$r$ and tends to infinity, since every fixed $b_i$ is positive.
If $i<k-1$, then $b_{i+1}\le r$, whence
\[
 A_{k-1}<-\log r\le A_{i+1}+o(n_k).
\]
It follows that $A_k-A_{i-1}=o(n_k)$. This also follows directly
from the adjacent increment estimates if $i=k-1$. Applying
\eqref{eq:M} to the word between $n_{i-1}$ and $n_k$ gives
$c(n_k-n_{i-1})\le A_k-A_{i-1}+\log C=o(n_k)$.
Similarly, $0\le C_k-C_{i-1}\le(\Lambda+1)(n_k-n_{i-1})=o(n_k)$
by \eqref{eq:chosen}. By the choice of $k$ and \eqref{eq:margin},
the inclusions are
$I_k\subset B(E,r)\subset I_{i-1}$. By \eqref{eq:mass} and the
preceding bounds, the negative logarithms of the two ball masses
differ from $\Lambda n_k$ and $C_k$, respectively, by $o(n_k)$.
It follows that for arbitrary small $r$,
\begin{equation}\label{eq:allr}
 \frac{\log\nu_\beta(B(E,r))}{\log r}
   =\frac{\Lambda n_k}{A_k}+o(1),\qquad
 \frac{\log\mathfrak m(B(E,r))}{\log r}
   =\frac{C_k}{A_k}+o(1).
\end{equation}
Here we used $-\log r=A_k+o(n_k)$ and a lower bound for $A_k/n_k$.
No upper bound on $A_k/n_k$ is needed.

\subsection{The two dimensions of the constructed set}

At the last block $k$ of stage $j$, let $d$ be the duration of this
stage in digits. By the rule for ending the stage and \eqref{eq:chosen},
\[
 n_k/d=1+O(\eta_j),\qquad A_k/d=\chi_j+O(\eta_j),\qquad
 C_k/d=h_j+O(\eta_j).
\]
Since $\chi_j\ge\chi_0$ and $h_j\le\Lambda$, equations
\eqref{eq:target} and~\eqref{eq:dual} give
\[
 \frac{\Lambda n_k}{A_k}=s_j+o(1),\qquad
 \frac{C_k}{A_k}=\F(s_j)+o(1).
\]
Both values occur in \eqref{eq:allr} at $r=|I_k|$.

To control intermediate indices put
$w_{i,k}=l_i\chi^{(i)}/\sum_{a\le k}l_a\chi^{(a)}$ for $1\le i\le k$.
These numbers sum to one and the weight of every fixed initial
segment tends to zero. Our estimates for $A_k$ and $C_k$ give
\[
 \frac{\Lambda n_k}{A_k}
 =\sum_{i\le k}w_{i,k}\frac{\Lambda}{\chi^{(i)}}+o(1),\qquad
 \frac{C_k}{A_k}
 =\sum_{i\le k}w_{i,k}\frac{h^{(i)}}{\chi^{(i)}}+o(1).
\]
By \eqref{eq:target} the entries of the first average are
$s_{j(i)}+o(1)$ and those of the second are $\F(s_{j(i)})+o(1)$.
Thus the first average has lower and upper limits $u$ and $v$.
By continuity and concavity of $\F$, the second has lower limit
at least $\min\{\F(u),\F(v)\}$ and upper limit at least $\F(s^\dagger)$.
Writing $\underline d_{\mathfrak m},\overline d_{\mathfrak m}$
for the local dimensions defined using $\mathfrak m$, we have proved
\[
 K\subset J\cap F_\beta(u,v),\qquad
 \underline d_{\mathfrak m}(E)\ge\min\{\F(u),\F(v)\},\quad
 \overline d_{\mathfrak m}(E)\ge\F(s^\dagger)
 \quad(E\in K).
\]

We give the measure arguments for completeness.
Fix $0<a<\min\{\F(u),\F(v)\}$. For $m\ge1$ put
\[
 K_m=\{E\in K:\mathfrak m(B(E,r))\le r^a
               \text{ for every }0<r<1/m\}.
\]
It suffices to use rational radii, by continuity from above, so each
$K_m$ is Borel. Since $\bigcup_m K_m=K$, some $K_m$ has positive
mass. For any cover by sets of diameter less than $1/m$, replace
each set meeting $K_m$ by a ball centered in that intersection with
radius equal to the diameter. Singleton sets have zero mass on $K_m$.
The sum of the $a$th powers of the diameters is therefore at least
$\mathfrak m(K_m)$, which proves the Hausdorff lower bound.

For the packing bound, let $A\subset K$ be Borel with positive $\mathfrak m$
mass and take $0<b<\F(s^\dagger)$. Set
\[
 A_j=\{E\in A:\mathfrak m(B(E,2^{-j}))\le2^{-jb}\}.
\]
Each point of $A$ belongs to infinitely many $A_j$, by comparison
of adjacent dyadic radii. Thus $\sum_j\mathfrak m(A_j)=\infty$ and
$\mathfrak m(A_j)\ge j^{-2}$ infinitely often. Any cover of $A$
by intervals of diameter $2^{-j}$ then uses at least $j^{-2}2^{jb}$
members, since each interval meeting $A_j$ lies in a ball of radius
$2^{-j}$ centered in $A_j$. Hence the upper box dimension of $A$ is
at least $b$. By the countable-cover characterization of packing dimension~\cite{Falconer},
it suffices to bound the supremum of the upper box dimensions in any
countable cover of $K$ from below by $b$. We may close the members
without increasing their upper box dimensions. One of their intersections
with $K$ has positive mass. This proves the packing lower bound after
letting $b$ increase. The construction ensures nonemptiness also when
both bounds are zero.

Every full-measure restriction preceded the choice of $(u,v)$ and
involved only countably many visits or parameters. By disintegration
of the natural extension, almost every future admits a past with all
these properties, and the law of the future is equivalent to Lebesgue measure.
Since $J$ was arbitrary and no extra full-measure restriction depended
on it, this proves Theorem~\ref{th:main}, including the assertion
on open intervals.

\subsection{The lower estimate for real moments}
Fix $s\in[0,\sM]$ and $q\in\R$. We claim that
\begin{equation}\label{eq:mqlo}
 \liminf_{r\downarrow0}
 \frac{\log M_q(r)}{\log(1/r)}\ge\F(s)-qs .
\end{equation}
If $\F(s)>0$, decompose $F_\beta(s,s)$ into a countable union
according to the index after which the dyadic values of $d(E,r)$ lie in
$[s-\delta,s+\delta]$. One subset has Hausdorff dimension greater
than $\F(s)-\delta$. On this subset all values $d(E,r)$ for sufficiently small $r$ are in
$[s-2\delta,s+2\delta]$, uniformly, by adjacent dyadic comparison.
The lower box dimension of the subset dominates its Hausdorff
dimension. Thus for every small $r$ a maximal strictly $2r$-separated
set has at least $r^{-\F(s)+2\delta}$ points, since its doubled balls
cover the subset. Each disjoint ball contributes at least
$r^{qs+2|q|\delta}$. Letting $\delta$ decrease proves \eqref{eq:mqlo}.
For $\F(s)=0$ use a single point of the nonempty level set.

For $q<1$, put $t=P^{-1}(q\Lambda)>0$, $\chi=-P'_-(t)$ and
$s=\Lambda/\chi$. The supporting line at $t$ gives
$H(\chi)=P(t)+t\chi$, hence $\F(s)-qs=t$. Combining
\eqref{eq:mqlo} and \eqref{eq:stop} gives the asserted limit, including
negative $q$. The case $q\ge1$ was proved above. Formula
\eqref{eq:infq} gives the duality, since the terms with $q\ge1$ are
at least $s\ge\F(s)$. This proves Theorem~\ref{th:mass}.

\subsection{Dimensions of the support}
At $q=0$ the packing sum is a packing number. In the notation of
Section~\ref{sec:up} we have
\[
 N(\Sigma_\beta,2r)\le M_{\beta,0}(r)\le N(\Sigma_\beta,r).
\]
Indeed a maximal packing covers the spectrum with doubled balls,
and no radius-$r$ ball contains two centers. Hence
$\dB\Sigma_\beta=B(0)=\kappa$. The supporting line argument at
$t=\kappa$ gives an $s$ with $\F(s)=\kappa$, while
$\F(s')\le\kappa$ for all $s'$ by evaluating the infimum at $t=\kappa$.
As $F_\beta(s,s)\subset\Sigma_\beta$, Theorem~\ref{th:main} implies
\[
 \kappa\le\dH\Sigma_\beta\le\dP\Sigma_\beta\le\dB\Sigma_\beta=\kappa .
\]
Finally, $s>0$ since $\F(0)=0<\kappa$. Let $u<s$ tend to $s$.
The sets $F_\beta(u,s)$ are contained in the set where $d_-<d_+$,
and their Hausdorff dimensions tend to $\kappa$ by continuity.
This proves Corollary~\ref{cor:dim}.

\section{Differentiability and strict convexity of the pressure}\label{sec:c1}

By Proposition~\ref{prop:bilip}, the relative lengths of descendants with the same
suffix are comparable for ordinary parents at a fixed environment. The comparison constant depends on the
environment, and we have no integrability estimate for it. We therefore
cut words at successive returns to a set on which this constant is
bounded. At every cut the conditional laws of the suffix have a common
part of uniformly positive mass. We use this fact twice, first to
control the variation of logarithmic lengths and then to prove strict
convexity.

\begin{thm}\label{th:smooth}
The pressure is continuously differentiable on $(0,\infty)$ and
strictly convex on $[0,\infty)$. The map
$t\mapsto \Lambda/(-P'(t))$ is an increasing homeomorphism from
$(0,\infty)$ onto $(0,\sM)$. For $s=\Lambda/(-P'(t))$ we have
\[
 \F(s)=t+\frac{sP(t)}{\Lambda},\qquad
 \F'(s)=\frac{P(t)}{\Lambda}.
\]
In particular, $\F$ is strictly concave in the interior of its domain
and has a unique maximum at $s_\kappa=\Lambda/(-P'(\kappa))$.
\end{thm}

\subsection{Comparison of conditional laws at returns}
Fix $T_0>0$. Choose a measurable set $B\subset\Omega$ of positive
measure on which the following estimates hold uniformly.
The comparison factors for ordinary pasts in
Proposition~\ref{prop:bilip} are bounded at $\omega,T\omega,T^2\omega$.
The relative lengths of the first ordinary child $0$ of the root are
bounded away from zero at $\omega,T\omega$, and $a_1$ is bounded on $B$.
Finally, at the root of $\omega$ the longest relative length at every
depth $k$ is at least $c_*q_k^{-D_*}$ for some $c_*,D_*>0$.
Indeed, by \eqref{eq:mass} and \eqref{eq:unif}, for every fixed
$D_*>\chi_0/\Lambda$ the last estimate holds for all large $k$
with $c_*=1$ at almost every environment. Decreasing $c_*$ covers
the remaining depths. Each first child has positive length, and the
least comparison factors of Proposition~\ref{prop:bilip} are measurable
as suprema of countably many ratios. A countable exhaustion by the
corresponding level sets gives the required $B$.

By recurrence we may remove a null set from $B$ so that all the
remaining points return to $B$ infinitely often in both time directions.
Let $\mu=\wg(\,\cdot\,\mid B)$, let $S$ denote the first return map
to $B$ and let $r_n$ be the time of the $n$th return, with $r_0=0$.
The sets $T^i(B\cap\{r_1>i\})$, $i\ge0$, partition $\Omega$ up to a
null set, by recurrence and ergodicity. Thus, for $f\ge0$ measurable,
\[
 \int_B\sum_{i=0}^{r_1-1}f(T^i\omega)\dd\mu(\omega)
     =\frac1{\wg(B)}\int_\Omega f\dd\wg .
\]
The sets $T^i(B\cap\{r_1=i\})$, $i\ge1$, likewise partition $B$.
It follows that $S$ preserves $\mu$. The union of the return levels
over an $S$-invariant subset of $B$ is $T$-invariant, so $S$ is
ergodic. Applying the ergodic theorem to $r_1$ gives
$r_n/n\to1/\wg(B)$ almost surely.

In this section the index on $Y_n,Z_n,\pi_{n,t}$ counts returns.
For a root word $w$ of length $r_n$, write
\[
 Y_n(w)=-\log L_\varnothing(w),\qquad
 Z_n(t)=\sum_{|w|=r_n}e^{-tY_n(w)},\qquad
 \pi_{n,t}(w)=Z_n(t)^{-1}e^{-tY_n(w)}.
\]
Superscripts indicate environments when needed. An empty word has
cost $Y_0=0$. Define
\[
 U_n=\sum_{i=1}^{r_n}\log(1+a_i)
     =\sum_{j=0}^{n-1}U_1\circ S^j .
\]
Apply the integral formula above to $f=\log(1+a_1)$. This function
is integrable since $\wg(a_1=j)\le Cj^{-2}$, so $U_1\in L^1(\mu)$.
There are at most $e^{U_n}$ words, and the estimate on the longest
descendant gives $\min_w Y_n(w)\le-\log c_*+D_*U_n$.

\medskip\noindent\emph{Comparison at a cut.}
Put $\eta=S^m\omega$. Since $r_{m+n}(\omega)=r_m(\omega)+r_n(\eta)$,
each word contributing to $Z_{m+n}^\omega$ has the form $uv$, with
$|u|=r_m(\omega)$ and $|v|=r_n(\eta)$. For all such words,
\begin{equation}\label{eq:almost}
 \big|Y_{m+n}^\omega(uv)-Y_m^\omega(u)-Y_n^\eta(v)\big|\le D
\end{equation}
with a fixed finite $D$. Indeed, if $u$ ends in the ordinary state,
apply Proposition~\ref{prop:bilip} at $\eta$. If it ends in the short
state, the nonempty suffix begins with a forced $0$. In the root
word at $\eta$ this digit has bounded cost. The two resulting ordinary
parents are comparable at $T\eta$.

We also have a uniform $b>0$ such that for $0\le t\le T_0$, $n\ge1$ and
$\eta\in B$,
\begin{equation}\label{eq:firstzero}
 \pi_{n,t}^\eta\{v_1=0\}\ge b.
\end{equation}
An ordinary first digit can be replaced by $0$. The replacement costs
a bounded amount, since the new first digit has bounded cost and the
remaining lengths are comparable at $T\eta$. If the first digit leads
to the short state, replace it and its forced successor by $00$.
The second zero has bounded cost by comparison at $T\eta$,
and the remaining suffixes are comparable at $T^2\eta$.
For a word of only one digit use the first-digit bound alone.
Thus the new word $v'$ satisfies $Y_n(v')\le Y_n(v)+D'$,
where $D'$ is uniform on $B$. The replacement map has multiplicity
at most $a_1+1$, since all digits after the first stay fixed. Hence
\[
 Z_n^\eta(t)\le (a_1(\eta)+1)e^{T_0D'}
             \sum_{v_1=0}e^{-tY_n^\eta(v)},
\]
which gives \eqref{eq:firstzero}.

\medskip\noindent\emph{Conditional probabilities.}
Choose $0<c<1$ with $c\le b e^{-2T_0D}$. For each prefix $u$ of length
$r_m(\omega)$, the conditional law of the suffix under
$\pi_{m+n,t}^\omega$ obeys the measure inequalities
\begin{equation}\label{eq:kernel}
 c\,\pi_{n,t}^\eta(\cdot\mid v_1=0)
 \ \le\ \pi_{m+n,t}^\omega(\cdot\mid u)
 \ \le\ c^{-1}\pi_{n,t}^\eta
 \qquad(n\ge1).
\end{equation}
Indeed, every root suffix starting with $0$ is admissible from $u$,
and all admissible suffixes are root words. After extracting the
prefix weight, their total weight lies between
$b e^{-T_0D}Z_n^\eta(t)$ and $e^{T_0D}Z_n^\eta(t)$ by
\eqref{eq:almost} and \eqref{eq:firstzero}. Comparing individual weights
with this sum proves \eqref{eq:kernel}. Summing over prefixes also
shows that the marginal on the first $m$ blocks lies between
$c\pi_{m,t}^\omega$ and $c^{-1}\pi_{m,t}^\omega$.

We will use the bounds for a segment of $m$ consecutive return blocks
starting at $\eta$, with any number of subsequent blocks. Write $p(w)$
for its probability conditional on any admissible preceding word.
Then
\begin{equation}\label{eq:blocklaw}
 p(w)\le c^{-2}\pi_{m,t}^\eta(w),\qquad
 p(w)\ge c^2\pi_{m,t}^\eta(w)\quad\text{if }w_1=0 .
\end{equation}
For the first inequality, apply \eqref{eq:kernel} to the entire remaining
word and then the prefix marginal bound. For the second, if $k$ blocks
follow the segment and $w_1=0$, the root probability of the prefix $w$
conditional on the first digit being zero is at least its unconditional
probability, which is at least $c\pi_{m,t}^\eta(w)$ under
$\pi_{m+k,t}^\eta$. Apply the lower bound in \eqref{eq:kernel}.
The same conclusions hold when the preceding or following segment is
empty. The upper bound in \eqref{eq:blocklaw} holds also after averaging
over the preceding word.

\subsection{A concentration estimate for finite words}
Fix a compact interval $I=[\tau,T_0]$ with $\tau>0$. Write
$\mathbb E_{n,t}$ for expectation with respect to $\pi_{n,t}$ at a
fixed environment. Our aim is to estimate the mean deviation of
$Y_n$ under this probability, uniformly for $t\in I$.

\begin{lem}\label{lem:ret-concentration}
For every compact interval $I\subset(0,T_0]$ we have
\[
 e_n:=\sup_{t\in I}\frac1n\int_B
 \mathbb E_{n,t}|Y_n-\mathbb E_{n,t}Y_n|\dd\mu\longrightarrow0.
\]
\end{lem}
\begin{proof}
\emph{Step 1. Truncation.}
There are at most $e^{U_n}$ admissible words. The largest
summand in $Z_n(t)$ is $\exp(-t\min_w Y_n(w))$. Bounding the entropy
by the logarithm of the number of words gives
\[
 t\mathbb E_{n,t}Y_n
 =-\sum_w\pi_{n,t}(w)\log\pi_{n,t}(w)-\log Z_n(t)
 \le U_n+t\min_w Y_n(w).
\]
It follows that $\sup_{t\in I}\mathbb E_{n,t}Y_n\le C_I(1+U_n)$.
For each fixed $m$,
\begin{equation}\label{eq:truncmean}
 \Delta_m(A):=\int_B \sup_{t\in I}
       \mathbb E_{m,t}(Y_m-A)_+\dd\mu\ \longrightarrow\ 0
 \qquad(A\to\infty).
\end{equation}
Indeed, the integrand vanishes for $A$ larger than the maximum
of the finitely many costs at that environment. It is dominated by
$C_I(1+U_m)$, even when the maximum itself is not integrable.

\medskip\noindent\emph{Step 2. A variance bound at a cut.}
At a cut after a return, let $X$ and $Z$ be the random prefix
and suffix. By \eqref{eq:kernel}, the conditional law of $Z$ given $X$
is a mixture $c\lambda+(1-c)\lambda_X$ with $\lambda$ independent
of $X$. For a real function $g$ on the suffixes write
$\lambda_X g=\int g\dd\lambda_X$. The law of total variance gives
\begin{align*}
 \operatorname{Var}(\mathbb E[g(Z)\mid X])
 &=(1-c)^2\operatorname{Var}(\lambda_Xg)\\
 &\le(1-c)^2\operatorname{Var}_{\mathbb E\lambda_X}(g)
 \le (1-c)\operatorname{Var}(g(Z)).
\end{align*}
For the first inequality, condition on $X$ in the law that chooses
a suffix according to $\lambda_X$. For the second, the unconditional
law of $Z$ is $c\lambda+(1-c)\mathbb E\lambda_X$, whose variance
on $g$ is at least $(1-c)\operatorname{Var}_{\mathbb E\lambda_X}(g)$.
Since $\operatorname{Cov}(f(X),g(Z))$ equals
$\operatorname{Cov}(f(X),\mathbb E[g(Z)\mid X])$, Cauchy--Schwarz gives
\[
 |\operatorname{Cov}(f(X),g(Z))|
 \le \rho\sqrt{\operatorname{Var}f(X)\operatorname{Var}g(Z)},
 \qquad \rho=\sqrt{1-c}<1.
\]

Suppose $F_1,\ldots,F_N$ take values in $[0,A]$ and depend on successive
disjoint segments of return blocks. Pad the list with zeros to the
next power of two. At every binary split the sums $F,G$ of the two
halves are separated by a cut. Thus
\[
 \operatorname{Var}(F+G)\le
 (1+\rho)(\operatorname{Var}F+\operatorname{Var}G).
\]
Iteration gives
\begin{equation}\label{eq:dyadvar}
 \operatorname{Var}\left(\sum_{i=1}^N F_i\right)
 \le A^2(2+2\rho)^{\lceil\log_2 N\rceil}.
\end{equation}
For fixed $A$ the standard deviation is $o(N)$ since $2+2\rho<4$.

\medskip\noindent\emph{Step 3. Decomposition into blocks.}
Fix $m\ge1$ and write $n=Nm+r$ with $0\le r<m$.
By \eqref{eq:almost}, $Y_n$ differs
by at most $ND$ from the sum of the $N$ costs $Y_m$ computed from
the roots at $S^{jm}\omega$, $0\le j<N$, and one final cost $Y_r$
at $S^{Nm}\omega$. These costs are evaluated on the corresponding
segments of the original word. Truncate each $Y_m$ at $A$. The
integrated expected error per segment is at most $c^{-2}\Delta_m(A)$
by \eqref{eq:blocklaw} and $S$-invariance. The last segment has
integrated expected cost $O_{m,I}(1)$ by the same bound and the
entropy estimate. Centering an error at most doubles its expected
absolute value. Applying \eqref{eq:dyadvar} to the truncated variables
therefore gives
\[
 e_n\le \frac{2D}{m}+\frac{2c^{-2}\Delta_m(A)}m
       +\frac{A(2+2\rho)^{\lceil\log_2N\rceil/2}}n
       +O_{m,I}(n^{-1}).
\]
Let $n\to\infty$, then $A\to\infty$ using \eqref{eq:truncmean}, and
finally $m\to\infty$. This proves the lemma.
\end{proof}

\subsection{Convergence of derivatives}
We now use the concentration estimate to compare different word
lengths. Put
\[
 p_n(t)=\frac1n\int_B\log Z_n(t)\dd\mu,\qquad
 b_n(t)=\frac1n\int_B\mathbb E_{n,t}Y_n\dd\mu.
\]
For each fixed environment we have
$\partial_t\log Z_n(t)=-\mathbb E_{n,t}Y_n$. The integrable bound
$C_I(1+U_n)$ from Step~1 of Lemma~\ref{lem:ret-concentration}
allows differentiation under the integral. Thus $p_n'=-b_n$ and
$b_n$ is continuous on $I$.

Write $n=Nm+r$ as above. For a segment of $m$ blocks beginning at
$\eta=S^{jm}\omega$, its marginal $\lambda'$ under $\pi_{n,t}^\omega$
is dominated by $c^{-2}\pi_{m,t}^\eta$ by \eqref{eq:blocklaw}.
Integrating the centered cost against $\lambda'$ gives, with $\eta$
suppressed on the right,
\[
 \big|\lambda'Y_m-\mathbb E_{m,t}Y_m\big|
 \le c^{-2}\mathbb E_{m,t}\big|Y_m-\mathbb E_{m,t}Y_m\big|.
\]
After integration over $B$ each segment contributes at most
$c^{-2}m e_m$ to this difference. The splitting error from
\eqref{eq:almost} is at most $ND$, and the integrated cost of the
last segment is bounded for fixed $m$. Summing over $j$ and using
$S$-invariance, we find
\[
 |n b_n(t)-Nm b_m(t)|\le ND+Nc^{-2}m e_m+O_{m,I}(1).
\]
Since $|Nm/n-1|\le m/n$ and $b_m$ is bounded on $I$,
\[
 \|b_n-b_m\|_{C(I)}
 \le D/m+c^{-2}e_m+O_{m,I}(1/n)\qquad(n\ge m).
\]
First choose $m$ large, then compare two sufficiently large indices
with this same $m$. This proves that $(b_n)$ is uniformly Cauchy on $I$.

For each fixed $t\in I$, \eqref{eq:unif} and the return time limit
give $\log Z_n(t)/n\to P(t)/\wg(B)$ almost surely. The absolute values
are bounded by $C_I(1+U_n)/n$. The averages $U_n/n$ are uniformly
integrable, since replacing $U_1$ by $\min(U_1,M)$ changes them by
at most $\int_B(U_1-M)_+\dd\mu$ in $L^1$, uniformly in $n$.
Thus $p_n(t)\to P(t)/\wg(B)$. Writing $b_\infty$ for the uniform
limit of $b_n$ and integrating $p_n'=-b_n$, we obtain
\[
 P(t)-P(s)=-\wg(B)\int_s^t b_\infty(u)\dd u\qquad(s,t\in I).
\]
As $I$ and $T_0$ were arbitrary, $P$ is $C^1$ on $(0,\infty)$.

\subsection{Strict convexity}
\begin{proof}[Completion of the proof of Theorem~\ref{th:smooth}]
Fix $0\le t_1<t_2\le T_0$ and $0<\theta<1$.
We will prove strictness in H\"older's inequality on a positive
proportion of disjoint segments of a long word.

\medskip\noindent\emph{Step 1. Two words of different lengths in energy.}
Take $R$ large enough that $c^8 e^{(t_2-t_1)R}>2$, with $c$ as in
\eqref{eq:kernel}.
There exist a fixed $m$ and a positive measure subset $E$ of $B$
with the following property. At every environment in $E$ one can
choose two words $u,v$ of $m$ return blocks, both beginning with
$0$, such that
\begin{equation}\label{eq:contrast}
 Y_m(v)-Y_m(u)>R.
\end{equation}
In addition, $U_m$ and $\max_w Y_m(w)$ are bounded uniformly on $E$.

To prove this, \eqref{eq:firstzero} at $t=T_0$ and the word count give
\[
 \min_{w_1=0}Y_m(w)\le \min_w Y_m(w)
                 +(U_m-\log b)/T_0=O_\omega(r_m)
\]
almost surely, using the ergodic theorem for $\log(1+a_1)$.
For a contrasting word, choose digit $0$ first, then choose digit
$1$ at each index $i\ge2$ with $a_i\ge A$ and $0$ otherwise.
Increase $A$ in \eqref{eq:D} if necessary so that digit $1$ is ordinary
and belongs to the indicated range. All parents along this word are
ordinary. By \eqref{eq:D} and Lemma~\ref{lem:ndigits}, applied with
this fixed $A$ and $n=r_m$, its cost satisfies
\[
 Y_m(v)\ge c'\sum_{i=2}^{r_m}a_i\ind_{\{a_i\ge A\}}
      \ge c''r_m\log r_m
\]
for almost every environment and all sufficiently large $m$.
This proves \eqref{eq:contrast} with $u$ minimizing the cost among
the words starting with zero.
Choose one $m$ for which the event has positive measure and restrict
to a positive measure subset on which the two stated finite quantities
are bounded. The words can be chosen measurably by using the first
admissible pair in lexicographic order.

\medskip\noindent\emph{Step 2. A uniform strict inequality.}
In a longer word, consider a segment of $m$ blocks whose initial
environment belongs to $E$. Condition on the entire preceding word
and let $p_1,p_2$ be the segment laws at parameters $t_1,t_2$.
If $U_m,\max_w Y_m(w)\le K$ on $E$, then \eqref{eq:blocklaw} gives
$p_i(u),p_i(v)\ge c^2e^{-(1+T_0)K}$ for $i=1,2$. Moreover,
\[
 \frac{p_2(u)/p_2(v)}{p_1(u)/p_1(v)}
 \ge c^8 e^{(t_2-t_1)(Y_m(v)-Y_m(u))}>2 .
\]
Group all outcomes other than $u,v$ together. By H\"older's inequality,
grouping can only increase the sum of the products of the two
probabilities to powers $\theta$ and $1-\theta$. The resulting pairs
of three-component probability vectors lie in a compact set given by
the positive lower bounds and the ratio constraint with $\ge2$.
This set contains no identical pair. The equality case of H\"older's
inequality therefore yields $\delta>0$ independent of the preceding
word and the future horizon such that
\[
 \sum_w p_1(w)^\theta p_2(w)^{1-\theta}\le1-\delta.
\]

\medskip\noindent\emph{Step 3. Iteration.}
By ergodicity of $S$, for almost every $\omega$ and all large $n$
there are at least $n\mu(E)/2$ indices $0\le j\le n-m$ with
$S^j\omega\in E$. Accept the earliest such index, omit the next
$m-1$ positions and repeat. This gives at least $\gamma n$ disjoint
segments, where $\gamma=\mu(E)/(2m)$. Factor the two full
word probabilities into successive conditional probabilities of the
selected segments and the intervening pieces. Sum from right to left,
using the bound $1-\delta$ for a selected segment and the H\"older
bound one for each intervening piece. This gives
\[
 \frac{Z_n(\theta t_1+(1-\theta)t_2)}
      {Z_n(t_1)^\theta Z_n(t_2)^{1-\theta}}
 =\sum_w\pi_{n,t_1}(w)^\theta\pi_{n,t_2}(w)^{1-\theta}
 \le(1-\delta)^{\gamma n}.
\]
After taking logarithms and dividing by $r_n$, the upper bound tends
to $\gamma\wg(B)\log(1-\delta)<0$. By \eqref{eq:unif} this proves
strict convexity, including the case $t_1=0$.

\medskip\noindent\emph{Step 4. The derivative of the spectrum.}
By \eqref{eq:drop} we have $P'_+(0)=-\infty$. The bounds
\[
 \frac{P(t)-P(0)}t\le P'(t)\le\frac{P(2t)-P(t)}t
\]
and \eqref{eq:Rn} imply $\lim_{t\to\infty}P'(t)=-\chi_0$. Since $P'$
is continuous and strictly increasing, $t\mapsto\Lambda/(-P'(t))$
is an increasing homeomorphism onto $(0,\sM)$. Denote its inverse
by $t(s)$. The derivative of $t+sP(t)/\Lambda$ vanishes at $t(s)$,
so this is its unique minimizer. Evaluating the infimum at $t(s)$
and at $t(s')$ gives, for $0<s<s'<\sM$,
\[
 \frac{P(t(s'))}{\Lambda}
 \le\frac{\F(s')-\F(s)}{s'-s}
 \le\frac{P(t(s))}{\Lambda}.
\]
Continuity gives the derivative formula. Since $P$ is strictly
decreasing, $\F'$ is strictly decreasing. Its limits at $0$ and
$\sM$ are $1$ and $-\infty$, respectively. By continuity of $\F$
at the endpoints, these limits give the one-sided derivatives there.
The unique maximum occurs where $P(t(s))=0$.
\end{proof}

\section{The total length and the value of the pressure at one}\label{sec:pone}

\begin{thm}\label{th:pone}
For almost every $\beta$ the total relative length of the level $n$
cylinders satisfies
\[
 S_n(\beta):=\sum_{|v|=n}L_\varnothing(v)
 =\exp(-\Lambda n+o(n)).
\]
In particular,
\[
 \begin{gathered}
 P(1)=-\Lambda,\qquad B(-1)=1,\qquad 0<\kappa<\tfrac12,\\
 \tfrac12<\sM<1,\qquad 0\le\F(\sM)<1-\sM .
 \end{gathered}
\]
\end{thm}

We first compute $S_n$ without appealing to either the existence of
the pressure or the positive dimension of the spectrum. The argument
uses Sections~\ref{sec:inputs}--\ref{sec:holder} and
\ref{sec:coarea}--\ref{sec:comparison}. We prepend a long string of
ones to a rational approximation to $\beta$ and compare the total
lengths immediately after the prefix and $n$ levels later. To recover
the lengths at $\beta$, we will need estimates independent of $n$
for the distortion in passing from the rational parents to the
irrational root. Here it is essential to distinguish the two limits.
In the coarea estimate we fix the rational tail and let the prefix
grow. In the comparison of parents we fix the depth of the
descendants and let the rational tail tend to $\beta$.

\subsection{Two levels at rational frequencies}
Fix $\beta$ for which the L\'evy limit and Theorem~\ref{th:jump}
hold at both $\beta$ and $G\beta$. Write $q_i=q_i(\beta)$. For a
large $n$ choose a reduced rational $\beta'=r/B$ sharing the first
$2n$ digits with $\beta$, with $B\ge e^nq_{2n}$. Prepend $N$ ones to
the expansion of $\beta'$, obtaining a reduced frequency $A/Q$ with
convergent denominators $r_j$. In particular,
\[
 Q=B(r_N+\beta'r_{N-1}),\qquad
 r_Nq_i\le r_{N+i}\le2r_Nq_i\quad(0\le i\le2n).
\]
Use the equilibrium probability $\mu$ of \eqref{eq:V} for the rank
coordinate. Apply the digit partition of Section~\ref{sec:holder} to
this finite expansion, only down to depth $N+n$. At each such level
$j$ the internal cut ranks are multiples of $1/Q$ with absolute label
at most $r_j$. Indeed the formula for the signed labels still holds
and $Q/r_j\ge B/(2q_n)$ is large, so no two of the small labels
are identified modulo $Q$. By \eqref{eq:ratbounds} all these cuts
are through open gaps. Every gap strictly inside a level $j$ cylinder
has absolute label at least $r_{j-1}$ by the same label count.
Write $V_j^*$ for the sum of the lengths of these cylinders in the
original energy coordinate.

We claim that for each such $n,\beta'$ and all sufficiently large $N$,
\begin{equation}\label{eq:two}
 QV_{N+n}^*=(B/q_n)e^{o(n)},\qquad QV_N^*\asymp_\beta B .
\end{equation}
Here the absolute logarithmic error in the first relation is bounded
by a sequence $o(n)$ depending on $\beta$, independent of the chosen
rational tail and of $N$. The threshold for $N$ may depend on that
tail.

\medskip\noindent\emph{Upper estimates.}
By Fibonacci growth, $r_{N+n-1}\ge10r_{N+n-8}$. Therefore
\eqref{eq:ratbounds} gives
\[
 \sup_{\text{level }N+n\text{ cylinders}}g
 \le C_0 Q/r_{N+n-8}+\log4
 \le 2C_0 B/q_{n-8}+\log4 .
\]
Here we used $g\le\log4$ on the bands. For fixed $n,\beta'$ the
last upper bound is independent of $N$, so we may apply
\eqref{eq:total} at this fixed height to the union of the cylinders.
For all sufficiently large $N$ we get
\[
 QV_{N+n}^*\le C(1+B/q_{n-8})\le (B/q_n)e^{o(n)}
\]
by \eqref{eq:fixedshifts}. At level $N$ the ratio $r_N/r_{N-8}$
is bounded because the prefix consists of ones, so the same proof
gives $QV_N^*\le CB$.

\medskip\noindent\emph{Lower estimates.}
Put $Y=B/q_n$, $a=c_0/16$ and $c=c_0/8$. Every gap used for a cut at
level $N+n$ has peak satisfying
\[
 \log C_j\ge c_0 Q/r_{N+n}\ge c_0Y/2 .
\]
Consequently, whenever $\log C_j\in[aY,cY]$, the entire interval
$[\lambda_j,\lambda_{j+1}]$ lies in one of the level $N+n$ cylinders.
Indeed, the only possible cut between these consecutive zeros is at
the gap of rank $j/Q$, which the preceding lower bound excludes. In
Lemma~\ref{lem:loss} take $k=n$, $m=q_n$, $j_0=0$, $a_*=a$ and
$c_*=c$. Its hypotheses hold since $q_n\le q_{n+1}$. The width
$c-a$ is fixed and the intervals between consecutive zeros have
disjoint interiors. Therefore
\[
 QV_{N+n}^*
 \ge Q\sum_{\log C_j\in[aY,cY]}(\lambda_{j+1}-\lambda_j)
 \ge Y e^{-o(n)} .
\]
Now fix a sufficiently large $n_0$. The same rational tail satisfies
the hypotheses at $n_0$ whenever $n\ge n_0$. Applying the last bound at
$n_0$ and increasing the threshold for $N$ if necessary, we obtain
\[
 QV_N^*\ge QV_{N+n_0}^*\ge c_\beta B .
\]
Here $c_\beta>0$ is independent of $n$ and of the rational tail since
the error in Lemma~\ref{lem:loss} is uniform in that tail. This proves
\eqref{eq:two}.

\subsection{A compactness statement for rational parents}

\begin{lem}\label{lem:rlimit}
Suppose that $\beta$ satisfies Theorem~\ref{th:jump} and the L\'evy
limit. Consider rational frequencies obtained by placing an arbitrary
finite prefix before reduced rational tails
$\eta_j=r^{(j)}/B_j\to\beta$, with $B_j\to\infty$. The last eight
digits of each prefix are at most $M_0$, with the same bound on all its
digits when the prefix is shorter. For each $j$ choose any ordinary
parent at the end of the prefix. Let $L^{(j)}(v)$ denote the relative
length inside this parent of its descendant with suffix $v$.

There is a constant $C=C(\beta,M_0)$ such that for every fixed $l$ and
all sufficiently large $j$ the admissible words of length $l$ agree
with those for $\beta$ and
\begin{equation}\label{eq:finite-transfer}
 C^{-1}L_\varnothing(v)\le L^{(j)}(v)\le C L_\varnothing(v)
 \qquad (|v|=l).
\end{equation}
The threshold may depend on $l$. Both terminal states are allowed.
\end{lem}

\begin{proof}
We normalize the coordinates on the chosen parent. We will show
that every sequence admits a subsequence on which the normalized
cylinder endpoints converge to the images of the corresponding
irrational endpoints under a map of
Lemma~\ref{lem:boundary-comparison}.

\medskip\noindent\emph{Step 1. The rational comb.}
Use $Q_j$ for the denominator of the entire frequency and $\mu_j$
for the equilibrium measure. As in \eqref{eq:V}, the map
\[
 \widetilde W_j(z)
 =\pi+\ii\int\operatorname{Log}(z-t)\dd\mu_j(t)
       -\frac{\ii\log 2}{Q_j}
\]
has imaginary part equal to the Green function. It is a conformal map
onto the strip $0<\Re w<\pi$ with finitely many vertical slits having
heights given by the gap maxima of that function. We include the
argument to distinguish these heights from the rational phase
averages. Write $\widetilde W_j=u+\ii v$. For $y>0$,
\[
 u_x(x+\ii y)=\int\frac{y}{(x-t)^2+y^2}\dd\mu_j(t)>0 .
\]
The limits of $u$ as $x\to\pm\infty$ are $0,\pi$ respectively.
Given $0<X<\pi$, solve $u(x(y)+\ii y)=X$. The Cauchy--Riemann
equations give
\[
 \frac{\dd}{\dd y}v(x(y)+\ii y)=
 \frac{|\widetilde W_j'(x(y)+\ii y)|^2}{u_x(x(y)+\ii y)}>0 .
\]
The height tends to infinity as $y\to\infty$. At the lower end, $x(y)$
stays bounded and all limit points belong to the real rank fiber
of $X/\pi$. This follows from compact support and continuity of the
boundary values. For a singleton fiber the limiting height is zero.
In a gap, choose any two points to the left and right of its unique
maximum. There $u(x+\ii y)=X-yv_x(x)+o(y)$ as $y\downarrow0$.
Strict concavity of $v$ in the gap puts $x(y)$ between the two
chosen points for small $y$. Moving the two points to the maximum
identifies the limiting height. This proves the mapping assertion.

Write the chosen ordinary parent as $[t_j,t_j+d_j]$ with left rank
$l_j$. Denote the last two prefix denominators by $R$ and $R'$,
with $R=1$, $R'=0$ for an empty prefix. By the concatenation
identity, $Q_j=B_j(R+\eta_jR')$. The ordinary parent therefore has
mass $b_j=(R+\eta_jR')^{-1}=B_j/Q_j$. Normalize by
\[
 W_j(z)=\frac{\widetilde W_j(t_j+d_j z)-\pi l_j}{b_j},
 \qquad V_j(z)=\Im W_j(z).
\]
The rescaled measure $\sigma_j$ in the logarithmic representation
is the affine image of $\mu_j/b_j$ under $t\mapsto(t-t_j)/d_j$.
It has mass one on $[0,1]$. The two walls have heights bounded below
by a positive constant, and the heights of the interior slits are
bounded above by a constant depending only on $M_0$. Indeed,
$R\le b_j^{-1}\le2R$. Every finite wall has label of modulus at
most $R$, and $Q_j/R\ge B_j\to\infty$. By \eqref{eq:ratbounds} its
height after normalization is at least $c_0/(2Rb_j)\ge c_0/2$ for
large $j$. If the prefix has length $k\ge8$, each interior gap
has label of modulus at least $q_{k-1}\ge10q_{k-8}$, where the
denominators refer to the whole expansion. By \eqref{eq:ratbounds}
and \eqref{eq:V},
\[
 \sup_{[0,1]}V_j
 \le \frac{C_0}{b_j q_{k-8}}+\frac{\log4}{B_j}
 \le 2C_0(1+M_0)^8+\frac{\log4}{B_j}.
\]
For shorter prefixes, $b_j^{-1}$ is bounded and
$|\mathcal P|\le8^{Q_j}$ on the spectral hull since all zeros lie in
$[-4,4]$.

\medskip\noindent\emph{Step 2. Convergence of the slit heights.}
The interior rank grid is
$\{\{m\eta_j\}:0<|m|\le B_j/2\}$, with just one of the two signs at
equality. Indeed, the parent contains $B_j$ bands of equal mass and
multiplication by $r^{(j)}$ permutes the residue classes modulo $B_j$.
Write $G_{j,m}$ for the height at $\{m\eta_j\}$, including height
zero when the two bands touch. If $\ell$ is the least absolute global
label of such a rank, then
\[
 \big|b_j\ell-|m|\big|\le 2 .
\]
Indeed the signed formula in the proof of Lemma~\ref{lem:geom} gives
a representative whose product by $b_j$ differs from $\pm m$ by at most
two. Taking distance to $B_j\Z$ after this multiplication is
$1$-Lipschitz and gives the assertion.

By diagonal extraction the heights at each fixed label converge to
numbers $G_m$. These satisfy \eqref{eq:S}, with its lower bound for
all $m\ne0$, and
\begin{equation}\label{eq:uniformtail}
 \limsup_{j\to\infty}\sup_{|m|>M}G_{j,m}
     \le h_{M-7}(\beta)\qquad(M\in\N,\ M>7).
\end{equation}
To verify the comparison, first keep $j$ and the whole prefix fixed.
Vary the rational tail $\eta_j$ through nearby irrational tails $y$,
and write $b(y)$ for the corresponding parent mass. Given a fixed
$|m|$, we have $b(y)\ell<|m|+3$ and $b(y)\ell>|m|-3$ for $y$
sufficiently near $\eta_j$. As in \eqref{eq:S}, Lemma~\ref{lem:R}
bounds the irrational height at label $\ell$ below by
$b(y)h_{|m|+7}(y)$ and, for $|m|>7$, above by
$b(y)h_{|m|-7}(y)$. The same argument for the upper estimate with
$M-7$ holds simultaneously whenever $|m|>M$, since at a fixed
rational frequency there are only finitely many labels.
Given $\epsilon>0$, continuity at the irrational limit $\beta$
permits replacement of the fixed tail heights by their values at
$\beta$ with error at most $\epsilon$ for all large $j$ and all
sufficiently close $y$. Apply Lemma~\ref{lem:rational} on the side
preserving the prefix, letting $b(y)\to b_j$ for this fixed $j$.
For example, if $|m|>M$ and $C$ denotes the peak corresponding to
the global rank, we obtain
\[
 \log C\le Q_j b_j\big(h_{M-7}(\beta)+\epsilon\big)+\log4,
 \qquad
 G_{j,m}=\frac{\arccosh(C/4)}{B_j}
 \le h_{M-7}(\beta)+\epsilon+\frac{\log4}{B_j}.
\]
For fixed $m\ne0$ the lower estimate gives
$G_{j,m}\ge h_{|m|+7}(\beta)-\epsilon-(\log4)/B_j$.
The upper estimate for fixed $|m|>7$ follows in the same way using
$h_{|m|-7}$. Letting $j\to\infty$ and then $\epsilon\downarrow0$
proves both claims. In particular, all the limiting heights
are positive and the bound in \eqref{eq:uniformtail} tends to zero
as $M\to\infty$.

\medskip\noindent\emph{Step 3. Normal limits of the inverse maps.}
Choose $0<\rho_0<1/32$ strictly below the uniform lower bound for the
two walls, and set $\mathcal O=\mathcal O(G,\rho_0)$ as in
Lemma~\ref{lem:boundary-comparison}. Every compact subset of
$\mathcal O$ is eventually contained in $W_j(\HH)$. Indeed it stays
a positive distance above the base, so \eqref{eq:uniformtail} reduces
the assertion to convergence of finitely many slit positions and
heights.

Write $F_j=W_j^{-1}$. We need a bound that remains valid as the height
decreases to zero. Suppose $w=X+\ii v\in W_j(\HH)$, with
$0<X<\pi$ and $0<v<\rho_0$. Let $e\in[0,1]$ be the maximizer of $V_j$ on
the rescaled real rank fiber $X/\pi$ if this is a gap, and its sole point
otherwise. Set $z=F_j(w)$ and $R=|z-e|$. Integration along the straight
segment, first away from $e$ and then by continuity at $e$, gives
\[
 \begin{split}
 \frac{(v-V_j(e))\Im z}{R^2}
 &=\Re\frac{W_j(z)-W_j(e)}{z-e}\\
 &=\int_0^1\Re W_j'(e+t(z-e))\dd t
 \ge\frac{\Im z}{2(1+R)^2}.
 \end{split}
\]
The inequality retains only the mass on $[0,1]$ in the formula
for $\Re W_j'$ and uses
$|e+t(z-e)-s|\le1+R$ for $s\in[0,1]$. Since $V_j(e)\ge0$ this implies
\begin{equation}\label{eq:sqrt}
 |F_j(w)-e|\le\frac{\sqrt{2v}}{1-\sqrt{2v}}\le C\sqrt v.
\end{equation}

By Montel's theorem on a compact exhaustion we can take a subsequence
with $F_j\to F$ locally uniformly in $\mathcal O$. At the ranks
$u\in\mathcal U$ from Section~\ref{sec:comparison} the real fibers are
singletons, since the rational comb has only rational slit ranks.
Extract further so their rescaled points $e_j(u)$ converge to $e(u)$
for all these ranks. The bound on the interior potential and
\eqref{eq:mod} give
\[
 e_j(u')-e_j(u)\ge\exp(-C_1/(u'-u))\qquad(u<u',\ u,u'\in\mathcal U)
\]
with $C_1$ independent of $j$. From \eqref{eq:sqrt} we obtain
$|F(\pi u+\ii v)-e(u)|\le C\sqrt v$ for $0<v<\rho_0$. Thus
\eqref{eq:anchor} holds. Every component of $\mathcal O$ contains
two vertical segments $\pi u+\ii(0,\rho_0)$ with distinct
$u\in\mathcal U$. Indeed, take two such ranks in the horizontal projection
of any disk within the component. The segments avoid all the slits,
so each is contained in the component. Consequently $F$ is nonconstant
on every component and takes values in $\HH$ by the open mapping theorem.

\medskip\noindent\emph{Step 4. Injectivity and boundary values.}
The forward maps $W_j:\HH\to\HH$ also form a normal family after
composition with a Cayley transform. Extract a subsequence converging
in this sense. The identity $W_j(F_j(w))=w$ and $F(w)\in\HH$ imply
that the limit $W_\infty$ is nonconstant, takes values in $\HH$, and
satisfies $W_\infty(F(w))=w$ throughout $\mathcal O$. In particular
$F$ is injective even across distinct components. Every boundary
point of $\mathcal O$ of height less than $\rho_0$ is the limit of
values omitted by $W_j$. This is immediate on the base and the two
walls. On each slit, including its tip, it follows by taking the
corresponding moving slit and the lesser of the prescribed height and
its current height. Hurwitz's theorem applied to the differences of
$W_j$ and these omitted values shows that $W_\infty$ omits the limiting
boundary point. The bound \eqref{eq:sqrt} gives uniform boundedness
of $F$ on $\mathcal O$. If $\Im F$ failed to tend to zero at such
a boundary point, a sequence would have an interior cluster point in
$\HH$ mapped by $W_\infty$ to that omitted value. This verifies the
last boundary hypothesis of Lemma~\ref{lem:boundary-comparison}.

\medskip\noindent\emph{Step 5. Convergence of the cylinder endpoints.}
Let $\Phi$ be the resulting boundary map. Its local bi-Lipschitz
bounds in Proposition~\ref{prop:bilip} are uniform over the limits
just constructed, since $\beta,\mathcal U,\rho_0$ and $C_1$ are fixed.
We show that for every fixed suffix $v$ the endpoints of its rescaled
rational cylinder converge along the chosen subsequence to the images
under $\Phi$ of the endpoints of $I_v^\beta$.

Fix one of the two endpoints $x$ and, at each depth $m\ge |v|$,
take the extreme descendant on that side. Its endpoint on that side
is again $x$. Choose $u^{(m)}\in\mathcal U$ in its open rank interval.
For fixed $m$ the corresponding rational cylinder exists for all
large $j$, as the continued fraction prefixes stabilize. Its normalized
rank endpoints converge to the irrational endpoints by the formulas
for the rank partition. Hence it contains $e_j(u^{(m)})$, and also the
chosen rational endpoint $x_j$ of the original suffix. Its rescaled
length is at most $Ce^{-c m}$ for fixed $m$ and sufficiently large $j$,
with absolute $c,C$. To see this, if the prefix has length $k$, apply
\eqref{eq:mesh} inside the parent. At depth $k+m$ all cut gaps are open
for large $j$, because $Q_j/q_{k+m}$ tends to infinity for this fixed
$m$ (the denominators here refer to the full rational expansion).
Write $J$ for this descendant in the rescaled coordinates. Its
interior labels have modulus at least $q_{k+m-1}$. For $m\ge8$,
\eqref{eq:ratbounds} and \eqref{eq:V} consequently give
\[
 \sigma_j(J)\le\frac1{b_jq_{k+m}},\qquad
 \sup_J V_j\le\frac{C_0}{b_jq_{k+m-8}}+\frac{\log4}{B_j}.
\]
Since $b_j^{-1}\le2q_k$, Fibonacci growth bounds the first terms by
$Ce^{-c m}$. For each fixed $m$ we may take $j$ so large that
$B_j^{-1}\le e^{-cm}$. We obtain the asserted length bound from
\eqref{eq:mesh}, decreasing $c$ and enlarging $C$ to cover bounded
$m$. It follows that
\[
 \limsup_{j\to\infty}|x_j-e(u^{(m)})|\le Ce^{-cm}.
\]
By \eqref{eq:M}, $E_\beta(u^{(m)})\to x$, so
$e(u^{(m)})=\Phi(E_\beta(u^{(m)}))\to\Phi(x)$.
This proves convergence of the endpoints, without identifying the
two different endpoints over a split rank.

For sufficiently deep suffixes the two limiting endpoint images now
have distance comparable to $L_\varnothing(v)$ by the uniform local
bi-Lipschitz estimate. For the finitely many shallow suffixes use
\eqref{eq:anchor} at two interior ranks of each suffix, together with
the upper bound one. There is thus a single comparison constant for
all the limiting lengths, independent of the chosen subsequence and
of the depth. Double this constant. If \eqref{eq:finite-transfer}
failed infinitely often at a fixed $l$, a further subsequence would
have the same offending word, by finiteness. Applying the preceding
extraction to that subsequence gives a contradiction.
\end{proof}

\subsection{Passage to a fixed irrational root}

\begin{proof}[Proof of Theorem~\ref{th:pone}]
\emph{Step 1. Relative lengths.}
We take $\beta$ as above, also requiring the comparison of
Proposition~\ref{prop:bilip} for the ordinary child $0$ at $\beta$
with the root at $G\beta$. This additional condition holds for
almost every $\beta$ by projection from the natural extension.
For a fixed $n$, Lemma~\ref{lem:rlimit} compares the sum of the
relative lengths of the $n$-step descendants of each ordinary level
$N$ parent with $S_n(\beta)$, with constants independent of $n$.
This holds for all rational tails in a sufficiently small neighborhood
of $\beta$ and all sufficiently large $N$. Otherwise a sequence of
violations with $\beta'_j\to\beta$ and $N_j\to\infty$ would contradict
that lemma. The tails have unbounded denominators along such a
sequence because $\beta$ is irrational.

For a short level $N$ parent, append the forced zero. The new tail is
$G\beta'$ and the extended prefix has one additional digit
$a_1(\beta)$ once the neighborhood is small. The same lemma then bounds
the relative sum from above by $C_\beta S_{n-1}(G\beta)$. In the
irrational root, the child with digit zero is ordinary and gives the past $(1,0)$ at future $G\beta$. Applying
Proposition~\ref{prop:bilip} at that child gives
\[
 S_n(\beta)\ge c_\beta L_\varnothing(0)\, S_{n-1}(G\beta),
\]
where $L_\varnothing(0)>0$ refers to the root at $\beta$. Thus the
upper bound for the short parents is also $C'_\beta S_n(\beta)$.

\medskip\noindent\emph{Step 2. Summation over all parents.}
The ordinary parents at level $N$ account for a uniformly positive
proportion of $V_N^*$. Each short parent at level $N-1$ has an ordinary
child of unchanged length. For an ordinary parent there, its child with
digit $0$ has relative rank mass $1/(1+\beta')\ge1/2$. The normalized
potential is bounded uniformly, since the preceding prefix consists of
ones. Apply \eqref{eq:mod} to get a uniform positive lower bound on
the relative length of that child. If $V_{N,\mathrm{ord}}^*$ denotes
the sum of the lengths of the ordinary parents at level $N$, this gives
\[
 V_{N,\mathrm{ord}}^*\ge cV_{N-1}^*\ge c V_N^*.
\]
Multiply the relative sums in Step~1 by the corresponding parent
lengths and sum. Using all parents for the upper bound and just the
ordinary ones for the lower bound, we obtain
\[
 c_\beta S_n(\beta)\le \frac{V_{N+n}^*}{V_N^*}
 \le C_\beta S_n(\beta).
\]
For each $n$ choose the rational tail first, so that both finite-depth
comparisons hold, its first $2n$ digits agree with those of $\beta$,
and $B\ge e^nq_{2n}$. Only then take $N$ large enough for
\eqref{eq:two}. Combining the estimates proves
\[
 S_n(\beta)=q_n^{-1}e^{o(n)}=\exp(-\Lambda n+o(n)).
\]
The coarea limit has only been used with the rational tail held fixed.

\medskip\noindent\emph{Step 3. Consequences for the pressure.}
By \eqref{eq:unif}, $P(1)=-\Lambda$, so Theorem~\ref{th:mass} gives
$B(-1)=1$. By strict convexity (Theorem~\ref{th:smooth}),
\[
 P(1/2)<\tfrac12(P(0)+P(1))=0,\qquad
 P'(1)>P(1)-P(0)=-2\Lambda .
\]
Since $P(0)=\Lambda>0$, its unique zero satisfies $0<\kappa<1/2$.
Also $P'(1)\le-\chi_0$ and $P(1)>-\chi_0$ by
Corollary~\ref{cor:nofreeze} and the limiting slope at infinity.
Hence $\Lambda<\chi_0<2\Lambda$, or $1/2<\sM<1$. As $P'$ increases
strictly to $-\chi_0$, the function $P(t)+t\chi_0$ is strictly
decreasing. Its infimum is therefore strictly smaller than its
value at $t=1$. By \eqref{eq:dual},
\[
 0\le\F(\sM)=\frac{H(\chi_0)}{\chi_0}
 <\frac{\chi_0-\Lambda}{\chi_0}=1-\sM .
\]
\end{proof}

\begin{rem}
The first part of this proof gives an alternative to the use of
\cite{QW} in Section~\ref{sec:pressure}. The longest root cylinder has
relative length at least $S_n(\beta)/(2q_n)=e^{-2\Lambda n+o(n)}$.
For every fixed $D>2$ it is therefore at least
$c(\beta,D)q_n^{-D}$ at all levels, with $c(\beta,D)>0$. This supplies
the required lower bound on long descendants without using the
positive Hausdorff dimension theorem.
\end{rem}

\section{Distinguished exponents and information dimension}\label{sec:scope}

Throughout this section we take $\alpha$ in the common full measure
set of Theorems~\ref{th:main} and~\ref{th:mass}. Taking $t=0$ and
$t=1$ in \eqref{eq:defchi} and using $P(0)=\Lambda$, $P(1)=-\Lambda$,
we obtain two supporting lines for the spectrum,
\[
 \F(s)\le\min\{s,1-s\}.
\]
The first bound is attained only at $s=0$ by \eqref{eq:drop}. The second is
attained only at $s_1=\Lambda/(-P'(1))$. Indeed $t=1$ minimizes
$t+sP(t)/\Lambda$ precisely when the derivative there vanishes.
Similarly, equality in $\F(s)\le\kappa$ occurs only for
$s=s_\kappa=\Lambda/(-P'(\kappa))$. In particular
$\kappa=\F(s_\kappa)<s_\kappa$. Since $0<\kappa<1$ and
$P'(1)>-2\Lambda$, Theorem~\ref{th:smooth} gives
\[
 0<\kappa<s_\kappa<s_1<\sM,\qquad
 \tfrac12<s_1,\qquad
 \F'(s_\kappa)=0,\qquad\F'(s_1)=-1 .
\]
Thus the level set $F_\alpha(s_\kappa,s_\kappa)$ has the dimension
of the whole spectrum, while the disjoint level set $F_\alpha(0,0)$
carries the whole measure by Theorem~\ref{th:zero}.

\subsection{Information dimension and positive orders}
We next pass from the ball masses of Theorem~\ref{th:mass} to a
fixed grid. Let $p_j(r)=\nu_\alpha([jr,(j+1)r))$, and include only
positive masses in the following definition of the R\'enyi entropies,
\[
 H_q(r)=
 \begin{cases}
 (1-q)^{-1}\log\sum_j p_j(r)^q,&q>0,\ q\ne1,\\[2pt]
 -\sum_j p_j(r)\log p_j(r),&q=1.
 \end{cases}
\]
\begin{cor}\label{cor:info}
For all frequencies in Theorem~\ref{th:mass} and all $q>0$,
\[
 \lim_{r\downarrow0}\frac{H_q(r)}{\log(1/r)}
  =\begin{cases}
      P^{-1}(q\Lambda)/(1-q),&0<q<1,\\
      0,&q\ge1.
    \end{cases}
\]
In particular the information dimension is zero.
\end{cor}
\begin{proof}
For $0<q<1$ the packing sum satisfies
\[
 \tfrac14\sum_j p_j(r)^q\le M_{\alpha,q}(r)
        \le 2\sum_j p_j(r)^q.
\]
Indeed, partition the indices into four residue classes. In each
occupied interval choose a point of the spectrum in its interior,
which is possible since $\nu_\alpha$ has no atoms. The centers in a
single residue class are separated by more than $2r$, and each ball
contains the corresponding interval. Taking the class with the
largest sum gives the lower bound. For the upper bound, split each
ball among the intervals it meets and use subadditivity of the
$q$-power. Any ball meeting a given grid interval has its center in
an interval of length $3r$. At most two centers of a packing can lie
there. Theorem~\ref{th:mass} now gives the limit for $0<q<1$.

For fixed $r$ the function $q\mapsto\log\sum_j p_j(r)^q$ is convex
and vanishes at one. Its derivative at one equals $-H_1(r)$.
The secant slopes therefore give
$0\le H_{q'}(r)\le H_1(r)\le H_q(r)$ for $0<q<1<q'$.
Writing $t=P^{-1}(q\Lambda)$, we have by \eqref{eq:drop}
\[
 \lim_{q\uparrow1}\frac{P^{-1}(q\Lambda)}{1-q}
 =\lim_{t\downarrow0}\frac{\Lambda t}{P(0)-P(t)}=0 .
\]
Dividing the entropy inequalities by $\log(1/r)$, taking the upper
limit as $r\downarrow0$ and then letting $q\uparrow1$ proves the
remaining cases.
\end{proof}

The comparison with grid sums above is restricted to positive
orders. For a negative power, an interval meeting only a small
part of the support can contribute more than a ball centered on
that support.

\begin{rem}[A rate for the Shannon entropy]
For almost every frequency, the proof of
Theorem~\ref{th:zero} also yields, for small $r$,
\[
 H_1(r)\le C\,\frac{\log(1/r)}{\log\log(1/r)}
\]
with an absolute constant. Indeed take $R=\log(1/r)$ and
$n=\lceil 3R/(b_3\log R)\rceil$ as in that proof. The union of the
level $n$ cylinders of diameter at most $r$ has mass $1-\epsilon$
with $\epsilon\le\exp(-b_3\sqrt n\log n)$. It meets at most $4q_n$
grid intervals, since there are at most $2q_n$ cylinders and each
meets at most two intervals. The whole spectrum meets at most
$8/r+2$ grid intervals. Record first whether the point is in the
union, then its grid index. The entropy of this pair bounds the
entropy of the grid index, so the chain rule gives
\[
 H_1(r)\le\log2+(1-\epsilon)\log(4q_n)
                      +\epsilon\log(8/r+2).
\]
The second term is $O(n)$ by \eqref{eq:mass}. The last is
$O(R\exp(-b_3\sqrt n\log n))=o(1)$ since $R=O(n\log n)$.
This proves the claimed rate.
\end{rem}

\subsection{The extremal contraction rate}
The rightmost level set $F_\alpha(\sM,\sM)$ is nonempty by
Theorem~\ref{th:main}. We express its dimension in terms of the
number of cylinders whose lengths have nearly the smallest
exponential rate of decay. For $\epsilon>0$ put
\[
 C_n(\epsilon)=\#\{w:|w|=n,\
     L_\varnothing(w)\ge e^{-n(\chi_0+\epsilon)}\}.
\]
\begin{prop}\label{prop:residual}
For almost every frequency,
\begin{align*}
 \chi_0\F(\sM)
   &=\lim_{t\to\infty}\big(P(t)+t\chi_0\big)\\
   &=\lim_{\epsilon\downarrow0}\liminf_{n\to\infty}
             \frac{\log C_n(\epsilon)}n
    =\lim_{\epsilon\downarrow0}\limsup_{n\to\infty}
             \frac{\log C_n(\epsilon)}n .
\end{align*}
\end{prop}
\begin{proof}
By \eqref{eq:dual}, $\chi_0\F(\sM)=H(\chi_0)$, and
$P(t)+t\chi_0$ decreases to this infimum. For each $\epsilon>0$
we have $C_n(\epsilon)\ge1$ eventually by \eqref{eq:unif}. Each
word counted by $C_n(\epsilon)$ contributes at least
$e^{-nt(\chi_0+\epsilon)}$ to $Z_{\varnothing,n}(t)$ for $t>0$.
Hence
\[
 \limsup_{n\to\infty}\frac{\log C_n(\epsilon)}n
 \le P(t)+t\chi_0+t\epsilon .
\]
Letting $\epsilon\downarrow0$ and then $t\to\infty$ gives the
upper estimate.

For the converse, use the maximum length in \eqref{eq:unif} on the
counted words and the definition of the threshold on the others.
For each fixed $t>0$ this gives
\[
 e^{nt\chi_0} Z_{\varnothing,n}(t)
   \le C_n(\epsilon)e^{o(n)}+2q_n e^{-nt\epsilon}.
\]
Given $\epsilon>0$, take $t$ with $t\epsilon>\Lambda$. The last term
decays exponentially, whereas the exponential rate of the left side
is $P(t)+t\chi_0\ge H(\chi_0)\ge0$. Thus the last term is eventually
at most half the left side. It follows that
\[
 \liminf_{n\to\infty}\frac{\log C_n(\epsilon)}n
 \ge P(t)+t\chi_0\ge H(\chi_0).
\]
Letting $\epsilon\downarrow0$ proves the result.
\end{proof}

Proposition~\ref{prop:residual} identifies the dimension of the
rightmost level set with a growth rate divided by $\chi_0$. The
argument leaves open whether this growth rate vanishes.

\appendix
\section{Comparison with the finite-chain pressure}\label{sec:finitechain}

We compare \eqref{eq:rootpressure} with the expression in
\cite[(1.1)]{YW}. We state explicitly the two estimates needed from
that preprint, so that the comparison can be read independently of
its pressure theorem.

For $q=q_n(\alpha)$ let $J_q$ have zero diagonal and off-diagonal
entries $2\sin(\pi j\alpha)$, $1\le j<q$. The entries use the
irrational frequency $\alpha$ itself. They are nonzero, so the
eigenvalues are simple and each normalized eigenvector has a nonzero
first component. Let $\lambda_{n,i}$ be the squared moduli of these
first components for an orthonormal eigenbasis. Put
\[
 X_n(t)=\log\sum_{i=1}^{q_n}(\lambda_{n,i}/q_n)^t,\qquad t\ge0 .
\]
These weights sum to one before division by $q_n$. In particular,
$X_n(0)=\log q_n$ and $X_n(1)=-\log q_n$.

Let $u_{-1}=0$, $u_0=1$ and
\[
 2\sin(\pi(j+1)\alpha)u_{j+1}(E)
   =E u_j(E)-2\sin(\pi j\alpha)u_{j-1}(E),\qquad j\ge0 .
\]
Following~\cite[Section~1.2]{YW}, set
\[
 \mathcal R_n(E)=\left(q_n\sum_{j=0}^{q_n-1}u_j(E)^2\right)^{-1},
 \qquad
 U_n(t)=q_n\int\mathcal R_n(E)^t\dd\nu_\alpha(E).
\]
Here the integral is taken with respect to the density of states in
\eqref{eq:dosdef}, whereas the polynomials are defined at the endpoint
of a half-line Jacobi matrix.

\begin{prop}\label{prop:chain}
There is a set of full Lebesgue measure of frequencies $\alpha$ for
which the following implication holds. Suppose that for all sufficiently
large $n$ and all $E\in\Sigma_\alpha$,
\begin{equation}\label{eq:chainball}
 n^{-C}/q_n\le\nu_\alpha(B(E,\mathcal R_n(E)))\le n^C/q_n
\end{equation}
with $C$ independent of $n,E$, and that for each $T>0$,
\begin{equation}\label{eq:chainmoment}
 \sup_{0\le t\le T}|X_n(t)-\log U_n(t)|\le C_T\log(2n).
\end{equation}
Then $n^{-1}X_n(t)\to P(t)$ locally uniformly on $[0,\infty)$.
\end{prop}

The hypotheses correspond to Lemmas~5.3 and~5.5 and formula~(5.12)
of~\cite{YW}. In the notation of that paper take $N=n$ and $D=3$
in~(3.1). Indeed, under Gauss measure the probability that some
$a_i$, $1\le i\le n+30$, exceeds $2n^3$ is $O(n^{-2})$ by the
union bound. Thus (3.1) holds eventually almost surely. The upper
bound of Lemma~5.3 at radius $\mathcal R_n$ loses at most a constant
times $(2+\log q_n)^2$, and Lemma~5.5 gives the lower bound already
at a smaller radius. This explains the polynomial losses in
\eqref{eq:chainball}. Only this appendix uses these two hypotheses.

\begin{proof}
Fix a frequency satisfying \eqref{eq:rootpressure}, the L\'evy
limit in \eqref{eq:mass} and the ergodic theorem for the block of
nine successive digits equal to one. These conditions hold on a
common set of full measure. Let $\mathcal I_j$ be the level $j$
cylinders and put $G_j(t)=\sum_{I\in\mathcal I_j}|I|^t$.
By Section~\ref{sec:holder},
\[
 \frac{1}{2q_{j+1}}\le\nu_\alpha(I)\le\frac1{q_j}
 \qquad(I\in\mathcal I_j).
\]
Set $d_n=\lceil A\log n\rceil$, $m=n-d_n$ and let $k$ be the first
index at least $n+d_n$ for which $a_{k-7}=\cdots=a_{k+1}=1$.
Such indices have positive asymptotic density, so $k=n+o(n)$.
Since $q_{j+2}\ge2q_j$, we can fix $A$ so large that, eventually,
\[
 (2q_{m+1})^{-1}>n^C/q_n,\qquad q_k^{-1}<n^{-C}/q_n .
\]

\medskip\noindent
\emph{Step 1. The upper bound.}
If $E$ belongs to a level $m$ cylinder $I$ and $\mathcal R_n(E)\ge |I|$,
the ball contains $I$, contrary to \eqref{eq:chainball}. Integrating
over the level $m$ cylinders gives
\[
 U_n(t)\le (q_n/q_m)G_m(t).
\]

\medskip\noindent
\emph{Step 2. The lower bound.}
Let $I\in\mathcal I_k$. The potential bound in the proof of
Lemma~\ref{lem:geom} gives
\[
 \sup_I U_\alpha\le C'/q_{k-8}\le C''\nu_\alpha(I),
\]
since the nine indicated digits bound $q_{k+1}/q_{k-8}$. This
applies to both ordinary and short cylinders. By \eqref{eq:mod},
either end interval of length $\delta|I|$ has mass at most
$C'''\nu_\alpha(I)/\log(1/\delta)$. Choose a fixed
$0<\delta<1/2$ so small that the remaining middle interval has
mass at least $\nu_\alpha(I)/2$.
For a spectral point $E$ in this middle interval, the ball in
\eqref{eq:chainball} has mass strictly greater than $\nu_\alpha(I)$.
It must leave $I$, whence $\mathcal R_n(E)\ge\delta |I|$. Consequently
\[
 \frac{\delta^t q_n}{4q_{k+1}}G_k(t)\le U_n(t)
       \le \frac{q_n}{q_m}G_m(t).
\]

By the L\'evy limit the logarithms of both prefactors are $o(n)$,
uniformly for $t$ in a compact interval. Also
$j^{-1}\log G_j(t)\to P(t)$, since the diameter normalization changes
the logarithm by a constant for fixed $t$. This convergence is locally
uniform. Indeed the normalized sums are nonincreasing in $t$ and their
normalized logarithms converge to a continuous function, so one may
use a finite partition of each compact interval and compare consecutive
endpoints. Since $m/n,k/n\to1$, taking logarithms and using
\eqref{eq:chainmoment} proves the assertion.
\end{proof}

The comparison concerns the limiting pressures. It requires no
correspondence between individual weights and individual cylinders.
In particular, the identity at $t=1$ agrees with Theorem~\ref{th:pone},
whose proof uses neither \eqref{eq:chainball} nor \eqref{eq:chainmoment}.

\end{document}